\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{longtable,booktabs,array}
\usepackage[margin=2.4cm]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\ifdefined\annotated\newcommand{\steps}[1]{\hspace*{\fill}{\footnotesize[\,S: \texttt{#1}\,]}}\else\newcommand{\steps}[1]{\ignorespaces}\fi
\usepackage{graphicx}

\ifdefined\annotated\newcommand{\annot}[1]{#1}\else\newcommand{\annot}[1]{}\fi

\newcommand{\Kt}{\widetilde{K}}
\newcommand{\TI}{T_c^{\mathrm{I}}}
\newcommand{\Gf}{G^{\mathrm{f}}}

\relax\space%
\title{\Large Ising comparison bounds for the ordered and disordered regimes of clock models on the square lattice}
\author{Leon Hostetler\\[2pt]{\normalsize Department of Physics, Indiana University Bloomington}}
\date{Version 1, 29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
\noindent
The $q$-state clock model on the square lattice is expected, for $q\ge5$, to be ordered at low, massless at intermediate and disordered at high temperature. We establish explicit ranges for the two outer regimes. For even $q\ge4$ and for the plane
rotator, the two-point function of vertices on a common face of a finite connected plane graph with free boundary conditions is bounded by that of the Ising model with the same single-bond correlations. An improved form gives exponential decay of the free two-point function on $\mathbb Z^2$ for $T\ge1.0828805$ if $q=6$, and for $T\ge1.0822187$ if $q=8,10,12$
and for the rotator. For every $q\ge5$, a comparison with a random-cluster model gives decay for $T\ge1.334687$. The model is magnetised, and the two-point function is bounded below by a positive constant, for $T\le0.5756930$, $0.3378377$, $0.2204025$ and $0.1546461$ if $q=6,8,10,12$. These thresholds use certified computations.
In the decay ranges for finite $q$ every Gibbs state is invariant under the common rotations of the spins, and where the pressure is differentiable in $K=1/T$ only one Gibbs state is periodic; uniqueness among all Gibbs states is not shown. The work was produced with extensive use of AI systems (Appendix~\ref{sec:howchecked}).
\end{abstract}
\relax\space%
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The model and its two transitions}

In the $q$-state clock model every vertex $x$ of the square lattice carries an angle $\theta_x$ that is a multiple of $2\pi/q$. Neighbouring angles prefer to agree: a configuration has the weight $\exp\bigl(K\sum_{xy}\cos(\theta_x-\theta_y)\bigr)$, where the sum runs over the
edges and $K=1/T$ is the inverse temperature. For $q=2$ this is the Ising model, for $q=3$ it is the three-state Potts model, and for $q=4$ it is a pair of independent Ising models. If the angles may take all values in $[0,2\pi)$ we obtain the plane rotator, or XY model, which
we regard as the case $q=\infty$. The quantity we study is the two-point function $\Gf(x,y)=\langle\cos(\theta_x-\theta_y)\rangle$ of the infinite system with free boundary conditions.

For $q\ge5$ the model is expected to have two phase transitions, at temperatures $T_1(q)<T_2(q)$ \cite{JoseKadanoffKirkpatrickNelson1977,ElitzurPearsonShigemitsu1979,Cardy1980}. Below $T_1$ the spins order: $\Gf$ stays away from zero at all distances, and there are at least $q$
different pure phases. Above $T_2$ the model is disordered, and $\Gf$ decays exponentially. Between the two temperatures the discreteness of the angles is expected to be invisible at large distances. There the model should behave like the plane rotator at low temperature
\cite{Berezinskii1971,KosterlitzThouless1973}: no order, but a decay of $\Gf$ that is only a power of the distance. This intermediate regime is called massless. As $q$ grows, $T_1(q)$ is expected to go to zero like $q^{-2}$, and $T_2(q)$ to approach the transition temperature of the rotator.
Here $T_1$ and $T_2$ are names for the two expected transitions, not defined quantities; in the companion paper~\cite{Order} they are defined, $T_1(q)$ as the supremum of the temperatures at which the state with boundary condition $0$ is magnetised and $T_2(q)$ as the infimum of those at which $\Gf$ decays exponentially, and the two uses agree if the expected picture is correct.

\subsection{What was known}\label{int:sec-before}

The expected picture is established in part. Fr\"ohlich and Spencer \cite{FrohlichSpencer1981} showed that an intermediate massless phase exists when $q$ is sufficiently large, and explicit statements about this phase are in \cite{Q17} (for every $q\ge17$) and \cite{Q11}
(for every $q\ge11$); for $q=5$ an alternative at the self-dual temperature is shown in \cite{Q5}. The two outer regimes are easier, because each can be reached by a comparison with a model that is understood exactly.
On the ordered side, Patrascioiu, Richard and Seiler \cite{PatrascioiuRichardSeiler1990} showed for every even $q$ that the clock model is ordered when $T<\TI\sin^2(\pi/q)$, where $\TI=2/\ln(1+\sqrt2)$ is the critical temperature of the Ising model; for all $q\ge2$, order at
sufficiently low temperature with an explicit criterion follows from Armend\'ariz, Ferrari and Soprano-Loto \cite{ArmendarizFerrariSopranoLoto2015}. On the disordered side the plane rotator has been studied most. Explicit lower bounds on its critical coupling $\beta_c$ are due to
Lieb \cite{Lieb1980}, Brydges, Fr\"ohlich and Spencer \cite{BrydgesFrohlichSpencer1982}, Ito, Kugo and Tamura \cite{ItoKugoTamura1997} and Aizenman and Simon \cite{AizenmanSimon1980}; the last of these is $\beta_c\ge\ln(1+\sqrt2)=0.88137\ldots$ A few days before this
paper was finished, McBee \cite{McBee2026} raised it to $0.911658\ldots$ by a comparison with the Ising model at equal single-bond correlation. For the clock models themselves we found no printed decay threshold with a number in the works cited here. Such thresholds follow from printed theorems, however,
and we evaluate them in Table~\ref{int:tab} so that our results can be compared with them.

The gap is thus quantitative. One knows that each $q\ge5$ has an ordered and a disordered regime, but the explicit ranges leave out a large part of what is expected, and for odd $q$ the printed criteria are considerably weaker than for even $q$.
The companion paper~\cite{Order} shows that for every $q\ge5$ the state with boundary condition $0$ is magnetised for $T\le16.5/q^2$, and that $T_1(q)\le65/q^2$ for $q\ge11$, with $T_1$ as defined there. For odd $q$ its ordered range is larger than those that follow from the printed criteria and from Remark~\ref{bel:rem-odd} below; for $q=6$, $8$, $10$ and $12$ the range of Theorem~\ref{int:thm-order} is larger.

\subsection{Results}\label{int:sec-results}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}
\renewcommand{\themainthm}{\arabic{mainthm}}

We state the results in simplified form; the precise statements are in the sections named. The first one is about finite graphs, and the decay thresholds for even $q$ come from it. Let $t_q(K)$ be the correlation $\langle\cos(\theta_x-\theta_y)\rangle$ of two spins joined
by a single edge of coupling $K$; for the rotator, $t_\infty(K)=I_1(K)/I_0(K)$ with the modified Bessel functions. In the Ising model this correlation is $\tanh K$. We compare the clock model with the Ising model that has the same correlation on each single edge, that is, with
couplings $\Kt$ given by $\tanh\Kt=t_q(K)$.

\begin{mainthm}[boundary comparison; Theorems~\ref{thm:boundary} and~\ref{thm:boundary-k}]\label{int:thm-boundary}
Let $q\ge4$ be even, or let $q=\infty$. Let $x$ and $y$ lie on the boundary of a common face of a finite connected plane graph with free boundary conditions. Then
\[
  0\le\langle\cos(\theta_x-\theta_y)\rangle_{q;K}\le\langle s_xs_y\rangle_{\mathrm I;\Kt},\qquad
  0\le\langle\cos k(\theta_x-\theta_y)\rangle_{q;K}\le\bigl(\langle s_xs_y\rangle_{\mathrm I;\Kt}\bigr)^k
\]
for $1\le k\le q/2$, where $s$ denotes the spins of the Ising model. More generally, for distinct vertices $x_1,\dots,x_{2n}$ met in this cyclic order on the boundary of the face, $0\le\langle\cos(k\sum_j(-1)^j\theta_{x_j})\rangle_{q;K}\le(\langle s_{x_1}\cdots s_{x_{2n}}\rangle_{\mathrm I;\Kt})^k$.
\end{mainthm}

For $q=4$ the first comparison is an equality. For $q=3$ it is false (Proposition~\ref{prop:q3}). For the plane rotator the comparison of two-point functions is due to McBee \cite{McBee2026}, who shows it for all pairs of vertices of the graph. Our proof needs a common face; it is
different, and it covers the clock models, several points, and the higher charges $k$.

\begin{mainthm}[exponential decay; Theorems~\ref{thm:decay-even}, \ref{star:thm-open} and~\ref{thm:allq}]\label{int:thm-decay}
On $\Z^2$ the two-point function $\Gf(0,x)$ decays exponentially in $|x|$ in each of the following cases:
\begin{itemize}
\item[(a)] $q\ge4$ is even, or $q=\infty$, and $t_q(K)<\sqrt2-1$;
\item[(b)] $q=6$ and $T\ge1.0828805$; $q=8$ and $T\ge1.0822187$; $q\in\{10,12\}$ and $T\ge1.0822148$; the plane rotator and $K\le0.9240310$;
\item[(c)] $q\ge5$ is arbitrary and $T\ge1.334687$.
\end{itemize}
\end{mainthm}

Condition (a) holds for $T\ge1.0973231$ if $q=6$ and for $T\ge1.0969016$ if $q=\infty$; Table~\ref{blk:tab:thresholds} lists more cases. Part (c) is of interest for odd $q$, because for even $q$ part (a) reaches lower temperatures.
The temperatures in (b) are the limit of the method behind it, rounded up: there is decay for every $K$ strictly below an explicitly characterised coupling, $K^*=0.923463013\ldots$ for $q=6$ and $K^*=0.924031005\ldots$ for the rotator, and the method gives nothing at $K^*$ or above (Theorem~\ref{star:thm-open}). A corresponding statement holds on the order side. One explicit lower bound for the rate of decay is available on slightly smaller ranges, $T\ge1.0829543$ for $q=6$, $T\ge1.0822511$ for $q=8$, $10$, $12$ and $K\le0.9240$ for the rotator (Corollary~\ref{cor:thresholds}).

\begin{mainthm}[order; Theorems~\ref{thm:order-even}, \ref{thm:order-star} and~\ref{star:thm-open}, Corollary~\ref{star:cor-states}]\label{int:thm-order}
Let $q\ge4$ be even. If $T<\TI\sin^2(\pi/q)$, the clock model on $\Z^2$ has a positive magnetisation and at least $q$ extremal Gibbs states.
For $q=6$, $8$, $10$ and $12$ the same is true for all $T\le0.5756930$, $T\le0.3378377$, $T\le0.2204025$ and $T\le0.1546461$, respectively, and at these temperatures the function $\Gf$ is bounded below by a positive constant, uniformly in the distance.
\end{mainthm}

The threshold in the first sentence is that of Patrascioiu, Richard and Seiler \cite[eq.~(12)]{PatrascioiuRichardSeiler1990}. We give a short proof. The second sentence raises their threshold by factors of about
$1.015$, $1.017$, $1.017$ and $1.017$.

\begin{mainthm}[Gibbs states; Theorem~\ref{thm:gibbs}]\label{int:thm-gibbs}
Let $q\ge4$ be finite, and let $T$ be in one of the ranges of Theorem~\ref{int:thm-decay} for this $q$. Then:
\begin{itemize}
\item[(a)] for every integer $k$ that is not a multiple of $q$, the two-point function of charge $k$ of the free state is non-negative and at most $\Gf$; so it decays at least as fast;
\item[(b)] every Gibbs state on $\Z^2$ is invariant under the common rotations of all spins by multiples of $2\pi/q$; in particular $\langle e^{ik\theta_x}\rangle=0$ for every $k\notin q\Z$;
\item[(c)] if the pressure is differentiable at $K=1/T$, the free state is the only periodic Gibbs state.
\end{itemize}
\end{mainthm}

The pressure is the limit of $|\Lambda|^{-1}\ln Z_\Lambda$ as $\Lambda\uparrow\Z^2$. It is a convex function of $K$, so it is differentiable except at countably many couplings. The point of~(b) is that a clock model with composite $q$ could a priori be partially ordered, with $\langle\cos\theta_x\rangle=0$ but, say, $\langle\cos2\theta_x\rangle\ne0$. For the cosine
interaction this is impossible at any temperature, because $0\le\langle\cos k\theta_x\rangle\le\langle\cos\theta_x\rangle$ for all $k\notin q\Z$ when the spins outside a finite set are fixed at $0$ (Proposition~\ref{gib:prop:harmonics}). Parts (b) and~(c) are different statements: (c) excludes other periodic states, but we do not show that the Gibbs state is unique.
For $q\ge11$ the vanishing of $\langle e^{ik\theta_x}\rangle$ in every Gibbs state is contained in \cite[Theorem~1.1]{Q11}, on a range of temperatures that contains those considered here. The invariance of all Gibbs states and the statement on periodic states are not formulated there; for $q\ge11$ they follow from
that vanishing and the results of Pfister recalled in Section~\ref{gib:sec}. The theorem is therefore of interest mainly for $5\le q\le10$.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.8\textwidth]{fig_thresholds.pdf}
\caption{Temperature ranges on $\Z^2$: order of the two-point function (black) and exponential decay of the free two-point function (hatched), as established here for $q=5,6,8,10,12$ and the plane rotator; nothing is claimed in the blank ranges, and no ordered range is shown for the rotator. Small ticks and \emph{PRS} give the earlier order threshold $\TI\sin^2(\pi/q)$ of Patrascioiu, Richard and Seiler~\cite{PatrascioiuRichardSeiler1990} for even $q$. For the rotator the grey lines are the decay ranges of Aizenman and Simon~\cite{AizenmanSimon1980} and of the preprint of McBee~\cite{McBee2026}. Values are rounded to the safe side.}\label{fig:thresholds}
\end{figure}
\relax\space%
Table~\ref{int:tab} and Figure~\ref{fig:thresholds} compare the thresholds with earlier ones and with numerical estimates of the transition temperatures.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllllll@{}}
\toprule
 & \multicolumn{2}{c}{order} & \multicolumn{2}{c}{numerical estimates} & \multicolumn{2}{c}{exponential decay}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(l){6-7}
$q$ & this paper & other & $T_1$ & $T_2$ & earlier & this paper\\
\midrule
$5$ & $T<0.2166879$ & $T\le0.4817790^{\,a}$ & $0.905^{\,e}$ & $0.951^{\,e}$ & $T\ge1.9104^{\,c}$ & $T\ge1.334687$\\
 & & $T\le0.66^{\,i}$\\
$6$ & $T\le0.5756930$ & $T<0.5672963^{\,b}$ & $0.701^{\,f}$ & $0.901^{\,f}$ & $T\ge1.4924593^{\,d}$ & $T\ge1.0828805$\\
$7$ & $T<0.1123599$ & $T\le0.2672558^{\,a}$ & $0.533^{\,e}$ & $0.900^{\,e}$ & $T\ge2.0405^{\,c}$ & $T\ge1.332537$\\
 & & $T\le0.3367^{\,i}$\\
$8$ & $T\le0.3378377$ & $T<0.3323144^{\,b}$ & $0.426^{\,f}$ & $0.894^{\,f}$ & $T\ge1.1345927^{\,d}$ & $T\ge1.0822187$\\
$10$ & $T\le0.2204025$ & $T<0.2166879^{\,b}$ & -- & -- & $T\ge1.9104^{\,d}$ & $T\ge1.0822148$\\
$12$ & $T\le0.1546461$ & $T<0.1520065^{\,b}$ & $0.198^{\,f}$ & $0.894^{\,f}$ & $T\ge1.1345927^{\,d}$ & $T\ge1.0822148$\\
$\infty$ & -- & -- & -- & $0.893^{\,g}$ & $T\ge1.0969016^{\,h}$ & $T\ge1.0822148$\\
\bottomrule
\end{tabular}
\caption{Temperature ranges on $\Z^2$ for which order, respectively exponential decay of $\Gf$, is shown. Entries $T<\ldots$ and $T\le\ldots$ are rounded down, entries $T\ge\ldots$ up. The entries are of five kinds. \emph{Results of this paper}: the two columns so named (Theorems~\ref{int:thm-decay} and~\ref{int:thm-order}, Remark~\ref{bel:rem-odd}, Theorem~\ref{thm:allq}(c)). \emph{Our evaluations of printed criteria}, which are not printed as numbers in the works cited: $a$, our evaluation of the criterion (42) of \cite{ArmendarizFerrariSopranoLoto2015} (used in Theorem~1.1 there), without dilution; $b$, the formula $\TI\sin^2(\pi/q)$ is printed in \cite[eq.~(12)]{PatrascioiuRichardSeiler1990} and evaluated by us; $c$, our evaluation of the criterion in Proposition~1 and Theorem~3 of \cite{AlexanderChayes1997},
with the critical point and the exponential decay below it from \cite[Theorems~1 and~2]{BeffaraDuminilCopin2012a}; $d$, our evaluation of Lemma~5.1 of \cite{Pfister1982}, which bounds the model with $6$, $8$, $10$ or $12$ states by the one with $3$, $4$, $5$ or $4$ states, with the critical temperatures $3/(2\ln(1+\sqrt3))$ and $1/\ln(1+\sqrt2)$ for $3$ and $4$ states and with the value $c$ for $5$. \emph{A number printed in a recent preprint}, not peer reviewed: $h$, \cite[Theorem~1.2]{McBee2026} ($T_c\le1.0969015\ldots$), rounded up by us. \emph{The companion paper} in preparation: $i$, the bound $T\le16.5/q^2$ of~\cite{Order}, not used here.
\emph{Numerical estimates}, which are not rigorous and are rounded to three digits: $e$, \cite{BorisenkoChelnokovCorteseFioreGravinaPapa2012} (for $q=5$ as tabulated there from \cite{BorisenkoCorteseFioreGravinaPapa2011}), converted from inverse temperatures; $f$, \cite{TomitaOkabe2002}; $g$, \cite{Hasenbusch2005}, converted. Different
numerical studies differ in the third digit. For $q=10$ we have no estimate from the works cited.}\label{int:tab}
\end{table}

For $q=6$, $8$ and $12$ the decay thresholds lie about $20$ per cent above the numerical estimates of $T_2$, and the order thresholds $18$ to $22$ per cent below those of $T_1$. For the rotator, the coupling $0.9240310$ is about $83$ per cent of the estimated critical coupling $1.1199$ \cite{Hasenbusch2005}; it lies
between McBee's value and the larger coupling $137/125=1.096$ claimed in a public, unreviewed source (Section~\ref{lit:sec-recent}). For $q=5$ and $q=7$, the decay range is extended from about $1.91$ and $2.04$, respectively, to about $1.33$, which is still about $1.4$ and $1.5$ times the estimated $T_2$.

\subsection{Ideas of the proofs}\label{int:sec-ideas}

In every case the clock model is compared with a model whose critical point is known. For even $q$ a reflection without fixed points groups the $q$ states into pairs, and for given pairs the remaining signs form an Ising model. Applied to the spins, this gives order at low temperature. Applied to the heights of the dual model, which works for the rotator as well, it gives an upper bound on the correlations of vertices on a common face, and a detour through the interior turns this bound into exponential decay on $\Z^2$. Summing over one sublattice exactly improves these thresholds for $q=6$, $8$, $10$, $12$ and, on the decay side, for the rotator.
For odd $q$ the reflection has a fixed point, and the argument breaks down; there we compare the dual model with a random-cluster model instead, which works for every $q\ge5$. Section~\ref{sec:overview} explains these steps and the reasons for them.

\subsection{What is computer-assisted}\label{int:sec-computer}

Two groups of finitely many inequalities are verified by computer with rigorous error bounds: the star condition for each model and each side, at one coupling and on a short interval from there to the limit of the method (Theorems~\ref{thm:instances} and~\ref{star:thm-open}, Proposition~\ref{star:prop-direct}), and the inequality behind part (c) of Theorem~\ref{int:thm-decay} at $q=5$ and, by
one further inequality, at every $q\ge6$, together with four sharper values for $6\le q\le9$ (Proposition~\ref{allq:prop:cert}). In addition, the signs that justify the rounded numbers in our tables, among them the digits of the limits $K^*$ in Table~\ref{star:tab-closed}, are certified in the same arithmetic. Theorem~\ref{int:thm-boundary}, part (a) of Theorem~\ref{int:thm-decay}, the first sentence of Theorem~\ref{int:thm-order} and their proofs do not use these computations. Appendices~\ref{star:app-cert} and~\ref{allq:app:cert} state exactly what is verified and by which method, so that the computations can be repeated.

\subsection{What is not shown}\label{int:sec-not}

Nothing is shown here about the intermediate phase: between the two ranges of Table~\ref{int:tab} this paper makes no statement, and it does not address whether one or two transitions separate them. For odd $q\ge5$ we obtain only the decay of Theorem~\ref{int:thm-decay}(c), its consequences for Gibbs states, and a weak order threshold from
the comparison from below. The thresholds obtained from the star condition are certified for $q=6$, $8$, $10$, $12$ and the rotator only.

\subsection{Organisation}

Section~\ref{sec:overview} describes the structure of the proof. Section~\ref{bel:sec} fixes the notation and treats the comparison from below. Section~\ref{bdy:sec} contains the boundary comparison, Section~\ref{blk:sec} the passage to the bulk and the decay theorem for even $q$, Section~\ref{star:sec} the star condition,
Section~\ref{allq:sec} the decay theorem for every $q\ge5$, and Section~\ref{gib:sec} the consequences for Gibbs states. Section~\ref{sec:literature} discusses related work and Section~\ref{sec:conclusion} open questions. Appendix~\ref{sec:howchecked} says how the work was produced and checked, including the use of AI systems.
The other appendices contain technical proofs, the certified computations and a table of notation.
\relax\space%
\section{Overview of the proof}\label{sec:overview}

This section explains how the parts of the proof fit together. It contains no proofs; the later sections do not depend on it. Figure~\ref{fig:proof} shows the plan.
\begin{figure}[htbp]
\centering
\includegraphics[width=0.8\textwidth]{fig_proof.pdf}
\caption{Plan of the proofs. An arrow means that the statement or method at its start is used for the one at its end; the shaded boxes are results. The order side rests on a reflection of the spins, the decay side on duality on a face followed by the passage from the boundary of a face to the bulk; the star condition improves thresholds on both sides. The statements on Gibbs states use, besides the decay results, the comparison of the harmonics (Proposition~\ref{gib:prop:harmonics}) and the results of Pfister quoted in Section~\ref{gib:sec}, which have no box.}\label{fig:proof}
\end{figure}
\relax\space%

\paragraph{Why the Ising model.} The critical point of the Ising model on $\Z^2$ is known exactly, there is order below the critical temperature and exponential decay above it, and Griffiths' inequality makes its correlations monotone in the couplings. So we look for comparisons with it. The left column of Figure~\ref{fig:proof} is the order side. The reflection of the angles in an axis that passes between two allowed angles
splits the $q$ values into $q/2$ pairs. A spin is then a pair together with a sign, and for given pairs the signs form a ferromagnetic Ising model whose couplings are at least $K\sin^2(\pi/q)$. If that Ising model is ordered, so is the clock model (Theorems~\ref{thm:below} and~\ref{thm:order-even}).

\paragraph{Why duality.} The argument just described gives a lower bound on the couplings of the signs, and hence a lower bound on correlations. For decay we need an upper bound. Duality reverses the direction. For two vertices $x,y$ on one face it writes the correlation as
\[
  \langle\cos(\theta_x-\theta_y)\rangle=\frac{Z^\dagger(0,1)}{Z^\dagger(0,0)},
\]
where $Z^\dagger(a,b)$ is the partition function of heights on the dual graph, with the heights $a$ and $b$ on the two parts into which $x$ and $y$ divide the face (Proposition~\ref{prop:duality}). The reflection $\phi\mapsto1-\phi$ exchanges the two boundary heights $0$ and $1$. If $q$ is even it has no fixed point, so a height, like a spin before, is a pair together with a sign. Given the pairs, the signs form an Ising model, and its couplings are smallest when all heights are $0$ or $1$. A lower bound on these couplings is now an \emph{upper} bound on this ratio, and the smallest coupling is exactly dual to
$\Kt$ (Theorem~\ref{thm:boundary}). The price is that $x$ and $y$ must share a face.

\paragraph{A worked case.} Take $q=6$, $K=0.9234$ and the graph with four vertices and four edges that form a square, and let $x,y$ be neighbours. Here everything can be computed: the correlation is $0.47050$, and the bound of Theorem~\ref{thm:boundary} is $0.47747$. The improved comparison described below
gives $0.471401$. At this temperature the improvement matters: the Ising model that enters the first bound is above its critical coupling, the one that enters the second is below it.

\paragraph{From the boundary to the bulk.} The middle of the figure is the step that turns a statement about boundary points into one about $\Gf$ (Lemma~\ref{lem:bulk}). Monotonicity in the couplings bounds the function on a region by the function on $\Z^2$, which is the wrong direction. We therefore go from one boundary point up into the region,
through its interior and down to the other boundary point, and apply the product inequality $\Gf(x,y)\ge\Gf(x,z)\Gf(z,y)$ (Lemma~\ref{lem:product}) along this path. The detour costs a factor that does not depend on the distance, so the two-point function in the bulk decays at least as fast as between boundary points. Both the boundary comparison for even $q$ and the random-cluster comparison for every $q\ge5$ are fed into this step; they yield Theorems~\ref{thm:decay-even} and~\ref{thm:allq}.

\paragraph{The star condition.} The comparison edge by edge wastes something. If one sums over the height at a vertex together with its four edges, the resulting weight can be compared with that of an Ising star with a larger coupling $K'$ (Definition~\ref{def:star}, Theorem~\ref{thm:star}).
The condition for this is local: it concerns one vertex and its four neighbours. At one configuration of the star it is a single inequality, found by hand; at the others explicit finite sums have to be positive, which a computer verifies. We verify it with $K'=0.44069$, slightly above the critical Ising coupling $K_c=0.440686\ldots$,
at one coupling for each model (Theorem~\ref{thm:instances}), which gives a half-line of temperatures by monotonicity, and determine the limit of this method (Theorem~\ref{star:thm-open}). On the decay side the regions have to be adapted to the sublattice that is summed; these are the checkerboard regions of Section~\ref{star:subsec-decay}. On the order side the same condition is applied to the original weights (Theorem~\ref{thm:order-star}).

\paragraph{Every $q\ge5$.} For odd $q$ the reflection has a fixed point and the argument breaks down. We compare the dual model instead with a random-cluster model whose cluster weight is a real number depending on $q$ and $K$. Its critical point is known \cite{BeffaraDuminilCopin2012a}, and decay follows when one explicit inequality between two functions of $K$ holds (Section~\ref{allq:sec}).

\paragraph{Gibbs states.} 
The last box uses decay for the charge $1$ only. The reflection of the spins shows, for every $q$, that no harmonic of a spin has a larger mean than the first one (Proposition~\ref{gib:prop:harmonics}), so partial order is impossible once the magnetisation vanishes. Pfister's theory of the Gibbs states of these models \cite{Pfister1982} converts this into the statements about all Gibbs states and about the periodic ones. The comparison and the product inequality for higher charges give faster rates.

\paragraph{How to read the paper.} For the results, this section and Section~\ref{int:sec-results} are enough. A reader who wants to see one complete argument should read Sections~\ref{bel:sec} to~\ref{blk:sec}, which contain the decay theorem for even $q$ without any computer assistance. Sections~\ref{star:sec} and~\ref{allq:sec} can
be read independently of each other after these.
\relax\space%
\section{Comparison from below: the ordered side for even \texorpdfstring{$q$}{q}}\label{bel:sec}

In this section we show that, for even $q$, the clock model at coupling $K$ is at least as ordered as the Ising model at coupling $K\sin^2(\pi/q)$, and we read off order on $\Z^2$ at low temperature. The one idea is to reflect the spins in a line that is a symmetry axis of the set of the $q$ allowed directions and contains none of them. Every spin is then described by the pair of directions to which it belongs and by a sign that says which member of the pair it is; given the pairs, the signs form a ferromagnetic Ising model, whose couplings can be bounded from below. The only delicate point is that the line must avoid all $q$ directions. Such an axis exists for even $q$ and not for odd $q$, and it is the reason why the section is about even $q$. The method, and the resulting threshold on $\Z^2$, are due to Patrascioiu, Richard and Seiler~\cite{PatrascioiuRichardSeiler1990}; what we add is described after Theorem~\ref{thm:below}. The device of splitting a spin into a sign with respect to a reflection and a remaining variable is more general. It underlies the cluster algorithm of Wolff~\cite{Wolff1989}; Brower and Tamayo~\cite{BrowerTamayo1989} used the sign of a real field in this way, and Patrascioiu~\cite{Patrascioiu1990} the signs of the components of an $O(N)$ spin, with an extension to $\Z_{2N}$ models.
The decomposition of a spin into Ising signs and amplitudes, with Griffiths' inequalities applied for given amplitudes, is older: Kunz, Pfister and Vuillermot~\cite[Propositions~4 and~11]{KunzPfisterVuillermot1976} use it for correlation inequalities of vector spins and for a comparison of an anisotropic rotator with the Ising model; see also \cite[Theorem~2.1]{BenassiLeesUeltschi2017}.
Patrascioiu and Seiler~\cite{PatrascioiuSeiler1992} and Aizenman~\cite{Aizenman1994} applied it to the phase structure of two-dimensional spin models, and it is used for $\Z_N$ models, with $N$ even or odd, in the author's preprint~\cite[Section~4.2]{Q5}. We first fix the notation of the paper.

\subsection{The models and the notation}\label{bel:sec-notation}

\paragraph{Graphs.} A finite graph $G=(V,E)$ may have multiple edges and loops unless we say otherwise. A \emph{plane graph} is a finite graph with a fixed embedding in the plane; its faces include the unbounded one. The \emph{boundary walk} of a face of a connected plane graph is the closed walk that traverses its boundary. A vertex may occur in it several times, and each occurrence is called a \emph{corner}. The lattice $\Z^2$ carries its nearest-neighbour edges, and a finite subset of $\Z^2$ also denotes the subgraph it induces. We write $|x|$ for the Euclidean norm, $|x|_\infty=\max(|x_1|,|x_2|)$, and $e_1=(1,0)$, $e_2=(0,1)$.

\paragraph{The clock model and the plane rotator.} Let $q\ge2$. The spins are angles $\theta_x\in\Theta_q:=(2\pi/q)\Z_q$ with the uniform a priori measure, and we write $\theta_x=2\pi n_x/q$ with $n_x\in\Z_q$. Given couplings $K_e\ge0$, fields $h_x\ge0$ and a set $P$ of vertices \emph{pinned} at $\theta=0$, the Gibbs measure is
\begin{equation}\label{bel:eq-gibbs}
\mu(\theta)\ \propto\ \prod_{e=xy\in E}e^{K_e\cos(\theta_x-\theta_y)}\ \prod_{x\in V}e^{h_x\cos\theta_x}\ \prod_{x\in P}\mathbf 1[\theta_x=0],
\end{equation}
and $\langle\,\cdot\,\rangle_{q;K,h,P}$ is its expectation. The \emph{free} measure has $h=0$ and $P=\emptyset$; its expectation is $\langle\,\cdot\,\rangle_{q;K}$. For a uniform coupling $K$ the temperature is $T=1/K$. The plane rotator is the same model with $\theta_x\in\R/2\pi\Z$ and the uniform measure; we write $q=\infty$ for it. The two-point functions of the free measure are
\[
G(x,y)=\langle\cos(\theta_x-\theta_y)\rangle,\qquad G_k(x,y)=\langle\cos k(\theta_x-\theta_y)\rangle\quad(k\ge1),
\]
and we call $k$ the \emph{charge}. For finite $q$ we have $G_k=G_{q-k}$, so that $1\le k\le q/2$ suffices. We write $G_{k,R}$ where the graph $R$ must be visible, with $G_R=G_{1,R}$, and similarly $G^{(q)}$ for the number of states and $G(x,y;K)$ for the coupling.

\paragraph{The Ising model.} The Ising model has spins $s_x\in\{-1,1\}$ and the weight $\prod_{e=xy}e^{K_es_xs_y}\prod_xe^{h_xs_x}$, and `$+$ on $P$' means $s_x=1$ for $x\in P$. Its expectation is $\langle\,\cdot\,\rangle_{\mathrm I;K,h,P}$. On $\Z^2$ its critical coupling is $K_c=\frac12\ln(1+\sqrt2)$, and $\TI=1/K_c=2/\ln(1+\sqrt2)$.

\paragraph{One bond.} On a graph with a single edge of coupling $K$ the clock model has $\langle\cos(\theta_x-\theta_y)\rangle=t_q(K)$ with
\begin{equation}\label{bel:eq-tq}
t_q(K)=\frac{\sum_{n\in\Z_q}\cos(2\pi n/q)\,e^{K\cos(2\pi n/q)}}{\sum_{n\in\Z_q}e^{K\cos(2\pi n/q)}},\qquad t_\infty(K)=\frac{I_1(K)}{I_0(K)},
\end{equation}
where $I_n$ is the modified Bessel function. The function $t_q$ is strictly increasing, because its derivative is the variance of $\cos(\theta_x-\theta_y)$ on one bond; it vanishes at $K=0$, stays below $1$, and tends to $1$ as $K\to\infty$. For $q=4$ it equals $\tanh(K/2)$. An Ising bond of coupling $J$ has $\langle s_xs_y\rangle=\tanh J$. We therefore define the \emph{comparison coupling} $\Kt=\Kt(K)$ by $\tanh\Kt=t_q(K)$: it is the Ising coupling that reproduces the clock correlation on one bond. It is used from Section~\ref{bdy:sec} on.

\paragraph{Ginibre's inequalities.} On a finite product of copies of $\Theta_q$ and of circles, consider a measure with density proportional to $\exp\bigl(\sum_AK_A\cos(m_A\cdot\theta)\bigr)$, where $K_A\ge0$ and the $m_A$ are integer vectors. We call the exponent $-H$, and $H$ a \emph{Ginibre Hamiltonian}. Ginibre~\cite[Propositions~2 and~3 and Example~4]{Ginibre1970} proved that for all integer vectors $m,m'$
\begin{equation}\label{bel:eq-ginibre}
\langle\cos(m\cdot\theta)\rangle\ge0,\qquad
\langle\cos(m\cdot\theta)\cos(m'\cdot\theta)\rangle\ \ge\ \langle\cos(m\cdot\theta)\rangle\,\langle\cos(m'\cdot\theta)\rangle .
\end{equation}
Consequently $\langle\cos(m\cdot\theta)\rangle$ is non-decreasing in every $K_A$. In particular $G_k(x,y)$ does not decrease when an edge is added to the graph. The clock couplings and the fields $h_x\cos\theta_x$ are of this form. A pin at $\theta_x=0$ is the limit $h_x\to\infty$, so the inequalities hold with pins as well. For $q=2$ these are the inequalities of Griffiths, Kelly and Sherman for the Ising model~\cite{Griffiths1967,KellySherman1968}; we refer to the monotonicity of Ising correlations in the couplings, fields and pins as \emph{Griffiths' inequality}.

\paragraph{Infinite volume.} Let $\Lambda_L=[-L,L]^2\cap\Z^2$, with uniform coupling $K$. By~\eqref{bel:eq-ginibre} the function $G_{k,R}(x,y)$ does not decrease when the finite subgraph $R$ of $\Z^2$ grows, so that
\begin{equation}\label{bel:eq-free}
\Gf_k(x,y)=\lim_{L\to\infty}G_{k,\Lambda_L}(x,y)=\sup_{R}G_{k,R}(x,y)
\end{equation}
exists; being a supremum over all finite subgraphs, it is invariant under the translations and the symmetries of $\Z^2$. It is the two-point function of charge $k$ of the \emph{free state}, and $\Gf=\Gf_1$. The \emph{$0$-boundary} measure $\langle\,\cdot\,\rangle^0_\Lambda$ in $\Lambda$ is the clock model on $\Lambda$ together with its outer vertex boundary $\partial\Lambda$, with $P=\partial\Lambda$. Its limit $\langle\,\cdot\,\rangle^0$ along the boxes exists, and it is a translation-invariant and extremal Gibbs state with $\langle\sin\theta_0\rangle^0=0$~\cite[(3.2)--(3.4) and Corollary~3.2]{Pfister1982}. We write $m^0(T)=\langle\cos\theta_0\rangle^0$ for its magnetisation.

\subsection{The comparison}

Let $q\ge4$ be even. Then $\sin^2(\pi/q)$ enters for the following reason. The line through the origin at angle $\pi/q$ lies halfway between two neighbouring directions of $\Theta_q$, and it contains no direction of $\Theta_q$. The spins closest to it have a component of length $\sin(\pi/q)$ perpendicular to it. A bond couples the perpendicular components of its two ends, and so the signs of these components are coupled with strength at least $K\sin(\pi/q)\cdot\sin(\pi/q)$.

\begin{theorem}[Comparison with the Ising model from below]\label{thm:below}
Let $q\ge4$ be even and $c=\sin^2(\pi/q)$. Let $G$ be a finite graph, possibly with multiple edges, with couplings $K_e\ge0$, fields $h_x\ge0$ and a set $P$ of vertices pinned at $\theta=0$. Then for every vertex $x$
\[
\langle\cos\theta_x\rangle_{q;K,h,P}\ \ge\ \langle s_x\rangle_{\mathrm I;\,cK,\,ch,\,+\text{ on }P}\ \ge\ 0 .
\]
\steps{}
\end{theorem}

The conditional Ising model behind this theorem is that of Patrascioiu, Richard and Seiler~\cite[(10)]{PatrascioiuRichardSeiler1990}. For the free two-point function they obtain in this way, by Griffiths' inequality, the bound $G(x,y)\ge2\sin^2(\pi/q)\,\langle s_xs_y\rangle_{\mathrm I;cK}$~\cite[(11)]{PatrascioiuRichardSeiler1990}, written here for the scalar product of the spins instead of one component. The one-point form above differs in two respects. It allows fields and pinned vertices, hence boundary conditions; and, since one compares with a pinned spin whose direction is known, the factor $2\sin^2(\pi/q)$, which is smaller than $1$ for $q\ge6$, disappears.

\begin{proof}
For $x\in P$ both sides equal $1$. Let $\ell=(\cos\frac\pi q,\sin\frac\pi q)$ be the unit vector along the line, let $u=(\sin\frac\pi q,-\cos\frac\pi q)$ be the unit vector perpendicular to it, and let $R\colon\theta\mapsto2\pi/q-\theta$ be the reflection in the line. Write $S_x=(\cos\theta_x,\sin\theta_x)$ and
\[
a_x=|S_x\cdot u|=|\sin(\theta_x-\pi/q)|,\qquad \sigma_x=\operatorname{sign}(S_x\cdot u).
\]

\emph{Every spin is a pair and a sign.} The map $R$ sends $\Theta_q$ to itself. It has no fixed point there: $2\pi j/q=\pi/q+k\pi$ would mean $2j=1+kq$, which is impossible for even $q$. So the orbits of $R$ on $\Theta_q$ are pairs. The two members of a pair have the same component $S\cdot\ell$ and the same $a$, and opposite signs $\sigma$. Moreover
\begin{equation}\label{bel:eq-amin}
a_x\ \ge\ \min_{j\in\Z}\Bigl|\sin\frac{(2j-1)\pi}q\Bigr|=\sin\frac\pi q .
\end{equation}

\emph{Given the pairs, the signs form an Ising model.} We have
\[
\cos(\theta_x-\theta_y)=S_x\cdot S_y=(S_x\cdot\ell)(S_y\cdot\ell)+a_xa_y\sigma_x\sigma_y,\qquad
\cos\theta_x=\cos\tfrac\pi q\,(S_x\cdot\ell)+\sin\tfrac\pi q\,a_x\sigma_x ,
\]
the second because $(1,0)=\cos\frac\pi q\,\ell+\sin\frac\pi q\,u$. A pinned vertex has $S\cdot u=\sin\frac\pi q$, that is, $a=\sin\frac\pi q$ and $\sigma=+1$. Condition on the $R$-orbits of all unpinned spins. The signs are then uniform a priori, and up to a factor that depends only on the orbits their weight is the exponential of
\[
\sum_{\substack{e=xy\\x,y\notin P}}K_ea_xa_y\,\sigma_x\sigma_y+\sum_{x\notin P}\Bigl(h_x\sin\tfrac\pi q\,a_x+\sum_{\substack{e=xz\\z\in P}}K_e\sin\tfrac\pi q\,a_x\Bigr)\sigma_x .
\]
By~\eqref{bel:eq-amin} the coupling of the edge $e$ is at least $cK_e$, and the field at $x$ is at least $ch_x+\sum_{e=xz,\,z\in P}cK_e$. The model with exactly these smaller couplings and fields is the Ising model with couplings $cK$, fields $ch$ and $+$ on $P$, in which the pinned neighbours act as fields.

\emph{Griffiths' inequality.} Hence the conditional expectation of $\sigma_x$ is at least $m:=\langle s_x\rangle_{\mathrm I;cK,ch,+\text{ on }P}\ge0$ for every choice of the orbits. Since $a_x$ is determined by the orbits and $m\ge0$,
\[
\langle S_x\cdot u\rangle_{q;K,h,P}=\bigl\langle a_x\,\E[\sigma_x\mid\text{orbits}]\bigr\rangle_{q;K,h,P}\ \ge\ \sin\tfrac\pi q\;m .
\]

\emph{Back to the cosine.} The reflection $\theta\mapsto-\theta$ of all spins preserves $\Theta_q$, the couplings, the fields and the pins, so $\langle\sin\theta_x\rangle=0$. As $S_x\cdot u=\sin\frac\pi q\cos\theta_x-\cos\frac\pi q\sin\theta_x$, the left side is $\sin\frac\pi q\,\langle\cos\theta_x\rangle$. We divide by $\sin\frac\pi q>0$.
\steps{}
\end{proof}

\begin{corollary}[Two-point functions]\label{cor:below2pt}
Let $q\ge4$ be even and $c=\sin^2(\pi/q)$. For the free measure on any finite graph with couplings $K_e\ge0$,
\[
G(x,y)\ \ge\ \langle s_xs_y\rangle_{\mathrm I;\,cK}\qquad\text{for all vertices }x,y .
\]
For $q=4$ this is an equality.
\steps{}
\end{corollary}

This is the inequality~\cite[(11)]{PatrascioiuRichardSeiler1990} of Patrascioiu, Richard and Seiler with the factor $1$ in place of $2\sin^2(\pi/q)$.

\begin{proof}
The free measure is invariant under a common rotation of all spins by a multiple of $2\pi/q$. So $G(x,y)$ is the expectation of $\cos\theta_x$ when $y$ is pinned at $0$. Theorem~\ref{thm:below} with $P=\{y\}$ and $h=0$ bounds it from below by $\langle s_x\rangle_{\mathrm I;cK,+\text{ at }y}$, which is $\langle s_xs_y\rangle_{\mathrm I;cK}$ by the spin-flip symmetry. For $q=4$ write $\cos\theta_x=\frac12(\sigma_x+\tau_x)$ and $\sin\theta_x=\frac12(\sigma_x-\tau_x)$ with $\sigma_x,\tau_x\in\{-1,1\}$. Then $\cos(\theta_x-\theta_y)=\frac12(\sigma_x\sigma_y+\tau_x\tau_y)$: the model is a pair of independent Ising models at the couplings $K/2=cK$, and $G(x,y)=\langle s_xs_y\rangle_{\mathrm I;K/2}$.
That the four-state clock model is a pair of independent Ising models is due to Suzuki~\cite[(16)--(19)]{Suzuki1967}, for any dimension and range of the interaction; see also Aizenman and Simon~\cite{AizenmanSimon1980} and \cite[(5.12)--(5.13)]{Pfister1982}.
\steps{}
\end{proof}

\subsection{Order on the square lattice}

For the Ising model on $\Z^2$ let $m^*(K)=\lim_L\langle s_0\rangle_{\mathrm I;K,+\text{ on }\partial\Lambda_L}$ be the spontaneous magnetisation. It is positive for $K>K_c$, where $m^*(K)=(1-\sinh(2K)^{-4})^{1/8}$.
This formula was announced by Onsager, and the first published proof is due to Yang~\cite[(96)]{Yang1952}; see~\cite[(1.51) and note~9 to Chapter~1]{FriedliVelenik2017}. Only the positivity is used in the proofs, and it also follows from~\cite[Theorem~1]{BeffaraDuminilCopin2012a} for cluster weight $2$. The comparison transfers this order to the clock model whenever $K\sin^2(\pi/q)>K_c$. That threshold is equation~(12) of Patrascioiu, Richard and Seiler~\cite{PatrascioiuRichardSeiler1990}, who state it as long-range order of the two-point function. The next theorem gives it in the form in which we use it, with the magnetisation and the Gibbs states.

\begin{theorem}[Order at low temperature for even $q$]\label{thm:order-even}
Let $q\ge4$ be even, $c=\sin^2(\pi/q)$, and $T<c\,\TI$, that is, $cK>K_c$. Then on $\Z^2$:
\begin{enumerate}
\item[(a)] $m^0(T)\ge m^*(cK)>0$;
\item[(b)] there are at least $q$ distinct extremal Gibbs states;
\item[(c)] $\displaystyle\liminf_{|x-y|\to\infty}\Gf(x,y)\ \ge\ m^*(cK)^2>0$.
\end{enumerate}
\steps{}
\end{theorem}

\begin{proof}
(a) Apply Theorem~\ref{thm:below} to $\Lambda_L\cup\partial\Lambda_L$ with $P=\partial\Lambda_L$ and $h=0$. The magnetisation at the origin of the clock model is at least $\langle s_0\rangle_{\mathrm I;cK,+\text{ on }\partial\Lambda_L}$. By Griffiths' inequality the latter decreases to its limit $m^*(cK)$ as $L$ grows, so it is at least $m^*(cK)$. Let $L\to\infty$.

(b) By (a) and $\langle\sin\theta_0\rangle^0=0$ the state $\langle\,\cdot\,\rangle^0$ has $\langle\cos\theta_0\rangle^0>0$. By the extremal decomposition some extremal Gibbs state $\nu$ has $\nu(\cos\theta_0)>0$; one may take $\nu=\langle\,\cdot\,\rangle^0$, which is itself extremal. So the vector $v=(\nu(\cos\theta_0),\nu(\sin\theta_0))$ is not zero. The model is invariant under the rotations of all spins by $2\pi j/q$, $0\le j<q$. The images of $\nu$ under these rotations are extremal Gibbs states, and their magnetisation vectors are the rotations of $v$ by $2\pi j/q$. These are pairwise distinct because $v\ne0$.

(c) Corollary~\ref{cor:below2pt} holds on each box, and both sides increase with the box. In the limit $\Gf(x,y)\ge\langle s_xs_y\rangle^{\mathrm f}_{\mathrm I;cK}$, where the right side belongs to the free Ising state on $\Z^2$. All Gibbs states of the Ising model on $\Z^2$ are mixtures of the two states $\langle\,\cdot\,\rangle^+$ and $\langle\,\cdot\,\rangle^-$ with plus and minus boundary conditions. This is due to Aizenman~\cite{Aizenman1980} and, independently, Higuchi~\cite{Higuchi1981}; see the theorem in Section~1 of~\cite{GeorgiiHiguchi2000}, where both are credited and another proof is given. The free state is invariant under the spin flip, so it is the mixture with equal weights. By Griffiths' second inequality $\langle s_xs_y\rangle^+\ge\langle s_x\rangle^+\langle s_y\rangle^+=m^*(cK)^2$, and the state $\langle\,\cdot\,\rangle^-$ gives the same value of $\langle s_xs_y\rangle$.
\steps{}
\end{proof}

Table~\ref{bel:tab} evaluates the threshold $\TI\sin^2(\pi/q)$. As $\sin^2(\pi/q)<\pi^2/q^2$ and the two are asymptotically equal, $q^2\,\TI\sin^2(\pi/q)$ tends to $\pi^2\TI=22.3959\ldots$ as $q\to\infty$. For $q=4$ the threshold $\TI/2$ is the exact critical temperature, by the equality in Corollary~\ref{cor:below2pt}. For $q=6,8,10,12$ the threshold is raised in Theorem~\ref{thm:order-star}, by summing over the spins of one sublattice before the comparison is made.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccccc@{}}
\toprule
$q$ & 6 & 8 & 10 & 12 & 16\\
\midrule
$\TI\sin^2(\pi/q)$ & 0.5672963 & 0.3323144 & 0.2166879 & 0.1520065 & 0.0863657\\
\bottomrule
\end{tabular}
\caption{The model is ordered for $T$ up to and including the value shown (Theorem~\ref{thm:order-even}; the threshold is that of~\cite[(12)]{PatrascioiuRichardSeiler1990}). The values are rounded down, so they lie inside the open range of the theorem.}\label{bel:tab}
\end{table}

\subsection{Odd \texorpdfstring{$q$}{q}}

For odd $q$ the reflection argument has no direct analogue. Every reflection that preserves $\Theta_q$ fixes one of its directions, and every line through the origin has a direction of $\Theta_q$ within the angle $\pi/(2q)$. A weaker statement follows by comparing the $q$-state model with the $2q$-state model. The tool is the following domination, which is Lemma~5.1 of Pfister~\cite{Pfister1982}; he states it for the $0$-boundary state on the infinite lattice. We need it in finite volume, where the proof is the same.

\begin{lemma}[A clock model dominates every refinement of it]\label{bel:lem-subgroup}
Let $N=rk$ with positive integers $r,k$. Let $H$ be a Ginibre Hamiltonian for finitely many spins with values in $\Theta_N$, possibly with pins at $0$. Then for every integer vector $m$
\[
\langle\cos(m\cdot\theta)\rangle_{N,H}\ \le\ \langle\cos(m\cdot\theta)\rangle_{r,H},
\]
where on the right the spins take values in the subset $\Theta_r=(2\pi/r)\Z_r$ of $\Theta_N$ and $H$ is the same function restricted to it.
\steps{}
\end{lemma}

\begin{proof}
Add the term $\lambda\sum_x\cos(r\theta_x)$, $\lambda\ge0$, to $-H$. The result is again of the form required for~\eqref{bel:eq-ginibre}, so $\langle\cos(m\cdot\theta)\rangle$ is non-decreasing in $\lambda$. At $\lambda=0$ it is the left side. For $\theta=2\pi s/N$ we have $\cos(r\theta)=\cos(2\pi s/k)$, which equals $1$ if and only if $k$ divides $s$, that is, if and only if $\theta\in\Theta_r$. The state space is finite. So as $\lambda\to\infty$ the measure concentrates on the configurations with all spins in $\Theta_r$, with relative weights $e^{-H}$, and the limit is the right side.
\steps{}
\end{proof}

\begin{remark}[Order for odd $q$, in a weak form]\label{bel:rem-odd}
Let $q$ be odd. Lemma~\ref{bel:lem-subgroup} with $N=2q$ and $r=q$, followed by Theorem~\ref{thm:below} for the $2q$-state model, shows that Theorem~\ref{thm:below} and the inequality of Corollary~\ref{cor:below2pt} hold for the $q$-state model with $\sin^2(\pi/(2q))$ in place of $\sin^2(\pi/q)$. The proof of Theorem~\ref{thm:order-even} then gives its statements (a) to (c) with $c=\sin^2(\pi/(2q))$. For $q=5$ this is order for $T<\TI\sin^2(\pi/10)$, whose value is $0.2166879$ (rounded down). The loss against even $q$, a factor between $3.6$ and $4$ for $q\ge5$, comes from the method: a direction of $\Theta_q$ always lies within the angle $\pi/(2q)$ of the reflecting line, so couplings as small as $K\sin^2(\pi/(2q))$ do occur between the signs.
\steps{}
\end{remark}
\relax\space%
\section{The boundary comparison on a face}\label{bdy:sec}

In this section we bound correlations of the clock model from above by Ising correlations, for points on the boundary of one face of a plane graph. The Ising coupling is $\Kt$ with $\tanh\Kt=t_q(K)$, which reproduces the clock correlation on a single bond; since the graph may be a single bond, no smaller coupling is possible. The one idea is to apply the reflection of Section~\ref{bel:sec} to the dual model. Duality turns a correlation at the boundary of a face into the ratio of the probabilities of two neighbouring heights at one vertex of the dual graph. A reflection exchanges these two heights and has no fixed point when $q$ is even, and given the reflection orbits the dual model is a ferromagnetic Ising model. The difficulty lies in the dual weights. The comparison is sharp on one bond only if, among all pairs of consecutive heights, the pair $0,1$ has the smallest ratio of weights, and the proof of this needs an argument of its own (Lemma~\ref{bdy:lem-weights}).

\subsection{The two theorems}

\begin{theorem}[Boundary comparison]\label{thm:boundary}
Let $q\ge4$ be even, or $q=\infty$. Let $G$ be a finite connected plane graph, possibly with multiple edges, with couplings $K_e\ge0$, and let $x_1,\dots,x_{2n}$ be distinct vertices met in this cyclic order along the boundary walk of one face. Let $\tanh\Kt_e=t_q(K_e)$. Then
\begin{equation}\label{bdy:eq-main}
0\ \le\ \Bigl\langle\cos\Bigl(\sum_{j=1}^{2n}(-1)^j\theta_{x_j}\Bigr)\Bigr\rangle_{q;K}\ \le\ \langle s_{x_1}s_{x_2}\cdots s_{x_{2n}}\rangle_{\mathrm I;\Kt} .
\end{equation}
In particular $G(x,y)\le\langle s_xs_y\rangle_{\mathrm I;\Kt}$ whenever $x$ and $y$ lie on the boundary of a common face. For $q=4$, and also when $G$ is a tree, the second inequality is an equality.
\steps{}
\end{theorem}

For the plane rotator, where $\tanh\Kt_e=I_1(K_e)/I_0(K_e)$, the two-point comparison of Theorem~\ref{thm:boundary} is stated for all pairs of vertices of a finite connected plane multigraph, without the condition on a common face, in the preprint of McBee~\cite[Theorem~1.1]{McBee2026}. Our proof uses the common face in the duality step.

The second theorem concerns higher charges. The Ising correlation is raised to the power of the charge.

\begin{theorem}[Boundary comparison for higher charges]\label{thm:boundary-k}
Let $q\ge4$ be even, let $G$ be a finite connected plane graph, possibly with multiple edges, with couplings $K_e\ge0$, and let $x\ne y$ be vertices on the boundary of one face. Then for $1\le k\le q/2$
\begin{equation}\label{bdy:eq-main-k}
0\ \le\ G_k(x,y)\ \le\ \bigl(\langle s_xs_y\rangle_{\mathrm I;\Kt}\bigr)^k,\qquad \tanh\Kt_e=t_q(K_e).
\end{equation}
More generally, let $x_1,\dots,x_{2n}$ be distinct vertices met in this cyclic order along the boundary walk of one face, as in Theorem~\ref{thm:boundary}. Then for $1\le k\le q/2$
\begin{equation}\label{bdy:eq-main-nk}
0\ \le\ \Bigl\langle\cos\Bigl(k\sum_{j=1}^{2n}(-1)^j\theta_{x_j}\Bigr)\Bigr\rangle_{q;K}\ \le\ \bigl(\langle s_{x_1}s_{x_2}\cdots s_{x_{2n}}\rangle_{\mathrm I;\Kt}\bigr)^k .
\end{equation}
For the plane rotator both bounds hold for every $k\ge1$.
\steps{}
\end{theorem}

For finite $q$ and $q/2<k<q$ the identity $G_k=G_{q-k}$ gives the bound with the exponent $q-k$.

\paragraph{The route.} The proof has four stages, listed in Table~\ref{bdy:tab-stages}. The fourth combines the first three, and it gives both theorems at once.

\begin{table}[ht]
\centering
\begin{tabular}{@{}p{0.31\textwidth}p{0.62\textwidth}@{}}
\toprule
stage & purpose\\
\midrule
Duality on a face (Proposition~\ref{prop:duality}) & writes the correlation as a ratio of two partition functions of a height model on the dual graph; for the Ising model the same dual graph appears\\
\addlinespace
Reflection of the heights (Lemma~\ref{bdy:lem-reflection}) & bounds the ratio of the probabilities of the heights $1$ and $0$ by an Ising ratio, for any weights that do not increase with the height difference\\
\addlinespace
The dual weights (Lemma~\ref{bdy:lem-weights}) & shows that the dual weights of the clock model decrease, and that the Ising coupling in the previous stage is the dual of $\Kt$\\
\addlinespace
One unit of charge at a time (Section~\ref{bdy:sec-proof}) & writes the ratio for charge $k$ as a product of $k$ ratios of neighbouring heights, and bounds each of them by the Ising correlation\\
\bottomrule
\end{tabular}
\caption{The stages of the proof of Theorems~\ref{thm:boundary} and~\ref{thm:boundary-k}.}\label{bdy:tab-stages}
\end{table}

\subsection{Duality on a face}\label{bdy:sec-duality}

The \emph{dual weight} of a bond of coupling $K$ is the Fourier transform of its Boltzmann weight,
\begin{equation}\label{bdy:eq-B}
B_K(d)=\sum_{n\in\Z_q}e^{K\cos(2\pi n/q)}\cos\frac{2\pi nd}q=q\sum_{j\in\Z}I_{d+qj}(K),\qquad d\in\Z_q ;
\end{equation}
the second expression follows from $e^{K\cos\varphi}=\sum_{n\in\Z}I_n(K)e^{in\varphi}$. So $B_K$ is even, $B_K(d)>0$ for $K>0$, and by~\eqref{bel:eq-tq}
\begin{equation}\label{bdy:eq-tB}
t_q(K)=\frac{B_K(1)}{B_K(0)} .
\end{equation}
For $q=\infty$ we put $B_K(d)=I_d(K)$, $d\in\Z$, and~\eqref{bdy:eq-tB} holds as well.

Let $F$ be a face of a finite connected plane graph $G$, and let $x_1,\dots,x_{2n}$ be distinct vertices with chosen corners on the boundary walk of $F$, met in this cyclic order along the walk. Place a new vertex $o$ inside $F$ and join it to the chosen corners by non-crossing arcs. The arcs split $F$ into $2n$ \emph{sectors} $S_1,\dots,S_{2n}$, where $S_j$ lies between the arcs to $x_j$ and $x_{j+1}$ (and $S_{2n}$ between those to $x_{2n}$ and $x_1$). Let $G^\dagger$ be the graph whose vertices are the sectors and the faces of $G$ other than $F$, with one edge $e^*$ for every edge $e$ of $G$, which joins the sectors or faces on the two sides of $e$. See Figure~\ref{fig:sectors}.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.8\textwidth]{fig_sectors.pdf}
\caption{Duality on a face: (a) a graph $G$ with outer face $F$; arcs (dashed) from a point $o$ of $F$ to the marked vertices $x_1,\dots,x_4$, which carry the charges $-k,+k,-k,+k$, split $F$ into the sectors $S_1,\dots,S_4$ ($S_3$ is the unbounded one). (b) The dual graph $G^\dagger$: one vertex for each bounded face of $G$ and for each sector, and one dual edge across each edge of $G$. In Proposition~\ref{prop:duality} the correlation is the ratio of the partition function with the heights $k$ on $S_1,S_3$ and $0$ on $S_2,S_4$ to the one with height $0$ on all sectors. (c) The odd sectors merged into one vertex $b$ and the even ones into one vertex $A$.}\label{fig:sectors}
\end{figure}
\relax\space%
\begin{proposition}[Duality on a face]\label{prop:duality}
Let $q\ge2$, let $G$ be a finite connected plane graph with $K_e>0$ for every edge, let $x_1,\dots,x_{2n}$ and $G^\dagger$ be as above, and let $k\in\Z$. Consider the height model with values $\phi\in\Z_q$ on the vertices of $G^\dagger$ and the weight $B_{K_e}(\phi_u-\phi_v)$ on the edge $e^*=uv$; let $Z^\dagger[\,\cdot\,]$ be its partition function under the constraint in the bracket. Then
\begin{equation}\label{bdy:eq-duality}
\Bigl\langle\cos\Bigl(k\sum_{j=1}^{2n}(-1)^j\theta_{x_j}\Bigr)\Bigr\rangle_{q;K}
=\frac{Z^\dagger[\phi=0\text{ on the even sectors},\ \phi=k\text{ on the odd sectors}]}{Z^\dagger[\phi=0\text{ on all sectors}]}\ >0 .
\end{equation}
\steps{}
\end{proposition}

This duality is of the type introduced by Kadanoff and Ceva~\cite{KadanoffCeva1971} for the Ising model, where a spin correlation corresponds to disorder variables, that is, to a line of modified bonds, in the dual model; Dub\'edat~\cite[Section~2.2]{Dubedat2011} treats pairs of spin and disorder variables for finite abelian groups, and for the plane rotator the correspondence, with arbitrary heights on the outer face and hence with several points and charges, is Lemma~3.2 of Durand and Lammers~\cite{DurandLammers2026}.
For partition functions of models with several spin states see Wegner~\cite{Wegner1973}, Wu and Wang~\cite{WuWang1976}, Gruber, Hintermann and Merlini~\cite[Part~III, Chapter~4]{GruberHintermannMerlini1977} and the review of Savit~\cite{Savit1980}. For two vertices on the boundary of a box, $k=1$ and $q=5$ the identity is Proposition~5.2 of the author's preprint~\cite{Q5}. For the clock model with general $q$ we did not find the form stated here in the works we opened. We give a proof in Appendix~\ref{bdy:app-duality} because the sectors, the corners and the charge $k$ must be followed with care. The idea is this. Expanding every Boltzmann weight into its Fourier series turns the correlation into a sum over currents on the edges, with sources $\pm k$ at the points $x_j$. The arcs to $o$ carry the source currents away, so that the extended current is a circulation on a connected plane graph. A circulation on such a graph is the gradient of a height function on the faces, and the current on an arc is the jump of the height between two neighbouring sectors. The alternation of the signs is what makes the heights of the sectors alternate between two values.

For the plane rotator the heights are integers, and the partition functions are infinite sums. The proof of Proposition~\ref{prop:duality} counts circulations and gradients, which makes no sense over $\Z$. We therefore obtain the rotator case as a limit. It is needed only in Section~\ref{star:sec}; the two theorems of the present section pass to $q=\infty$ in the inequality itself.

\begin{proposition}[Duality on a face for the plane rotator]\label{bdy:prop-duality-rotator}
Let $G$, $K_e>0$, $x_1,\dots,x_{2n}$ and $G^\dagger$ be as in Proposition~\ref{prop:duality}, and let $k\in\Z$. Then \eqref{bdy:eq-duality} holds for $q=\infty$, where the heights $\phi$ take values in $\Z$ and the edge $e^*=uv$ carries the weight $I_{\phi_u-\phi_v}(K_e)$. The two partition functions on the right side are convergent sums of positive terms.
\end{proposition}
\steps{}

For vertices on the outer face of a graph without leaves this also follows from \cite[Lemma~3.2]{DurandLammers2026}. Our proof is in Appendix~\ref{bdy:app-duality-rotator}. On a fixed finite graph both sides of \eqref{bdy:eq-duality} converge as $q\to\infty$; the point to check is that no weight escapes to large heights. One can also argue directly over $\Z$: that every integer-valued circulation on a connected plane graph is the gradient of an integer-valued height function is shown by McBee~\cite[proof of Lemma~3.1]{McBee2026}.

For $q=2$ the clock model is the Ising model, since $\cos(\theta_x-\theta_y)=s_xs_y$ and $\cos(\sum_j(-1)^j\theta_{x_j})=\prod_js_{x_j}$. In that case $B_K(0)=2\cosh K$ and $B_K(1)=2\sinh K$, and the height model is an Ising model with the Kramers--Wannier dual coupling $K^*$~\cite{KramersWannier1941}, defined by
\begin{equation}\label{bdy:eq-KW}
e^{-2K^*}=\tanh K .
\end{equation}

\paragraph{A worked case: the square.} Let $G$ be the $4$-cycle with equal couplings $K>0$, and let $x,y$ be neighbours. Take for $F$ the unbounded face. Three edges separate one sector from the inner face and one edge separates the other sector from it. If $j$ denotes the height of the inner face, \eqref{bdy:eq-duality} reads
\begin{equation}\label{bdy:eq-square}
G_k(x,y)=\frac{\sum_{j\in\Z_q}B_K(j)^3\,B_K(j-k)}{\sum_{j\in\Z_q}B_K(j)^4}\,,\qquad
\langle s_xs_y\rangle_{\mathrm I;\Kt}=\frac{t+t^3}{1+t^4},\quad t=t_q(K),
\end{equation}
the second formula being the case $q=2$, where $B(1)/B(0)=t$. For $q=6$ and $K=0.9234$, a value that returns in Theorem~\ref{thm:instances}, this gives the following numbers, to the digits shown.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
charge $k$ & 1 & 2 & 3\\
\midrule
$G_k(x,y)$ & 0.47050 & 0.12127 & 0.04044\\
bound $(\langle s_xs_y\rangle_{\mathrm I;\Kt})^k$ & 0.47747 & 0.22798 & 0.10885\\
\bottomrule
\end{tabular}
\end{center}
At charge one the bound is close. At higher charges it is far from sharp, for a reason given at the end of Section~\ref{bdy:sec-proof}.

\subsection{Reflection of the heights}\label{bdy:sec-reflection}

The next lemma is the counterpart of Theorem~\ref{thm:below} for height models. It does not need planarity, and the weights can be arbitrary as long as they do not increase with the distance of the heights. For $d\in\Z_q$ let $|d|_q\in\{0,\dots,\lfloor q/2\rfloor\}$ be the circular distance of $d$ from $0$.

The reflection is $R\colon\phi\mapsto1-\phi$ on $\Z_q$. It exchanges the heights $0$ and $1$ in which we are interested. For even $q$ it has no fixed point, because $2\phi=1$ has no solution modulo $q$. Its orbits are the pairs $\{-a,1+a\}$, $a=0,1,\dots,q/2-1$. We say that the height $-a$ has the sign $+$ and that $1+a$ has the sign $-$. Reflections of random height functions are used in the same way in cluster algorithms and in proofs about random surfaces; see the discussion by Cohen-Alloro and Peled~\cite{CohenAlloroPeled2020}.
For random Lipschitz functions the Ising model of the signs, for given absolute values, is described by Karrila~\cite[Lemma~2.1]{Karrila2023}, with the reflection $h\mapsto-h$.

\begin{lemma}[Reflection of the heights]\label{bdy:lem-reflection}
Let $q\ge4$ be even. Let $X$ be a finite graph, possibly with multiple edges and loops, whose edges carry weights $W_e\colon\Z_q\to(0,\infty)$ that are even and non-increasing in the circular distance. Let $A$ be a non-empty set of vertices pinned at one height $-a_0$ with $0\le a_0\le q/2-1$, and let $b$ be an unpinned vertex. Put
\begin{equation}\label{bdy:eq-kappa}
\kappa_e=\min_{0\le m\le q/2-1}\ \frac12\ln\frac{W_e(m)}{W_e(m+1)}\ \ge0 .
\end{equation}
Then
\[
\frac{\PP_X(\phi_b=1)}{\PP_X(\phi_b=0)}\ \le\ \frac{\PP_{\mathrm I}(s_b=-1)}{\PP_{\mathrm I}(s_b=+1)},
\]
where $\PP_X$ is the height model on $X$ with these pins, and $\PP_{\mathrm I}$ is the Ising model on $X$ with couplings $\kappa_e$ and $+$ on $A$.
\steps{}
\end{lemma}

If $b$ is not joined to $A$ in $X$, both ratios are $1$, because reflecting all heights in the component of $b$ exchanges the two events and preserves the weight. The case $a_0=0$, with the pins at height $0$, is the one used for charge one; the other values of $a_0$ serve the higher charges. What matters about the pins is only that they have the sign $+$.

\begin{proof}
Condition on the orbits $a_v$ of all unpinned vertices $v$; for $v\in A$ the orbit is $a_0$ and the sign is $+$. The two heights in an orbit have equal a priori weight. Consider an edge $e=uv$. If $u$ and $v$ have equal signs, then $\phi_u-\phi_v=\pm(a_u-a_v)$; if they have opposite signs, then $\phi_u-\phi_v=\pm(a_u+a_v+1)$. So, given the orbits, the signs form an Ising model without external field, with $+$ on $A$ and the couplings
\[
J_e=\frac12\ln\frac{W_e(a_u-a_v)}{W_e(a_u+a_v+1)} .
\]

We claim $J_e\ge\kappa_e$. Let $m=|a_u-a_v|$, which is at most $q/2-1$. The circular distance of $a_u+a_v+1$ is the smaller one of $a_u+a_v+1$ and $q-(a_u+a_v+1)$. The first is at least $m+1$. The second is at least $m+1$ as well, because $a_u+a_v+|a_u-a_v|=2\max(a_u,a_v)\le q-2$. By monotonicity $W_e(a_u+a_v+1)\le W_e(m+1)$, hence $J_e\ge\frac12\ln[W_e(m)/W_e(m+1)]\ge\kappa_e$.

The event $\phi_b\in\{0,1\}$ says that $b$ is in the orbit $a_b=0$, and then $\phi_b=0$ is the sign $+$ and $\phi_b=1$ the sign $-$. Let $\rho$ be the ratio on the right side of the lemma. For every choice of the orbits with $a_b=0$, Griffiths' inequality shows that the conditional expectation $M$ of the sign of $b$ is at least its value in the Ising model with couplings $\kappa_e$ and $+$ on $A$. The function $M\mapsto(1-M)/(1+M)$ is decreasing, so
\[
\PP_X(\phi_b=1\mid\text{orbits})\ \le\ \rho\;\PP_X(\phi_b=0\mid\text{orbits}).
\]
Averaging both sides over the orbits with $a_b=0$ gives the lemma.
\steps{}
\end{proof}

\subsection{The dual weights}\label{bdy:sec-weights}

To apply the lemma to $W_e=B_{K_e}$ we must know that $B_K$ decreases with the circular distance, and we must find the minimum in~\eqref{bdy:eq-kappa}. A minimum at $m=0$ gives $e^{-2\kappa}=B_K(1)/B_K(0)=t_q(K)=\tanh\Kt$, which by~\eqref{bdy:eq-KW} is the dual of the coupling $\Kt$ we want. A minimum elsewhere would give a weaker comparison.

\begin{lemma}[The first step has the smallest ratio]\label{bdy:lem-weights}
Let $q\ge4$ be even, $K>0$ and $1\le m\le q/2-1$. Then
\begin{equation}\label{bdy:eq-weights}
B_K(1)\,B_K(m)\ \ge\ B_K(0)\,B_K(m+1).
\end{equation}
Consequently $B_K$ is positive and strictly decreasing on $\{0,1,\dots,q/2\}$, and
\[
\min_{0\le m\le q/2-1}\frac{B_K(m)}{B_K(m+1)}=\frac{B_K(0)}{B_K(1)}=\frac1{t_q(K)} .
\]
\steps{}
\end{lemma}

The proof is in Appendix~\ref{bdy:app-weights}. Its idea is probabilistic. Up to a constant factor, $B_K(d)$ is the probability that a random walk on $\Z$ is at $d$ modulo $q$ at time $K$. The two products in~\eqref{bdy:eq-weights} are then probabilities of events for two independent walks. In the coordinates given by the sum and the difference of the two walks, which are again independent given the number of jumps, the two events are related by a reflection, and what the reflection leaves over has a sign. For $q=4$ and $m=1$ there is equality:
\begin{equation}\label{bdy:eq-q4}
B_K(1)^2=B_K(0)B_K(2)\qquad(q=4),
\end{equation}
because $B_K(0)=4\cosh^2(K/2)$, $B_K(1)=4\sinh(K/2)\cosh(K/2)$ and $B_K(2)=4\sinh^2(K/2)$.

\begin{remark}[The dual weights of the plane rotator]\label{bdy:rem-rotator}
For $q=\infty$ the heights are integers and the dual weights are $I_d(K)$, $d\in\Z$. Here $I_m(K)/I_{m+1}(K)\ge I_0(K)/I_1(K)$ for all $m\ge0$ and $K>0$, because $n\mapsto I_n(K)$ is log-concave on $\Z$:
$e^{-K}I_n(K)$ is the probability that the difference of two independent Poisson variables of mean $K/2$ equals $n$~\cite{Skellam1946}, and a convolution of log-concave sequences is log-concave~\cite[Theorems~2 and~3]{KeilsonGerber1971}.
\steps{}
\end{remark}

\subsection{Proof of the two theorems}\label{bdy:sec-proof}

Both theorems follow from one argument. The correlation for charge $k$ is a ratio of partition functions with the heights $k$ and $0$ at one vertex $b$. We pass from $0$ to $k$ in $k$ steps of one unit. In each step we shift all heights, so that the two heights to be compared become $1$ and $0$. The shift moves the pin, but the pin keeps the sign $+$ as long as $k\le q/2$, and Lemma~\ref{bdy:lem-reflection} gives the same Ising bound for every step.

\begin{proof}[Proof of Theorems~\ref{thm:boundary} and~\ref{thm:boundary-k}]
\emph{Reduction to positive couplings.} On a fixed finite graph all quantities in~\eqref{bdy:eq-main} and~\eqref{bdy:eq-main-nk} are continuous functions of the couplings $K_e\ge0$: they are ratios of finite sums or integrals of continuous functions with positive denominators, and $\Kt$ depends continuously on $K\ge0$. So we may assume $K_e>0$ for every edge. This matters because $B_0(d)=0$ for $d\ne0$, whereas the lemmas need positive weights.

\emph{Duality for the clock model.} Let $q$ be even and finite, and let $x_1,\dots,x_{2n}$ be as in Theorem~\ref{thm:boundary}; for~\eqref{bdy:eq-main-k} take $n=1$ and $x_1=x$, $x_2=y$. Let $1\le k\le q/2$. In $G^\dagger$ merge the even sectors into one vertex $A$ and the odd sectors into one vertex $b$. Call the resulting graph $X$; it may have multiple edges and loops, and it need not be planar. With $Z_X(\phi_b=m)$ for the partition function on $X$ with the weights $B_{K_e}$, $\phi_A=0$ and $\phi_b=m$, Proposition~\ref{prop:duality} gives
\begin{equation}\label{bdy:eq-telescope}
\Bigl\langle\cos\Bigl(k\sum_{j}(-1)^j\theta_{x_j}\Bigr)\Bigr\rangle_{q;K}=\frac{Z_X(\phi_b=k)}{Z_X(\phi_b=0)}=\prod_{m=1}^{k}\frac{Z_X(\phi_b=m)}{Z_X(\phi_b=m-1)}\ >0 .
\end{equation}
This contains the lower bounds in both theorems.

\emph{One factor.} Fix $m\in\{1,\dots,k\}$ and set $\psi=\phi-(m-1)$. The weights depend only on differences of heights, so they are the same functions of $\psi$. The factor in~\eqref{bdy:eq-telescope} is the ratio of the probabilities of $\psi_b=1$ and $\psi_b=0$ when $A$ is pinned at $\psi_A=-(m-1)$. Since $0\le m-1\le q/2-1$, Lemma~\ref{bdy:lem-reflection} applies with $a_0=m-1$. By Lemma~\ref{bdy:lem-weights} its hypotheses on the weights hold (that the weights are even is seen from~\eqref{bdy:eq-B}), and
\begin{equation}\label{bdy:eq-kappa-dual}
e^{-2\kappa_e}=\frac{B_{K_e}(1)}{B_{K_e}(0)}=t_q(K_e)=\tanh\Kt_e .
\end{equation}
So every factor in~\eqref{bdy:eq-telescope} is at most
\[
\rho=\frac{\PP_{\mathrm I}(s_b=-1)}{\PP_{\mathrm I}(s_b=+1)},
\]
computed in the Ising model on $X$ with couplings $\kappa_e$ and $+$ at $A$. This number does not depend on $m$.

\emph{Duality for the Ising model.} Apply Proposition~\ref{prop:duality} with $q=2$ and charge one to the Ising model on $G$ with couplings $\Kt_e$. The graph $G^\dagger$ and the sectors are the same, and by~\eqref{bdy:eq-KW} the dual couplings $\Kt_e^*$ satisfy $e^{-2\Kt_e^*}=\tanh\Kt_e$, so that $\Kt_e^*=\kappa_e$ by~\eqref{bdy:eq-kappa-dual}. Hence $\rho=\langle s_{x_1}\cdots s_{x_{2n}}\rangle_{\mathrm I;\Kt}$.

\emph{Conclusion for finite $q$.} The left side of~\eqref{bdy:eq-telescope} is at most $\rho^k$. This is~\eqref{bdy:eq-main-nk}. The case $k=1$ is~\eqref{bdy:eq-main}, and the case $n=1$ is~\eqref{bdy:eq-main-k}.

\emph{The plane rotator.} Fix the finite graph and the charge $k$, and let $q\to\infty$ along the even integers $q\ge2k$. The averages over $\Theta_q$ of continuous functions of the angles converge to the averages over the circle, $t_q(K_e)\to t_\infty(K_e)$, and the Ising correlations are continuous in the couplings. So the bounds pass to the limit.

\emph{Equality for $q=4$.} Let $q=4$, $k=1$ and $K_e>0$. The orbits are $a\in\{0,1\}$. For an edge whose ends have equal orbits the coupling in the proof of Lemma~\ref{bdy:lem-reflection} is $J_e=\frac12\ln[B_{K_e}(0)/B_{K_e}(1)]$, since the heights $1$ and $3$ both have the circular distance $1$ from $0$; for an edge whose ends have different orbits it is $J_e=\frac12\ln[B_{K_e}(1)/B_{K_e}(2)]$. By~\eqref{bdy:eq-q4} both are equal to $\kappa_e$. Hence the conditional Ising model is, for every choice of the orbits, the one with the couplings $\kappa_e$; the inequality in the proof of the lemma is an equality, and the ratio is exactly $\rho$. For $K_e\ge0$ use continuity.

\emph{Equality on trees.} Let $G$ be a tree, let $q$ be even and finite, and let $K_e>0$. We use the expansion~\eqref{bdy:eq-currents} in the proof of Proposition~\ref{prop:duality}: the correlation is $\sum_\eta\prod_eB_{K_e}(\eta_e)$ over the currents $\eta$ with sources $\pm1$ at the $x_j$, divided by the same sum without sources. On a tree a current is determined by its sources, and $\eta_e$ is, up to sign, the sum of the charges on one side of $e$. The boundary walk of the only face traverses $e$ twice, and these two passages cut it into two arcs, one for each side of $e$. So the points $x_j$ on one side of $e$ are consecutive in the cyclic order. Their charges alternate, and their sum is $0$ or $\pm1$. Hence the correlation is the product of $B_{K_e}(1)/B_{K_e}(0)=t_q(K_e)$ over the edges that have an odd number of the points $x_j$ on each side. For the Ising model the same computation gives the product of $\tanh\Kt_e=t_q(K_e)$ over the same edges. The cases $q=\infty$ and $K_e\ge0$ follow by continuity, as above.
\steps{}
\end{proof}

The proof also shows where the bound loses. For charge one the lower bound $\kappa_e$ on the conditional couplings is attained when all heights are in the orbit $a=0$ of $b$ and of the pin. For $k\ge2$ the proof uses only that the shifted pin has the sign $+$ in \emph{some} orbit, and not how far this orbit is from that of $b$; this is why the bounds in the worked case are far from sharp for $k=2$ and $3$.

\subsection{The comparison fails for \texorpdfstring{$q=3$}{q=3}}\label{bdy:sec-q3}

The parity of $q$ entered through the reflection $\phi\mapsto1-\phi$, which has the fixed point $(q+1)/2$ when $q$ is odd. A height at the fixed point carries no sign, and the vertices with such a height dilute the conditional Ising model. This is not only a defect of the method. For three states the boundary comparison is false already on a single square, and at every temperature.

\begin{proposition}[Failure for three states]\label{prop:q3}
Let $q=3$, $K>0$, and let $x,y$ be adjacent vertices of the $4$-cycle with coupling $K$ on every edge. With $t=t_3(K)=\tanh\Kt\in(0,1)$,
\[
G^{(3)}(x,y)-\langle s_xs_y\rangle_{\mathrm I;\Kt}=\frac{t^4(1-t)(1-t^3)}{(1+2t^4)(1+t^4)}\ >0 .
\]
\steps{}
\end{proposition}

\begin{proof}
Formula~\eqref{bdy:eq-square} holds for every $q\ge2$. For $q=3$ we have $B_K(1)=B_K(2)=t\,B_K(0)$. The terms $j=0,1,2$ of the numerator at $k=1$, divided by $B_K(0)^4$, are $t$, $t^3$ and $t^4$, and the denominator, divided by the same number, is $1+2t^4$. So
\[
G^{(3)}(x,y)-\langle s_xs_y\rangle_{\mathrm I;\Kt}=\frac{t+t^3+t^4}{1+2t^4}-\frac{t+t^3}{1+t^4}
=\frac{t^4\,(1-t-t^3+t^4)}{(1+2t^4)(1+t^4)},
\]
and $1-t-t^3+t^4=(1-t)(1-t^3)$.
\steps{}
\end{proof}

At $T=1.45$, for example, the difference is $0.0112012$ to the digits shown. A boundary comparison for odd $q\ge5$ can therefore not follow from a reflection argument that uses only the parity of $q$; the size of $q$ would have to enter. For odd $q$ we shall use a different comparison, with a random-cluster model (Theorem~\ref{thm:allq-boundary}).
\relax\space%
\section{From the boundary of a face to the bulk}\label{blk:sec}

The comparison of Theorem~\ref{thm:boundary} concerns two vertices on the boundary of one face of a finite plane graph. The
two-point function on $\Z^2$ concerns two vertices deep inside a large box, which share no face. In this section we pass from
the first situation to the second and obtain exponential decay on $\Z^2$ for every even $q$ and for the plane rotator. The one idea is to
make a detour: from a point on the lower boundary of a region, walk a fixed distance up into the interior, travel in the
interior as far as we like, and walk down to the boundary again. The two vertical walks cost a constant factor that does not
depend on the distance travelled, so the decay rate in the bulk is at least the decay rate between boundary points. The
difficulty is that correlation inequalities of Ginibre's type compare a graph with a subgraph, and hence bound the boundary function by
the bulk function, which is the wrong direction for us; to concatenate the pieces of the detour we need a second inequality, a
product inequality for two-point functions. Table~\ref{blk:tab:stages} lists the stages.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
stage & statement & purpose \\
\midrule
product inequality & Lemma~\ref{lem:product} & concatenates correlations along a chain of vertices \\
decay rate & Section~\ref{blk:ss:rate} & defines the rate in a direction; it is an infimum \\
detour through the bulk & Lemma~\ref{lem:bulk} & boundary decay implies bulk decay with the same rate \\
decay theorem & Theorem~\ref{thm:decay-even} & inserts the boundary comparison and Ising decay \\
\bottomrule
\end{tabular}
\caption{The stages of this section.}\label{blk:tab:stages}
\end{table}

\subsection{The product inequality}

Recall that $G_k$ is the two-point function of charge $k$ of the free measure, so that $G_1$ is the function $G$ used so far. 
The higher charges are not needed for the decay of $G_1$, nor for the statements on Gibbs states in Section~\ref{gib:sec}; they give the faster decay of $G_2$ and $G_{q/2}$ in Proposition~\ref{gib:prop:rates} and Theorem~\ref{thm:star-decay}.

\begin{lemma}[product inequality]\label{lem:product}
Let $G$ be a finite graph with couplings $K_e \ge 0$, let $x, y, z$ be vertices, and let $G_k$ be the two-point function of charge $k$ of the
free measure on $G$. Then
\begin{equation}\label{blk:eq:product}
  G_k(x,y) \ge G_k(x,z)\, G_k(z,y)
\end{equation}
in each of the following cases:
\begin{itemize}
\item[(a)] $k = 1$, for every $q \ge 2$ and for the plane rotator;
\item[(b)] $k = q/2$, for every even $q$;
\item[(c)] $k = 2$, for every even $q \ge 4$ and for the plane rotator;
\item[(d)] every $k \ge 1$, for the plane rotator.
\end{itemize}
\end{lemma}
\steps{}

For the plane rotator at charge $1$ this is the first inequality of Lemma~19 of van Engelenburg and Lis~\cite{VanEngelenburgLis2021}, who
derive it from a representation of the rotator by loops.
It is also a limit of an older inequality for rotators in an external field \cite[Proposition~5]{KunzPfisterVuillermot1976}, \cite[(1.1)]{Dunlop1976}, as recorded in~\cite[Section~3.4]{Q5}. The proof below is different from theirs: it uses only the reflection $\theta \mapsto -\theta$ and
also covers the clock models. The same reflection argument is used for the rotator in the proof of Lemma~6.1 of~\cite{OpenAI2026XY} and for the five-state clock model in Appendix~B of~\cite{Q5}.
Case~(d) for $k \ge 3$ is used only for the higher charges of the rotator; its proof is in
Appendix~\ref{blk:app}.

The proof has one step that Ginibre's inequality does not provide. Fix $\theta_z = 0$ and write $\cos(\theta_x-\theta_y) = \cos\theta_x\cos\theta_y + \sin\theta_x\sin\theta_y$. The first
term is handled by Ginibre's inequality, but the second is not, because sines are not among the functions to which that inequality applies. We
control it by observing that, once the values of all cosines are given, the signs of the sines form a ferromagnetic Ising model.

\begin{proof}[Proof of cases (a), (b), (c)]
\emph{Case (a).} The free measure is invariant under a common rotation of all angles by an allowed angle, so we may fix $\theta_z = 0$; write
$\langle\cdot\rangle_z$ for the measure so obtained. An edge $uz$ now contributes $K_e\cos\theta_u$ to the energy, so $\langle\cdot\rangle_z$ is again of the
form to which \eqref{bel:eq-ginibre} applies. We have
\[
  G_1(x,y) = \langle\cos\theta_x\cos\theta_y\rangle_z + \langle\sin\theta_x\sin\theta_y\rangle_z, \qquad G_1(x,z) = \langle\cos\theta_x\rangle_z, \qquad
  G_1(z,y) = \langle\cos\theta_y\rangle_z .
\]
By \eqref{bel:eq-ginibre} the cosine term is at least $\langle\cos\theta_x\rangle_z\langle\cos\theta_y\rangle_z$, and it remains to show that the sine term is non-negative.
Write $\sin\theta_v = \varepsilon_v|\sin\theta_v|$ with $\varepsilon_v \in \{-1, 1\}$. The map $\theta_v \mapsto -\theta_v$ preserves the set of allowed angles and
$\cos\theta_v$, so before the interaction is taken into account $\varepsilon_v$ is a fair coin, given $\cos\theta_v$ (where $\sin\theta_v = 0$, in particular at $z$, we let it be an
independent fair coin; its value is irrelevant). Since
\[
  \cos(\theta_u - \theta_v) = \cos\theta_u\cos\theta_v + \varepsilon_u\varepsilon_v|\sin\theta_u||\sin\theta_v|,
\]
the conditional law of the signs, given all cosines, is that of an Ising model without field and with couplings
$K_e|\sin\theta_u||\sin\theta_v| \ge 0$. By Griffiths' first inequality the conditional expectation of $\varepsilon_x\varepsilon_y$ is non-negative. Multiplying by
$|\sin\theta_x||\sin\theta_y|$ and averaging over the cosines gives $\langle\sin\theta_x\sin\theta_y\rangle_z \ge 0$.

\emph{Case (b).} For $k = q/2$ and $\theta = 2\pi n/q$ we have $\sin k\theta = \sin\pi n = 0$ and $\cos k\theta = \pm1$. Hence
\[
  \cos k(\theta_x-\theta_y) = \cos k(\theta_x-\theta_z)\,\cos k(\theta_z-\theta_y)
\]
for every configuration, and \eqref{blk:eq:product} is the second inequality in \eqref{bel:eq-ginibre}.

\emph{Case (c).} The reflection $\theta \mapsto -\theta$ alone does not suffice for $k = 2$, since $\sin 2|\theta|$ has no fixed sign. We use in addition
the shift $\theta \mapsto \theta+\pi$, which preserves the allowed angles because $q$ is even. Put $D_v = \theta_v-\theta_z$. By rotation invariance $\theta_z$ is uniform
and independent of $(D_v)_v$, so the law of $(D_v)_v$ does not change if we condition on $\theta_z \in \{0, \pi\}$; let $\langle\cdot\rangle_*$ be the conditioned
measure. Under it $\cos 2\theta_v = \cos 2D_v$ and $\sin 2\theta_v = \sin 2D_v$, hence
\[
  G_2(x,y) = \langle\cos2\theta_x\cos2\theta_y\rangle_* + \langle\sin2\theta_x\sin2\theta_y\rangle_*, \qquad G_2(x,z) = \langle\cos 2\theta_x\rangle_*, \qquad
  G_2(z,y) = \langle\cos2\theta_y\rangle_* .
\]
All cosines here depend on $(D_v)_v$ only, so their expectations are the same with $\theta_z = 0$ fixed, and as in case~(a) Ginibre's inequality bounds the
cosine term from below by $G_2(x,z)\,G_2(z,y)$. For the sine term write $\cos\theta_v = t_v|\cos\theta_v|$ and $\sin\theta_v = \tau_v|\sin\theta_v|$ with signs
$t_v, \tau_v$. For given moduli the allowed angles at $v$ are $\pm\alpha_v$ and $\pi\pm\alpha_v$, that is, all four combinations of signs with equal a priori
weight (where a modulus is zero the corresponding sign is an independent fair coin), and this holds also at $z$, where $\theta_z\in\{0,\pi\}$. Since
\[
  \cos(\theta_u-\theta_v) = |\cos\theta_u||\cos\theta_v|\,t_ut_v + |\sin\theta_u||\sin\theta_v|\,\tau_u\tau_v ,
\]
the families $t$ and $\tau$ are, conditionally on all moduli, two independent ferromagnetic Ising models without field. As
$\sin2\theta_v = 2t_v\tau_v|\cos\theta_v||\sin\theta_v|$, the conditional expectation of $\sin2\theta_x\sin2\theta_y$ is
$4|\cos\theta_x\sin\theta_x\cos\theta_y\sin\theta_y|$ times the product of the conditional expectations of $t_xt_y$ and of $\tau_x\tau_y$, both non-negative by Griffiths' first
inequality. Averaging over the moduli gives $\langle\sin2\theta_x\sin2\theta_y\rangle_* \ge 0$.
\end{proof}
\steps{}

\subsection{The decay rate in a direction}\label{blk:ss:rate}

From now on the graph is $\Z^2$ or a finite subgraph of it, and all couplings are equal to one $K > 0$. We use the free two-point functions $\Gf_k$ of~\eqref{bel:eq-free}. A path of length
$d$ is a tree, on which the differences along the edges are independent, so \eqref{bel:eq-free} gives
\begin{equation}\label{blk:eq:path}
  \Gf_k(x,y) \ge r^{\,d}, \qquad r := \langle\cos k(\theta_u-\theta_v)\rangle_{\text{one bond}} > 0,
\end{equation}
whenever a path of length $d$ joins $x$ and $y$; the same bound holds for $G_{k,R}$ if the path lies in $R$. For $k = 1$, $r = t_q(K)$. (The number $r$ is the ratio of the $k$-th
and the zeroth Fourier coefficient of $e^{K\cos\theta}$; it is positive because $e^{K\cos\varphi} = \sum_n I_n(K)e^{in\varphi}$ has positive coefficients.)

Suppose that the product inequality \eqref{blk:eq:product} holds for the charge $k$, on every finite graph. Applied in $\Lambda_L$ as $L\to\infty$, together with translation
invariance, it gives, for $x \in \Z^2\setminus\{0\}$ and $n, l \ge 1$,
\[
  \Gf_k(0,(n+l)x) \ge \Gf_k(0,nx)\,\Gf_k(0,lx).
\]
So $n \mapsto -\ln\Gf_k(0,nx)$ is subadditive, and by Fekete's lemma the \emph{decay rate per step in the direction $x$},
\begin{equation}\label{blk:eq:rate}
  m_k(x) := \lim_{n\to\infty}-\tfrac1n\ln\Gf_k(0,nx) = \inf_{n\ge1}-\tfrac1n\ln\Gf_k(0,nx) \in [0,\infty),
\end{equation}
exists. That the limit is an infimum is important: it means that a rate, once known, bounds the function itself without a constant,
$\Gf_k(0,nx) \le e^{-n\,m_k(x)}$ for every $n \ge 1$. For the Ising model at coupling $J > 0$ we write $m_{\mathrm I}(J;x)$ for the same quantity; the product inequality is
there Griffiths' second inequality. Thus
\begin{equation}\label{blk:eq:isingrate}
  \langle s_0s_{nx}\rangle^{\mathrm f}_{\mathrm I;J} \le e^{-n\,m_{\mathrm I}(J;x)} \qquad (n \ge 1)
\end{equation}
in the free state on $\Z^2$, and, by Griffiths' second inequality again, in every finite subgraph of $\Z^2$ that contains $0$ and $nx$.

\subsection{A detour through the bulk}

To compare the point $0$ with the point $nx$ by means of Theorem~\ref{thm:boundary} we need finite regions in which both points lie on the outer face and
which nevertheless contain large boxes. For a direction along an axis a rectangle with the two points on its lower side will do. For a general direction we
replace the lower side by a staircase that follows the line through $0$ and $x$.
Relating boundary quantities of the dual heights to the decay in the bulk is not new: Durand and Lammers~\cite[Sections~3 and~4]{DurandLammers2026} do so for the mass of the plane rotator, and for the two-dimensional Ising model the equality of surface tension and dual mass is \cite[Theorem~5, eq.~(13)]{BricmontLebowitzPfister1980}.

Let $x = (a,b) \in \Z^2$ with $x \ne 0$ and $a \ge |b|$; every non-zero $x$ can be brought to this form by a symmetry of $\Z^2$. Then $a \ge 1$, and
we put $f(u) = \lfloor bu/a\rfloor$ for $u \in \Z$. For integers $u_1 \le u_2$ and $w_2$ with $f(u) \le w_2$ for all $u_1 \le u \le u_2$, the \emph{staircase region} in the direction
$x$ is the subgraph of $\Z^2$ induced by
\[
  R = \{(u,w)\in\Z^2 : u_1 \le u \le u_2,\ f(u) \le w \le w_2\} .
\]
It is connected, since its columns are vertical segments that are all joined along the top row $w = w_2$. Every point $(u, f(u))$ with $u_1\le u\le u_2$ lies on the outer face of
$R$, because the vertical ray going down from it meets no other vertex and no edge of $R$. In particular $nx = (na, nb) = (na, f(na))$ lies on the outer face whenever it is in $R$. For
example, for $x = (2,1)$ the lower boundary $f$ takes the values $0, 0, 1, 1, 2, 2, \ldots$ at $u = 0, 1, 2, \ldots$, and it passes through $0$, $x$, $2x$ and so on; for $x = (1,0)$ the region is
a rectangle. See Figure~\ref{fig:staircase}.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.8\textwidth]{fig_staircase.pdf}
\caption{The staircase region for the direction $x=(2,1)$, drawn with $L=2$, $r_0=1$ and $n=4$; its lower boundary (thick) is $w=\lfloor u/2\rfloor$ and its top is at height $w_2$. The detour of the proof of Lemma~\ref{lem:bulk} goes up from $0$ to $z_0$, along the points $z_0,\dots,z_n$ (joined here by straight segments) and down to $nr_0x$. Two of the boxes $\Lambda_L+z_j$ are shown (dashed and dotted); they lie strictly above the staircase.}\label{fig:staircase}
\end{figure}
\relax\space%
\begin{lemma}[from the boundary to the bulk]\label{lem:bulk}
Let $q \ge 2$ or $q = \infty$, let $K > 0$ be a uniform coupling on $\Z^2$, and let $k \ge 1$ be a charge for which the product inequality \eqref{blk:eq:product} holds on every finite
graph; by Lemma~\ref{lem:product} the charge $k = 1$ is always allowed. Let $x = (a,b) \ne 0$ with $a \ge |b|$. Assume that there are $M \ge 0$ and $C < \infty$, which may
depend on $x$, such that
\begin{equation}\label{blk:eq:hyp}
  G_{k,R}(0,nx) \le C e^{-nM}
\end{equation}
for every staircase region $R$ in the direction $x$ and every $n \ge 1$ with $0, nx \in R$. Then $m_k(x) \ge M$, and therefore
\[
  \Gf_k(0,nx) \le e^{-nM} \qquad\text{for every } n \ge 1 .
\]
In particular, if \eqref{blk:eq:hyp} holds with $M = \mu|x|$, $\mu > 0$, then $\Gf_k(0,nx) \le e^{-\mu n|x|}$ for every $n \ge 1$.
\end{lemma}
\steps{}

The proof bounds the same number, the correlation of two distant boundary points in one staircase region, from below by the detour and from above by the hypothesis, and lets their
distance go to infinity while the depth of the detour stays fixed.

\begin{proof}
Let $\varepsilon > 0$. Since $m_k(x)$ is an infimum, there is an $r_0 \ge 1$ with $\Gf_k(0,r_0x) \ge e^{-(m_k(x)+\varepsilon)r_0}$, and since $\Gf_k$ is a supremum over boxes, there is an
$L \ge r_0a$ with
\[
  G_{k,\Lambda_L}(0,r_0x) \ge e^{-(m_k(x)+2\varepsilon)r_0} .
\]
Fix $r_0$ and $L$, and put $d = 2L+2$. Let $n \ge 1$ and $z_j = (0,d)+jr_0x$ for $j = 0, \ldots, n$. Let $R$ be the staircase region with $u_1 = -L$, $u_2 = nr_0a+L$ and
$w_2 = \max_j(z_j)_2+L$, where $(z_j)_2 = d+jr_0b$ is the height of $z_j$.

We check that $R$ is large enough. The box $\Lambda_L+z_j$ occupies columns $u$ with $|u-jr_0a| \le L$. In these columns $f(u) \le bu/a \le jr_0b+L$ because $|b| \le a$,
whereas the lowest row of the box has height $d+jr_0b-L = jr_0b+L+2$; so the box lies strictly above the staircase, and it lies below $w_2$ by the choice of $w_2$. Since $L \ge r_0a$,
the boxes together meet every column of $R$, so $f(u) \le w_2$ throughout, as the definition of a staircase region requires. Finally the vertical segments from $0$ to $z_0$ and from
$nr_0x$ to $z_n$, of length $d$ each, start on the staircase and lie in $R$.

Now apply the product inequality repeatedly in the finite graph $R$ (all correlations that occur are non-negative by the first inequality in \eqref{bel:eq-ginibre}, so lower bounds may be inserted factor by factor),
 along the chain that visits $0$, then $z_0, z_1, \ldots, z_n$, and finally $nr_0x$. By monotonicity in the graph, each of the two vertical pieces contributes at
least $r^d$ with $r$ as in \eqref{blk:eq:path}, and each of the $n$ pieces from $z_j$ to $z_{j+1}$ contributes at least $G_{k,\Lambda_L}(0,r_0x)$. Together with the hypothesis
\eqref{blk:eq:hyp}, in which $n$ is replaced by $nr_0$, this gives
\[
  r^{2d}\,e^{-(m_k(x)+2\varepsilon)nr_0} \le G_{k,R}(0,nr_0x) \le C\,e^{-nr_0M} .
\]
Here $r$, $d$ and $C$ do not depend on $n$. Taking logarithms, dividing by $nr_0$ and letting $n \to \infty$ we find $m_k(x)+2\varepsilon \ge M$. Since $\varepsilon$ was arbitrary, $m_k(x) \ge M$, and
the bound on $\Gf_k(0,nx)$ follows from \eqref{blk:eq:rate}.
\end{proof}
\steps{}

Every inequality in this proof is applied inside one finite graph. The only infinite-volume objects are $\Gf_k$ and $m_k(x)$, which are defined by monotone and by subadditive limits, and no
two limits are interchanged.

\subsection{Exponential decay for even \texorpdfstring{$q$}{q} and for the plane rotator}

We now insert the boundary comparison. Recall that $\tanh\Kt = t_q(K)$, where the one-bond correlation $t_q$ of~\eqref{bel:eq-tq} increases continuously and strictly from $0$ at $K = 0$ to $1$ as $K \to \infty$. Hence there is exactly one
coupling $K_{\mathrm{dec}}(q)$ with
\begin{equation}\label{blk:eq:Kdec}
  t_q(K_{\mathrm{dec}}(q)) = \sqrt2-1, \qquad\text{and we put } T_{\mathrm{dec}}(q) := 1/K_{\mathrm{dec}}(q) .
\end{equation}
The number $\sqrt2-1$ is $\tanh K_c$. Thus $T > T_{\mathrm{dec}}(q)$ says exactly
that the comparison coupling $\Kt$ is subcritical, $\Kt < K_c$.

\begin{theorem}[exponential decay for even $q$ and for the plane rotator]\label{thm:decay-even}
Let $q \ge 4$ be even or $q = \infty$, let $K = 1/T > 0$ be a uniform coupling on $\Z^2$, and let $\tanh\Kt = t_q(K)$.
\begin{itemize}
\item[(a)] For every $x \in \Z^2\setminus\{0\}$, the two-point function of the free state satisfies
\[
  \Gf(0,x) \le \exp\bigl(-m_{\mathrm I}(\Kt;x)\bigr) .
\]
\item[(b)] If $t_q(K) < \sqrt2-1$, that is, if $T > T_{\mathrm{dec}}(q)$, then there is a constant $c = c(\Kt) > 0$ with $m_{\mathrm I}(\Kt;x) \ge c|x|$ for every $x \ne 0$, so that
$\Gf(0,x) \le e^{-c|x|}$: the two-point function decays exponentially in every direction.
\item[(c)] If $T > T_{\mathrm{dec}}(q)$, the state with zero boundary condition has no magnetisation, and $\langle e^{i\theta_x}\rangle = 0$ for every $x$ in every Gibbs state.
\end{itemize}
\end{theorem}
\steps{}

For the plane rotator, exponential decay below the root of $I_1(K)/I_0(K) = \sqrt2-1$ is Theorem~1.2 of a preprint of McBee~\cite{McBee2026}, who deduces it from a comparison with the
Ising model for all pairs of vertices of a plane graph. We include the proof through boundary points because it covers the clock models with even $q$ as well and is the
one that the star condition of the next section improves. Given~(b), part~(c) is an application of results of Pfister~\cite{Pfister1982}; see Section~\ref{gib:sec}.

\begin{proof}
(a) By symmetry we may assume $x = (a,b)$ with $a \ge |b|$. Let $R$ be a staircase region in the direction $x$ that contains $0$ and $nx$. It is a finite connected plane graph with both
points on its outer face, so Theorem~\ref{thm:boundary} and \eqref{blk:eq:isingrate} give
\[
  G_{1,R}(0,nx) \le \langle s_0s_{nx}\rangle_{R,\mathrm I;\Kt} \le e^{-n\,m_{\mathrm I}(\Kt;x)} .
\]
This is the hypothesis \eqref{blk:eq:hyp} with $k = 1$, $C = 1$ and $M = m_{\mathrm I}(\Kt;x)$. Lemma~\ref{lem:bulk} with $n = 1$ in its conclusion is the claim.

(b) For $\Kt < K_c$ the free two-point function of the Ising model on $\Z^2$ decays exponentially: $\langle s_0s_y\rangle^{\mathrm f}_{\mathrm I;\Kt} \le C'e^{-c|y|}$ for all $y$, with $C' < \infty$ and
$c > 0$ depending on $\Kt$ only. This is classical; it is for instance Theorem~2 of Beffara and Duminil-Copin~\cite{BeffaraDuminilCopin2012a} for the random-cluster model with cluster
weight $2$ at $p = 1-e^{-2\Kt}$, whose critical point $\sqrt2/(1+\sqrt2)$ corresponds to the coupling $K_c$; another proof is that of Duminil-Copin, Raoufi and Tassion~\cite[Theorem~1.2]{DuminilCopinRaoufiTassion2019}. Put $y = nx$, take logarithms, divide by $n$ and let $n \to \infty$; the constant
$C'$ disappears and $m_{\mathrm I}(\Kt;x) \ge c|x|$.

(c) By (b), $\Gf(0,x) \to 0$ as $|x| \to \infty$ at every coupling below $K_{\mathrm{dec}}(q)$. Given $K < K_{\mathrm{dec}}(q)$, choose $\beta_D$ with $K < \beta_D < K_{\mathrm{dec}}(q)$ and apply
Lemma~\ref{gib:lem:order} below for $k = 1$; its proof uses nothing from the present theorem. Every $T > T_{\mathrm{dec}}(q)$ is covered, without an exceptional endpoint, because the range of (b) is open.
\end{proof}
\steps{}

Table~\ref{blk:tab:thresholds} gives the thresholds. For $q = 4$ the theorem is sharp: $t_4(K) = \tanh(K/2)$, so $\Kt = K/2$, and the four-state clock model consists of two
independent Ising models at coupling $K/2$, whose transition is at $K = 2K_c = \ln(1+\sqrt2)$. For the plane rotator the value $\ln(1+\sqrt2)$ is the bound of Aizenman and
Simon~\cite{AizenmanSimon1980}, who compare the rotator at coupling $K$ with the Ising model at coupling $K/2$, for all pairs of vertices and any ferromagnetic pair interaction. The comparison coupling
$\Kt$ is at most $K/2$, because $t_\infty(K) \le t_4(K) = \tanh(K/2)$ by Ginibre's inequality (add a term $\lambda\cos4\theta$ to the energy of the bond and let $\lambda \to \infty$), and it gives $0.9116588$ in
place of $0.8813735$. The entries of the table hardly change with $q$ beyond $q = 8$, since the sums that define $t_q$ converge very fast to the
integrals that define $t_\infty = I_1/I_0$. For $q = 6, 8, 10, 12$ and for the rotator, Corollary~\ref{cor:thresholds} below enlarges the range of decay further; for even $q \ge 14$
Theorem~\ref{thm:decay-even} is the statement we have.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
$q$ & decay for $K \le$ & decay for $T \ge$ \\
\midrule
$4$ & $0.8813735$ & $1.1345927$ \\
$6$ & $0.9113086$ & $1.0973231$ \\
$8$ & $0.9116571$ & $1.0969037$ \\
$10$, $12$, $16$, $32$ & $0.9116588$ & $1.0969016$ \\
plane rotator & $0.9116588$ & $1.0969016$ \\
\bottomrule
\end{tabular}
\caption{Numerical values of the thresholds $K_{\mathrm{dec}}(q)$ and $T_{\mathrm{dec}}(q)$ of Theorem~\ref{thm:decay-even}, rounded to the safe side ($K_{\mathrm{dec}}$ down, $T_{\mathrm{dec}}$ up),
so that each printed value itself belongs to the range of exponential decay. The signs of $t_q-(\sqrt2-1)$ at the printed values are certified in interval (ball) arithmetic.}
\label{blk:tab:thresholds}
\end{table}

Along an axis the rate is explicit:
\begin{equation}\label{blk:eq:onsager}
  m_{\mathrm I}(J;e_1) = -\ln\tanh J-2J \qquad (0 < J < K_c) .
\end{equation}
The formula goes back to Onsager's solution~\cite{Onsager1944}: the right side is the boundary tension of \cite[(122a)]{Onsager1944} at the dual coupling. We take it from Beffara and Duminil-Copin~\cite[Theorem~2]{BeffaraDuminilCopin2012b}: in the direction $e_1$ their theorem says that the rate is $m=\operatorname{arcsinh}s$ with
$1+\sqrt{1+s^2} = \sinh2J+1/\sinh2J$. So $\cosh m = \sinh2J+1/\sinh2J-1 = \cosh2J\cosh2J^*-\sinh2J\sinh2J^* = \cosh2(J^*-J)$ with the dual coupling $J^*$ of~\eqref{bdy:eq-KW}, that is, $m = 2J^*-2J = -\ln\tanh J-2J$.
The rate vanishes at $J = K_c$, in agreement with $\tanh K_c = e^{-2K_c}$. We use this formula only to write rates explicitly.
\relax\space%
\section{The star condition: improved thresholds for decay and for order}\label{star:sec}

The comparisons of the preceding sections treat every vertex in the same way: a reflection pairs the $q$ states, one conditions
on the pair in which each spin lies, and the remaining signs form an Ising model whose couplings are replaced by the smallest value they can
take. In this section one sublattice is \emph{not} replaced by its worst case but summed out exactly. Each summed vertex
together with its four neighbours forms a \emph{star}, and the star is compared as a whole with an Ising star of a larger
coupling~$K'$. Whether this is possible for a given $K'$ is a finite question about sixteen numbers at a time, which we call the star
condition. The idea works on both sides. Applied to the dual weights it lowers the temperature above which correlations are shown to decay;
applied to the original weights it raises the temperature below which order is shown. The difficulty is twofold: to
see that the comparison with Ising survives the exact summation, and to verify the star condition close to the point where it
stops being true.
The first is an argument with Griffiths' second inequality. For the second, one configuration of the star is treated by hand, and for the others it is enough to certify the signs of finitely many explicit sums.

Summing out a sublattice is a known device for Ising-type systems. The partial trace transformation of Gruber, Hintermann and Merlini~\cite[Part~I, Chapter~6]{GruberHintermannMerlini1977} contains the star--triangle and decoration transformations, and it is used there to improve bounds on critical temperatures of ferromagnetic Ising-type systems.
Here the summed model is a clock model or a height model, and it is compared with an Ising model.

The thresholds are obtained for $q=6,8,10,12$ and, on the decay side, for the plane rotator. We claim them for these
values only; for the other even $q$ the thresholds of Theorems~\ref{thm:decay-even} and~\ref{thm:order-even} stand. The
section is organised as follows.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.6\textwidth}@{}}
\toprule
stage & purpose\\
\midrule
the star condition (Definition~\ref{def:star}, Lemma~\ref{star:lem-basic}) & what is asked of the weight; why it never does worse than the comparison edge by edge\\
the improved boundary comparison (Theorem~\ref{thm:star}) & the star condition gives a smaller Ising coupling on the edges around the chosen faces\\
decay in the bulk (Theorem~\ref{thm:star-decay}) & the improved comparison, used on checkerboard regions, gives decay on $\Z^2$ if $K'>K_c$\\
the finite computation (Theorem~\ref{thm:instances}) & the star condition holds with $K'=0.44069>K_c$ at one explicit coupling for each model\\
the thresholds (Corollary~\ref{cor:thresholds}, Theorem~\ref{thm:order-star}) & monotonicity in the coupling turns one point into a half-line of temperatures\\
the limit of the method (Proposition~\ref{prop:closed}, Theorem~\ref{star:thm-open}) & the condition at the worst orbit is one inequality; the conclusions hold up to the coupling where it fails, that coupling excluded\\
\bottomrule
\end{tabular}
\end{center}

\subsection{What the star condition is}\label{star:subsec-def}

Throughout, $q\ge4$ is even or $q=\infty$. A \emph{weight} is a positive even function $W$, either on $\Z_q$ and non-increasing in the
circular distance $|d|_q\in\{0,\dots,q/2\}$, or on $\Z$, summable and non-increasing in $|d|$. Two weights matter here. One is the \emph{dual weight} $B_K$ of~\eqref{bdy:eq-B}, a function on $\Z$ if $q=\infty$. The other is the \emph{original weight}
\begin{equation}\label{star:eq-weights}
  w_K(d)=e^{K(\cos(2\pi d/q)-1)},\qquad d\in\Z_q\quad(q<\infty).
\end{equation}
That $B_K$ is non-increasing is part of Lemma~\ref{bdy:lem-weights} and Remark~\ref{bdy:rem-rotator}; for $w_K$ it is obvious.

\paragraph{Pairs and signs.} As in Section~\ref{bdy:sec-reflection} we use the reflection $\phi\mapsto1-\phi$, now also on $\Z$, and its orbits
$\{-a,1+a\}$ with $a\in O$, where $O=\{0,\dots,q/2-1\}$ for $\Z_q$ and $O=\{0,1,2,\dots\}$ for $\Z$. We write
\[
  x(a,+)=-a,\qquad x(a,-)=1+a,
\]
so that a height is the same thing as an orbit $a\in O$ and a sign. If $\phi=x(a,s)$ and $\phi'=x(b,s')$, then $|\phi-\phi'|$ is
$|a-b|$ when $s=s'$, and is the (circular) distance of $a+b+1$ when $s\ne s'$; the latter is at least $|a-b|+1$. Given the orbits,
the factor $W(\phi-\phi')$ is therefore a ferromagnetic Ising weight for the signs:
\begin{equation}\label{star:eq-pair}
  W(\phi-\phi')=c\,e^{L\,ss'},\qquad
  L=\tfrac12\ln\frac{W(|a-b|)}{W(a+b+1)}\ \ge\ \kappa(W):=\inf_{m}\tfrac12\ln\frac{W(m)}{W(m+1)},
\end{equation}
where $m$ runs over $0\le m\le q/2-1$, respectively $m\ge0$, and $c$ depends on $a,b$ only. For $\Z_q$ the number $\kappa(W)$ is the coupling $\kappa_e$ of~\eqref{bdy:eq-kappa} for $W_e=W$. The comparison edge by edge replaces every $L$ by $\kappa(W)$. For our two weights,
\begin{equation}\label{star:eq-KI}
  \kappa(B_K)=\tfrac12\ln\frac{B_K(0)}{B_K(1)},\quad\text{that is } e^{-2\kappa(B_K)}=t_q(K)=\tanh\Kt,\qquad\text{and}\qquad
  \kappa(w_K)=K\sin^2(\pi/q).
\end{equation}
The first is Lemma~\ref{bdy:lem-weights} (Remark~\ref{bdy:rem-rotator} for the rotator); the second holds because
\[
  \tfrac12\Bigl[\cos\frac{2\pi m}{q}-\cos\frac{2\pi(m+1)}{q}\Bigr]=\sin\frac{\pi}{q}\sin\frac{(2m+1)\pi}{q},
\]
which is smallest at $m=0$.

\paragraph{Walsh-positive functions.} For signs $s_1,\dots,s_n$ and $D\subseteq\{1,\dots,n\}$ put $\chi_D=\prod_{i\in D}s_i$. A function of the signs is
\emph{Walsh-positive} if it is a combination of the $\chi_D$ with non-negative coefficients. Since $s_i^2=1$, products of
Walsh-positive functions are Walsh-positive, and so is the function obtained by setting some $s_i=+1$ or by identifying two of the
variables. These are the functions by which an Ising measure can be reweighted without lowering any correlation; this is Griffiths'
second inequality, and it is the only property used below.

\begin{definition}[star condition]\label{def:star}
Let $W$ be a weight and $K'>0$. For $a=(a_1,\dots,a_4)\in O^4$ and $s=(s_1,\dots,s_4)\in\{\pm1\}^4$ let
\[
  F(s\mid a):=\sum_{\phi}\ \prod_{i=1}^4W\bigl(\phi-x(a_i,s_i)\bigr),\qquad \phi\in\Z_q\ \text{ or }\ \phi\in\Z,
\]
be the weight of a star whose centre is summed out and whose four legs end at the heights $x(a_i,s_i)$. The weight $W$ satisfies the
\emph{star condition} $\mathrm{SC}(W,K')$ if for every $a\in O^4$ there is a Walsh-positive function $g_a(\sigma,s_1,\dots,s_4)$ of five
signs with
\begin{equation}\label{star:eq-SC}
  F(s\mid a)=\sum_{\sigma=\pm1}\exp\Bigl(K'\sigma\sum_{i=1}^4s_i\Bigr)\,g_a(\sigma,s)\qquad\text{for all }s\in\{\pm1\}^4 .
\end{equation}
\end{definition}
\steps{}

In words: as a function of the four signs, the summed star is an Ising star with coupling $K'$ on its legs and
a central spin $\sigma$, reweighted by a factor that can only increase correlations.
\begin{figure}[htbp]
\centering
\includegraphics[width=0.8\textwidth]{fig_star.pdf}
\caption{The star condition (Definition~\ref{def:star}). Left: a star whose centre height $\phi$ is summed out, with weight $W$ on each leg and the four ends at the heights $x(a_i,s_i)$; its total weight is $F(s\mid a)$. Right: an Ising star with a central spin $\sigma$, coupling $K'$ on the legs and spins $s_i$ at the ends. The condition asks that $F(s\mid a)$ be the weight of the right star times a Walsh-positive factor $g_a(\sigma,s)$, summed over $\sigma=\pm1$.}\label{fig:star}
\end{figure}
\relax\space%
Figure~\ref{fig:star} shows the two stars.

\begin{lemma}[elementary properties]\label{star:lem-basic}
Let $W$ be a weight.
\begin{itemize}
\item[(a)] If $\kappa(W)>0$, then $\mathrm{SC}(W,\kappa(W))$ holds.
\item[(b)] If $\mathrm{SC}(W,K')$ holds and $0<K''\le K'$, then $\mathrm{SC}(W,K'')$ holds.
\item[(c)] Let $E=e^{2K'}$ and $P^\pm_a(j)=W(|j-a|)\pm E\,W(j+a+1)$, where for $\Z_q$ the argument $j+a+1$ is read modulo $q$. Then
\eqref{star:eq-SC} holds with
\[
  g_a(\sigma,s)=\Bigl(\frac{e^{-K'}}2\Bigr)^4\sum_{D\subseteq\{1,\dots,4\}}H_D(a)\,\sigma^{|D|}\prod_{i\in D}s_i,\qquad
  H_D(a)=\sum_{j\in O}\ \prod_{i\in D}P^-_{a_i}(j)\prod_{i\notin D}P^+_{a_i}(j).
\]
Hence $\mathrm{SC}(W,K')$ holds whenever $H_D(a)\ge0$ for all $D$ and all $a\in O^4$.
\end{itemize}
\end{lemma}
\steps{}
\begin{proof}
We begin with (c). Write the summed height as $\phi=x(j,\sigma)$. By the distances listed before \eqref{star:eq-pair}, one leg contributes $W(|j-a|)$ if $\sigma=s$ and $W(j+a+1)$ if
$\sigma=-s$, so
\[
  W\bigl(\phi-x(a,s)\bigr)=\frac{1+\sigma s}2\,W(|j-a|)+\frac{1-\sigma s}2\,W(j+a+1)
  =e^{K'\sigma s}\,\frac{e^{-K'}}2\,\bigl[P^+_a(j)+\sigma s\,P^-_a(j)\bigr];
\]
the second equality is checked at $\sigma s=1$ and at $\sigma s=-1$. Multiply over the four legs, expand the product of the brackets, and sum over $\sigma$
and $j$. (For $\Z$ the sums converge absolutely because $W$ is bounded and summable.) The function $g_a$ is Walsh-positive if all $H_D(a)\ge0$.

For (a) take $K'=\kappa(W)$. By \eqref{star:eq-pair}, $W(|j-a|)\ge e^{2\kappa(W)}W(j+a+1)$ for all $j,a\in O$, so all $P^\pm_a(j)\ge0$ and all $H_D(a)\ge0$. For (b) write
$e^{K'\sigma s}=e^{K''\sigma s}e^{(K'-K'')\sigma s}$ and note that $e^{c\sigma s}=\cosh c\,(1+\sigma s\tanh c)$ is Walsh-positive for
$c\ge0$; the extra factors are absorbed into $g_a$.
\end{proof}
\steps{}

Part (a) says why summing out can only help: the choice $K'=\kappa(W)$, which reproduces the comparison edge by edge, is always allowed,
so nothing is lost. The gain comes from $K'>\kappa(W)$. This has a chance because $\kappa(W)$ is the coupling that belongs to the least favourable orbit of the centre of the
star, whereas the exact sum also contains the other orbits, in which its couplings to the
neighbours can be larger. (For $q=4$ they are not, and there is no gain; see Remark~\ref{star:rem-q4}.) In (c) this is visible as follows. For $K'$ slightly above $\kappa(W)$ a term with $j=0$ may become negative, but it is added to
the terms with $j\ge1$.
The function $g_a$ in (c) is moreover only one of many solutions of \eqref{star:eq-SC}. It serves for all configurations but one and its mirror image; for that one the freedom is needed, and Proposition~\ref{prop:closed} uses it.

\subsection{The improved boundary comparison}\label{star:subsec-comparison}

We now sum out a family of faces in the dual picture. Recall that $G_k(x,y)=\langle\cos k(\theta_x-\theta_y)\rangle$, and that the boundary comparison
bounds this function, for $x,y$ on one face, by the $k$-th power of an Ising correlation with $\tanh\Kt=t_q(K)$. Faces of the graph are
vertices of the dual graph. Two faces without a common edge are non-adjacent dual vertices, so their heights can be
summed independently of each other, given all the other heights. What has to be checked is that the Ising comparison survives.

\begin{theorem}[improved boundary comparison]\label{thm:star}
Let $q\ge4$ be even or $q=\infty$, and let $G$ be a finite connected plane multigraph with the same coupling $K>0$ on all edges. Let $S$ be a set of faces of $G$
such that the boundary walk of each face in $S$ consists of four distinct edges and no edge lies on two faces of $S$. Let $x\ne y$ be vertices
on the boundary of a face $F\notin S$. If $\mathrm{SC}(B_K,K')$ holds with some $K'>0$, then for $1\le k\le q/2$ (for every $k\ge1$ if $q=\infty$)
\[
  G_k(x,y)\le\bigl(\langle s_xs_y\rangle_{G,\mathrm I;J}\bigr)^k,\qquad
  \tanh J_e=\begin{cases}e^{-2K'}&\text{if $e$ lies on a face of $S$,}\\ t_q(K)&\text{otherwise.}\end{cases}
\]
\end{theorem}
\steps{}

We write $\Kt'$ for the coupling with $\tanh\Kt'=e^{-2K'}$. If $K'>\kappa(B_K)$, then $\Kt'<\Kt$ and the bound improves on
Theorem~\ref{thm:boundary-k}; for $S=\emptyset$ it is that theorem for a uniform coupling.

The proof follows the boundary comparison: duality turns $G_k$ into a ratio of partition functions of a height model on the
dual graph, a reflection turns the ratio into an Ising ratio, and Ising duality turns it back. The one additional step is in the middle. Before we
condition on the orbits we sum the heights of the faces in $S$; the star condition then says that the signs of the remaining heights
have means that are ratios of expectations in an Ising model \emph{on the whole dual graph}, weighted with a Walsh-positive function.

\begin{proof}
\emph{The dual height model.} Cut the face $F$ by an arc from $x$ to $y$ into two sectors $A$ and $b$, and let $X$ be the multigraph
whose vertices are the faces of $G$ other than $F$ together with $A$ and $b$, with one dual edge for every edge of $G$. By boundary duality
(Proposition~\ref{prop:duality} for finite $q$, Proposition~\ref{bdy:prop-duality-rotator} for $q=\infty$),
\[
  G_k(x,y)=\frac{Z_X(\phi_b=k)}{Z_X(\phi_b=0)}=\prod_{m=1}^k\frac{Z_X(\phi_b=m)}{Z_X(\phi_b=m-1)},
\]
where $\phi$ takes values in $\Z_q$ (in $\Z$ if $q=\infty$), the sector $A$ is pinned at $\phi_A=0$, and each dual edge carries the weight $B_K$ of the height
difference.
For $q=\infty$ the partition functions are infinite sums of positive terms. They converge for every value of $\phi_b$, by Proposition~\ref{bdy:prop-duality-rotator} with that value as the charge, so the terms may be summed in any order below. All factors in the product are positive because $B_K>0$.

A face $u\in S$ is a vertex of $X$ with exactly four dual edges and no loop, since a loop would come from an edge that the boundary walk of $u$
traverses twice. Two faces of $S$ are not adjacent in $X$, since a common dual edge is a common edge of $G$. The sectors $A$ and $b$ do not
belong to $S$. The four neighbours $v_1(u),\dots,v_4(u)$ of $u$, listed with multiplicity, may coincide and may include $A$ or $b$.

\emph{Summing the heights of $S$.} Fix $m$ with $1\le m\le q/2$ (or $m\ge1$) and use the heights $\psi=\phi-(m-1)$. The weights depend on
differences only and do not change. The pin becomes $\psi_A=-(m-1)=x(m-1,+)$, which is the orbit $m-1\in O$ with sign $+$, and the two values of $\phi_b$ in the $m$-th factor become
$\psi_b\in\{0,1\}$, which is the orbit $0$ with sign $+$ or $-$. Let $V'$ be the set of vertices of $X$ not in $S$. Because no two
vertices of $S$ are adjacent, the sums over $\psi_u$, $u\in S$, factorise, and the total weight of the heights on $V'$ is
\[
  \prod_{u\in S}\ \Bigl[\sum_{\psi_u}\prod_{i=1}^4B_K\bigl(\psi_u-\psi_{v_i(u)}\bigr)\Bigr]\ \prod_{e^*=vw,\ v,w\in V'}B_K(\psi_v-\psi_w).
\]

\emph{The law of the signs.} Write $\psi_v=x(a_v,s_v)$ for $v\in V'$ and condition on all orbits $a_v$, with $a_b=0$. The bracket belonging to $u$ is
$F(s_{v_1(u)},\dots,s_{v_4(u)}\mid a_{v_1(u)},\dots,a_{v_4(u)})$, with repeated arguments where neighbours coincide and with $s_A=+1$. For a dual edge
$e^*=vw$ inside $V'$, \eqref{star:eq-pair} gives the weight $c\,e^{L_e s_vs_w}$ with $L_e\ge \kappa:=\kappa(B_K)$, and
\[
  e^{L_es_vs_w}=e^{\kappa s_vs_w}\cosh(L_e-\kappa)\,\bigl(1+s_vs_w\tanh(L_e-\kappa)\bigr).
\]
(A loop contributes a constant.) Insert \eqref{star:eq-SC} for every $u\in S$. Up to a factor that depends on the orbits only, the
conditional weight of the signs is
\[
  \sum_{\sigma\in\{\pm1\}^S}\exp\Bigl(K'\sum_{u\in S}\sigma_u\sum_{i=1}^4s_{v_i(u)}+\kappa\sum_{e^*=vw\subseteq V'}s_vs_w\Bigr)\;\mathcal G(\sigma,s),
\]
where $\mathcal G$ is the product of the functions $g_a(\sigma_u,s_{v_1(u)},\dots,s_{v_4(u)})$ over $u\in S$ and of the factors $1+s_vs_w\tanh(L_e-\kappa)$. Each of
these is Walsh-positive, and remains so when $s_A$ is set to $+1$ and coinciding neighbours are identified. So $\mathcal G$ is Walsh-positive.

\emph{Comparison.} Let $\nu$ be the Ising model on all of $X$, with spins $\sigma_u$ on $S$ and $s_v$ on $V'$, coupling $K'$ on the dual
edges at $S$, coupling $\kappa$ on the others, and $s_A=+1$. The previous display says that, given the orbits, the mean of a function $f(s)$ of the signs is the ratio $\langle f\,\mathcal G\rangle_\nu/\langle\mathcal G\rangle_\nu$ of two weighted expectations in the Ising model $\nu$. The weight $\mathcal G=\sum_Dc_D\chi_D$, $c_D\ge0$, may be negative at some $(\sigma,s)$; only its sum over $\sigma$ in the display, the conditional weight of the signs, is positive, and more is not needed. Griffiths' second inequality for the ferromagnet $\nu$ gives
$\langle s_b\chi_D\rangle_\nu\ge\langle s_b\rangle_\nu\langle\chi_D\rangle_\nu$ for every $D$. Summing with the weights $c_D$, and dividing by $\langle\mathcal G\rangle_\nu$, which is positive because the total weight is,
\[
  \langle s_b\mid\text{orbits}\rangle=\frac{\langle s_b\,\mathcal G\rangle_\nu}{\langle\mathcal G\rangle_\nu}\ \ge\ \langle s_b\rangle_\nu .
\]
Since $(1-z)/(1+z)$ decreases in $z$, the conditional probability of $\psi_b=1$ is at most $\rho:=\nu(s_b=-1)/\nu(s_b=+1)$ times that of $\psi_b=0$. This holds for
every configuration of the orbits with $a_b=0$; summing over these configurations gives $Z_X(\phi_b=m)\le\rho\,Z_X(\phi_b=m-1)$.

\emph{Return to the graph $G$.} Apply Proposition~\ref{prop:duality} with $q=2$ to the Ising model on $G$ with the couplings $J_e$ of the theorem. It gives
$\langle s_xs_y\rangle_{G,\mathrm I;J}$ as the same ratio for the Ising model on $X$ with the dual couplings $J_e^*$, $e^{-2J_e^*}=\tanh J_e$. These are $K'$ on
the edges at $S$ and, by \eqref{star:eq-KI}, $\kappa$ on the others. So this model is $\nu$, and
$\rho=\langle s_xs_y\rangle_{G,\mathrm I;J}$. Multiplying the bounds for $m=1,\dots,k$ gives the theorem.
\end{proof}
\steps{}

\paragraph{The worked case continued.} Let $G$ be the single square of \eqref{bdy:eq-square}, $x,y$ two adjacent corners, $S$ the inner face, and $q=6$, $K=0.9234$. With
$t=\tanh J$ on each side, $\langle s_xs_y\rangle=(t+t^3)/(1+t^4)$. The two-point function of the clock model is $G_1(x,y)=0.470500$ to
the digits shown. The boundary comparison, with $t=t_6(K)$, bounds it by $0.47747$. Below we show that the star condition holds at this coupling with $K'=0.44069$; with
$t=e^{-2K'}$ the bound becomes $0.471401$. In this example the four neighbours of the summed face are sectors of the outer
face: three dual edges lead to one sector and one to the other. So for $k=1$ all four are in the orbit $0$, and $G_1(x,y)=F(-,+,+,+\mid0)/F(+,+,+,+\mid0)$ exactly. The configuration
$a=(0,0,0,0)$ will turn out to be the critical one, and here it is not an artefact of the proof but the configuration that occurs.

\subsection{Decay in the bulk}\label{star:subsec-decay}

To use Theorem~\ref{thm:star} on $\Z^2$ we want every edge to lie on a face of $S$, while no edge lies on two of them. The squares of one colour of a checkerboard do exactly
this. For integers $u_1,u_2,h$ with $u_2-u_1\ge2$ and $h\ge2$, the \emph{checkerboard region} $Q(u_1,u_2,h)$ is the plane graph formed by the corners and sides of the closed unit squares
$[i,i+1]\times[j,j+1]\subseteq[u_1,u_2]\times[0,h]$ with $i+j$ even; see Figure~\ref{fig:checker}.
\begin{figure}[htbp]
\centering
\includegraphics[width=0.8\textwidth]{fig_checker.pdf}
\caption{The checkerboard region $Q(u_1,u_2,h)$ with $u_1=-3$, $u_2=7$, $h=6$: the even unit squares (shaded) and their sides; the bottom row has only every other horizontal edge. The dashed rectangle is $[u_1+1,u_2-1]\times[0,h-1]$. Three translates of a small box (thick) are centred at $z_0,z_2,z_4$, and the dotted chain goes from $0$ up to $z_0$, through $z_1,\dots,z_4$ and down to $ne_1$ with $n=4$ (here $L=r_0=1$), as in the proof of Lemma~\ref{star:lem-axis} (the proof takes the smaller region $Q(-2,6,6)$).}\label{fig:checker}
\end{figure}
\relax\space%
All its edges lie on the shaded squares, and the points of its bottom row lie on the outer face. Appendix~\ref{star:app-regions} shows that these regions are large enough to
transfer a bound for pairs on the bottom row to the whole lattice (Lemma~\ref{star:lem-axis}). This is the passage from the boundary to the bulk of
Lemma~\ref{lem:bulk}, for a direction along an axis and with checkerboard regions in place of full ones.

Recall from~\eqref{blk:eq:isingrate} that $\langle s_0s_{ne_1}\rangle^{\mathrm f}_{\mathrm I;J}\le e^{-n\,m_{\mathrm I}(J;e_1)}$, where $m_{\mathrm I}(J;e_1)$ is the decay rate of the Ising model along an axis. The rate is positive for every $J<K_c$ (\cite[Theorem~2]{BeffaraDuminilCopin2012a} with cluster weight $2$).

\begin{theorem}[decay from the star condition]\label{thm:star-decay}
Let $q\ge4$ be even or $q=\infty$, and suppose that $\mathrm{SC}(B_K,K')$ holds for some $K>0$ and some $K'>K_c$. Let $k\in\{1,2,q/2\}$ if $q<\infty$, and let $k\ge1$ be arbitrary if $q=\infty$. Then, at the coupling $K$ and at every
smaller coupling,
\[
  \Gf_k(0,x)\le e^{-k\,m'\,|x|_\infty}\quad\text{for all }x\in\Z^2,\qquad m':=m_{\mathrm I}(\Kt';e_1)>0,\quad \tanh\Kt'=e^{-2K'}.
\]
Moreover $m'=2K'+\ln\tanh K'$, by Onsager's formula~\eqref{blk:eq:onsager} for the decay rate.
\end{theorem}
\steps{}
\begin{proof}
Let $Q=Q(u_1,u_2,h)$ be a checkerboard region and $S$ the set of its even squares. By Lemma~\ref{star:lem-checker}(i), Theorem~\ref{thm:star} applies with $F$ the outer
face, and every edge of $Q$ lies on a face of $S$. For $u_1<0<n<u_2$ the points $0$ and $ne_1$ lie on the outer face, so
\[
  G_{k,Q}(0,ne_1)\le\bigl(\langle s_0s_{ne_1}\rangle_{Q,\mathrm I;\Kt'}\bigr)^k\le\bigl(\langle s_0s_{ne_1}\rangle^{\mathrm f}_{\mathrm I;\Kt'}\bigr)^k\le e^{-k\,m'\,n},
\]
where the second step is Griffiths' second inequality, $Q$ being a subgraph of $\Z^2$. Since $\tanh\Kt'=e^{-2K'}<e^{-2K_c}=\tanh K_c$, we have $\Kt'<K_c$ and hence
$m'>0$. The product inequality $G_k(x,y)\ge G_k(x,z)G_k(z,y)$ holds for all the charges listed, by Lemma~\ref{lem:product}. So Lemma~\ref{star:lem-axis} applies with $\mu=km'$ and $C=1$ and gives the bound at the coupling $K$. By Ginibre's inequality
\cite{Ginibre1970}, $\Gf_k$ is non-decreasing in the coupling, so the same bound holds at every smaller one. Finally, Onsager's rate is
$m_{\mathrm I}(J;e_1)=-\ln\tanh J-2J$ for $J<K_c$; with $\tanh\Kt'=e^{-2K'}$, equivalently $e^{-2\Kt'}=\tanh K'$, this is $2K'+\ln\tanh K'$.
\end{proof}
\steps{}

The last step of the proof is what makes a \emph{single} coupling sufficient. The star condition is never needed at other couplings: once
decay is known at $K$, it holds at every smaller coupling because correlations of the clock model and of the rotator increase with the coupling.

\subsection{The finite computation}\label{star:subsec-cert}

\paragraph{What has to be checked.} Fix a weight $W$ and a coupling $K'$. Lemma~\ref{star:lem-basic}(c) offers an explicit candidate for $g_a$: the star condition holds at $a\in O^4$ as soon as the sixteen numbers $H_D(a)$, $D\subseteq\{1,2,3,4\}$, are non-negative. For $q<\infty$ these are
sums of $q/2$ products of four factors, so for each $a$ this is a test of sixteen signs. Permuting the legs permutes the sets $D$, so it is enough to look at $a_1\le a_2\le a_3\le a_4$. For even $q$ there are $(q/2)^4$ configurations $a$.

\paragraph{The worst orbit.} The test fails for one configuration and, if $q<\infty$, for its mirror image. For $a=(0,0,0,0)$ all four neighbours sit in the orbit $\{0,1\}$ closest to the reflection
point. A centre in the same orbit then has all four couplings equal to the smallest possible value $\kappa(W)$, so that $P^-_0(0)<0$ once $K'>\kappa(W)$, and at the couplings used below $H_D(0,0,0,0)<0$ for the sets $D$ with one element.
For even $q$ the shift $\phi\mapsto\phi+q/2$ maps the orbit $a$ to the orbit $q/2-1-a$ with the opposite sign, so $a=(\frac q2-1,\dots,\frac q2-1)$ gives the same problem
as $a=(0,0,0,0)$. We call $a=(0,0,0,0)$ the \emph{worst orbit}. Here another function $g_a$ is needed. It can be found by hand: by Proposition~\ref{prop:closed}(a) below, a suitable $g_a$ exists at the worst orbit, and at its mirror image, if and only if
\[
  F_4\ge\cosh(4K')\,F_0,\qquad F_4=\sum_\phi W(\phi)^4,\quad F_0=\sum_\phi W(\phi)^2W(\phi-1)^2 .
\]
The proof of that proposition uses the definition of the star condition and nothing from the present subsection.

\paragraph{The other configurations.} As soon as one neighbour is not in the worst orbit, the terms of $H_D(a)$ with $j\ge1$ outweigh the term with $j=0$, and all sixteen numbers are positive with a large margin. For $q=6,8,10,12$ this is a finite list of strict inequalities, which we certify by computer
(Proposition~\ref{star:prop-direct} in Appendix~\ref{star:app-cert}). For the plane rotator $O$ is infinite and so is the number of configurations. But only
one factor can be negative, namely $P^-_0(0)$, the leg from a centre in the orbit $0$ to a neighbour in the orbit $0$, and Lemma~\ref{star:lem-rotator} in
Appendix~\ref{star:app-rotator} shows by hand that the term $j=1$ is large enough, given a few inequalities between $I_0(K),\dots,I_3(K)$ and $e^{2K'}$.

\begin{theorem}[certified instances]\label{thm:instances}
Let $K'=0.44069$, which is larger than $K_c=\frac12\ln(1+\sqrt2)=0.44068679\ldots$. The star condition $\mathrm{SC}(W,K')$ holds in the following cases.
\begin{itemize}
\item[(i)] Dual weight, $W=B_K$: for $q=6$ at $K=0.9234$; for $q=8$, $10$, $12$ at $K=0.9240$; for the plane rotator, $W(d)=I_d(K)$, at $K=0.9240$.
\item[(ii)] Original weight, $W=w_K$: for $q=6$ at $K=1.7371$; for $q=8$ at $K=2.9601$; for $q=10$ at $K=4.5373$; for $q=12$ at $K=6.4666$.
\end{itemize}
\end{theorem}
\steps{}
\begin{proof}
At the worst orbit and, for $q<\infty$, at its mirror image, the condition is $F_4\ge\cosh(4K')F_0$ by Proposition~\ref{prop:closed}(a). For each of the nine weights the strict inequality is certified in interval (ball) arithmetic. For all other $a$ the numbers $H_D(a)$ are non-negative by
Proposition~\ref{star:prop-direct}, and Lemma~\ref{star:lem-basic}(c) applies.
\end{proof}
\steps{}

The value $K'=0.44069$ is chosen just above $K_c$ because Theorems~\ref{thm:star-decay} and~\ref{thm:order-star} need nothing more than $K'>K_c$; the couplings in the theorem
are then pushed, at four decimals, close to the point where the condition fails; they are not in every case the last four-decimal coupling at which it holds (for the order side at $q=10$ and $q=12$ the neighbouring couplings $4.5372$ and $6.4665$ also pass).
With the same $K'$, the star condition is \emph{false} at the nearby couplings in the last column of Table~\ref{star:tab-thresholds}: there $F_4<\cosh(4K')F_0$ is certified. The exact limit of the method is determined in Section~\ref{star:subsec-closed}, and Theorem~\ref{star:thm-open} shows that the method reaches every coupling on the favourable side of this limit, with a $K'>K_c$ that depends on the coupling; the limit itself is not reached.

\subsection{The decay thresholds}\label{star:subsec-thresholds}

\begin{corollary}[decay thresholds]\label{cor:thresholds}
On $\Z^2$ the bound
\[
  \Gf_k(0,x)\le e^{-k\,m'\,|x|_\infty}\quad(x\in\Z^2),\qquad m'\ge1.28\cdot10^{-5},
\]
holds in the following cases:
\begin{itemize}
\item $q=6$, $k\in\{1,2,3\}$, for every $T\ge1.0829543$;
\item $q=8$, $10$, $12$, $k\in\{1,2,q/2\}$, for every $T\ge1.0822511$;
\item the plane rotator, every $k\ge1$, for every $K=1/T\le0.9240$.
\end{itemize}
\end{corollary}
\steps{}
\begin{proof}
Theorem~\ref{thm:instances}(i) provides the hypothesis of Theorem~\ref{thm:star-decay} at one coupling $K_0$, and Theorem~\ref{thm:star-decay} gives the bound for all $K\le K_0$, that is for all
$T\ge1/K_0$. Here $1/0.9234\le1.0829543$ and $1/0.9240\le1.0822511$. The rate is $m'=2K'+\ln\tanh K'$ at $K'=0.44069$.
\end{proof}
\steps{}

The rate is tiny because $K'$ was chosen just above $K_c$. It is a rate valid down to the threshold; at higher temperatures Theorem~\ref{thm:decay-even} gives larger ones.
Slightly below the thresholds, down to the temperatures $1/K^*$ of Table~\ref{star:tab-closed}, there is still decay, but no common rate is claimed (Theorem~\ref{star:thm-open}); the ranges printed in Theorem~\ref{int:thm-decay}(b) are these.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llllll@{}}
\toprule
model & statement & from the comparison & with the star & certified & condition\\
 & & edge by edge & condition & at $K=$ & false at $K=$\\
\midrule
$q=6$ & decay & $T\ge1.0973231$ & $T\ge1.0829543$ & $0.9234$ & $0.9235$\\
$q=8$ & decay & $T\ge1.0969037$ & $T\ge1.0822511$ & $0.9240$ & $0.9241$\\
$q=10$ & decay & $T\ge1.0969016$ & $T\ge1.0822511$ & $0.9240$ & $0.9241$\\
$q=12$ & decay & $T\ge1.0969016$ & $T\ge1.0822511$ & $0.9240$ & $0.9241$\\
rotator & decay & $K\le0.9116588$ & $K\le0.9240$ & $0.9240$ & $0.9241$\\
\midrule
$q=6$ & order & $T\le0.5672963$ & $T\le0.5756720$ & $1.7371$ & $1.7369$\\
$q=8$ & order & $T\le0.3323144$ & $T\le0.3378264$ & $2.9601$ & $2.9597$\\
$q=10$ & order & $T\le0.2166879$ & $T\le0.2203953$ & $4.5373$ & $4.5368$\\
$q=12$ & order & $T\le0.1520065$ & $T\le0.1546407$ & $6.4666$ & $6.4659$\\
\bottomrule
\end{tabular}
\caption{Thresholds. ``Decay'' is exponential decay of the free two-point function on $\Z^2$; ``order'' is a positive lower bound on it, uniform in the distance. The third
column evaluates $t_q(K)<\sqrt2-1$ (Theorem~\ref{thm:decay-even}) for decay, and $T<\TI\sin^2(\pi/q)$ for order, rounded to the safe side, so that the printed values themselves belong to the ranges; the latter condition is equation~(12) of
Patrascioiu, Richard and Seiler~\cite{PatrascioiuRichardSeiler1990} (see Theorem~\ref{thm:order-even}). For the rotator the bound in the third column is also stated in~\cite{McBee2026}. The last two columns refer to the star condition with $K'=0.44069$, for the dual weight in the upper
part and the original weight in the lower part.}\label{star:tab-thresholds}
\end{table}

\subsection{The order thresholds}\label{star:subsec-order}

On the order side no duality is needed. The reflection acts on the spins themselves, and the star condition is applied to the original weight $w_K$ of \eqref{star:eq-weights}. The sites
of one parity of $\Z^2$ are summed out, and the signs of the others are compared with an Ising model at the coupling $K'$.
If we took $K'=\kappa(w_K)=K\sin^2(\pi/q)$, part (b) of the next proposition would be Corollary~\ref{cor:below2pt}, that is, inequality~(11) of Patrascioiu, Richard and Seiler~\cite{PatrascioiuRichardSeiler1990} with the factor $1$ in place of $2\sin^2(\pi/q)$, restricted to sites of one parity; part (a) would be Theorem~\ref{thm:below} without fields. The method, a conditional Ising ferromagnet and Griffiths' inequality, is theirs. The star condition allows a larger $K'$. As in Theorem~\ref{thm:below} we allow spins that are pinned at the angle $0$, but only on the sublattice that is not summed. The direction of a pinned spin is known, and this is why no factor is lost.

\begin{proposition}[comparison from below with one class summed]\label{star:prop-lower}
Let $q\ge4$ be even, $K>0$ and $K'>0$, and let $H$ be a finite simple bipartite graph with classes $S$ and $V'$ in which every vertex of $S$ has degree $4$. Suppose that $\mathrm{SC}(w_K,K')$ holds.
\begin{itemize}
\item[(a)] Let $P\subseteq V'$, and consider the clock model on $H$ with coupling $K$ in which the vertices of $P$ are pinned at $\theta=0$. For every $x\in V'$,
\[
  \langle\cos\theta_x\rangle_{q;K,P}\ \ge\ \langle s_x\rangle_{H,\mathrm I;K',P}\ \ge\ 0,
\]
where the right side belongs to the Ising model on $H$ with coupling $K'$ on all edges and $+$ on $P$.
\item[(b)] The free clock model on $H$ with coupling $K$ satisfies, for all $x,y\in V'$,
\[
  G(x,y)\ \ge\ \langle s_xs_y\rangle_{H,\mathrm I;K'} .
\]
\end{itemize}
\end{proposition}
\steps{}
\begin{proof}
(a) For $x\in P$ both sides equal $1$, so let $x\notin P$.

\emph{One component of the spin.} As in the proof of Theorem~\ref{thm:below} we use the component of the spin along $(\sin\frac\pi q,-\cos\frac\pi q)$, which is $\sin(\frac\pi q-\theta)$. If $\theta=\frac{2\pi}q\,x(a,s)$ with $a\in O$, it equals $s\sin\frac{(2a+1)\pi}q$. So its sign is the sign $s$ of
Section~\ref{star:subsec-def}, and its modulus $A_x=\sin\frac{(2a_x+1)\pi}q\ge\sin\frac\pi q$ is determined by the orbit. A pinned spin has $\theta=0=x(0,+)$: it lies in the orbit $0$ and has the sign $+$.

\emph{Summing the class $S$.} The Gibbs weight is a constant times the product of $w_K$ over the edges. No two vertices of $S$ are adjacent, every edge has one end in $S$, and no vertex of $S$ is pinned. So summing the spins of $S$ gives the weight $\prod_{u\in S}F(s_{N(u)}\mid a_{N(u)})$
for the spins on $V'$, where $N(u)$ is the set of the four neighbours of $u$ and where $a_v=0$, $s_v=+1$ for $v\in P$. Condition on the orbits of all spins on $V'\setminus P$. By $\mathrm{SC}(w_K,K')$ the conditional weight of the signs on $V'\setminus P$ is
\[
  \sum_{\sigma\in\{\pm1\}^S}\exp\Bigl(K'\sum_{u\in S}\sigma_u\sum_{v\in N(u)}s_v\Bigr)\,\mathcal G(\sigma,s),\qquad
  \mathcal G(\sigma,s)=\prod_{u\in S}g_{a_{N(u)}}(\sigma_u,s_{N(u)}),\qquad s_v=+1\text{ for }v\in P .
\]
The product of the Walsh-positive functions $g_{a_{N(u)}}$ is Walsh-positive, and it remains so when the signs on $P$ are set to $+1$. Let $\nu$ be the Ising model on $H$ with coupling $K'$ and $+$ on $P$. It is a ferromagnet in which the pinned spins act as non-negative fields, so Griffiths' second inequality holds for $\nu$. Expanding
$\mathcal G=\sum_Dc_D\chi_D$ with $c_D\ge0$ we get, as in the proof of Theorem~\ref{thm:star},
\[
  \langle s_x\mid\text{orbits}\rangle=\frac{\langle s_x\,\mathcal G\rangle_\nu}{\langle\mathcal G\rangle_\nu}\ \ge\ \langle s_x\rangle_\nu=\langle s_x\rangle_{H,\mathrm I;K',P}\ \ge\ 0 .
\]
As there, this is a ratio of weighted expectations under $\nu$, and $\mathcal G$ itself need not be positive; the denominator is positive because the total conditional weight is.

\emph{Back to the cosine.} Average $\sin(\frac\pi q-\theta_x)=A_xs_x$ first over the signs and then over the orbits. Since $A_x\ge\sin\frac\pi q$ and the conditional mean of $s_x$ is non-negative,
\[
  \bigl\langle\sin(\tfrac\pi q-\theta_x)\bigr\rangle_{q;K,P}\ \ge\ \sin\tfrac\pi q\,\langle s_x\rangle_{H,\mathrm I;K',P} .
\]
The reflection $\theta\mapsto-\theta$ of all spins preserves the pinned measure, so $\langle\sin\theta_x\rangle_{q;K,P}=0$ and the left side is $\sin\frac\pi q\,\langle\cos\theta_x\rangle_{q;K,P}$. Divide by $\sin\frac\pi q$.

(b) By the invariance of the free measure under common rotations, $G(x,y)=\langle\cos\theta_x\rangle_{q;K,\{y\}}$, and by the spin-flip symmetry $\langle s_xs_y\rangle_{H,\mathrm I;K'}=\langle s_x\rangle_{H,\mathrm I;K',\{y\}}$. So (b) is (a) with $P=\{y\}$.
\end{proof}
\steps{}

Recall that the spontaneous magnetisation $m^*(K')$ of the Ising model on $\Z^2$ is positive exactly for $K'>K_c$.

\begin{theorem}[order thresholds]\label{thm:order-star}
Let $q\ge4$ be even and suppose that $\mathrm{SC}(w_{K_0},K')$ holds for some $K_0>0$ and some $K'>K_c$. Then for every $K\ge K_0$ and all $x,y\in\Z^2$ with $x_1+x_2\equiv y_1+y_2\pmod2$,
\[
  \Gf(x,y)\ge m^*(K')^2>0,
\]
and for all other pairs $\Gf(x,y)\ge t_q(K)\,m^*(K')^2>0$. In particular $\Gf$ is bounded below by a positive constant
\begin{align*}
  &\text{for }q=6\text{ and }T\le0.5756720, &&\text{for }q=8\text{ and }T\le0.3378264,\\
  &\text{for }q=10\text{ and }T\le0.2203953, &&\text{for }q=12\text{ and }T\le0.1546407.
\end{align*}
The corresponding values of the threshold $\TI\sin^2(\pi/q)$ of Patrascioiu, Richard and Seiler {\rm\cite[eq.~(12)]{PatrascioiuRichardSeiler1990}} are $0.5672963$, $0.3323144$, $0.2166879$ and $0.1520065$, rounded down.
\end{theorem}
\steps{}
\begin{proof}
\emph{Equal parity.} By translation invariance of $\Gf$ we may assume that $x$ and $y$ are even sites, meaning $x_1+x_2$ and $y_1+y_2$ are even. Let $H_L$ be the graph with vertex classes $S$, the odd sites of $\Lambda_L$, and $V'$, the
even sites of $\Lambda_{L+1}$, and with all edges of $\Z^2$ that have an end in $S$. Every vertex of $S$ has degree $4$, and $H_L$ contains every edge of $\Lambda_L$, since each edge of $\Z^2$ has exactly one odd end.
For $L$ so large that $x,y\in\Lambda_L$ we get, at the coupling $K_0$,
\[
  G_{\Lambda_{L+1}}(x,y)\ \ge\ G_{H_L}(x,y)\ \ge\ \langle s_xs_y\rangle_{H_L,\mathrm I;K'}\ \ge\ \langle s_xs_y\rangle_{\Lambda_L,\mathrm I;K'} ,
\]
by Ginibre's inequality \cite{Ginibre1970} ($H_L$ is a subgraph of $\Lambda_{L+1}$), Proposition~\ref{star:prop-lower}(b), and Griffiths' second inequality ($\Lambda_L$ is a subgraph of $H_L$). Let $L\to\infty$. For $K'>K_c$ the free Ising state is the
symmetric mixture of the two pure states, and $\langle s_xs_y\rangle^{\mathrm f}_{\mathrm I;K'}\ge m^*(K')^2$, exactly as in the proof of Theorem~\ref{thm:order-even}. This is the claim at $K_0$. By Ginibre's inequality $\Gf$ is non-decreasing in $K$, so it holds for all
$K\ge K_0$.

\emph{Different parity.} Let $z$ be a neighbour of $y$. It has the parity of $x$, and $\Gf(z,y)\ge t_q(K)$, the value on a single edge. By the product inequality, Lemma~\ref{lem:product}, $\Gf(x,y)\ge\Gf(x,z)\,\Gf(z,y)$, which gives the second
bound.

\emph{The numbers.} By Theorem~\ref{thm:instances}(ii) the hypothesis holds with $K'=0.44069>K_c$ at $K_0=1.7371$, $2.9601$, $4.5373$, $6.4666$ for $q=6,8,10,12$, and the four temperatures are $1/K_0$ rounded down.
\end{proof}
\steps{}

As on the decay side, the star condition is used at the single coupling $K_0$, and the range $K\ge K_0$ is Ginibre's monotonicity. The four thresholds exceed the earlier values by between $1.4$ and $1.8$ per cent. The gain is small.

In the four cases of the theorem $K'=0.44069$ and $m^*(K')^2\ge0.0776$, by the formula for $m^*$ recalled in Section~\ref{bel:sec}. So the lower bound for pairs of equal parity is the same number for all four values of $q$ and at all temperatures of the range. By the next corollary it holds for all pairs, since the four printed temperatures are smaller than $1/K_0$.

The pinned form of the comparison gives the magnetisation as well, at the coupling $K_0$ itself, and with it a bound without the factor $t_q(K)$ at every larger coupling. For this we choose the pinned set so that what remains is the clock model with boundary condition $\theta=0$ in a finite region, and on the other side the Ising model with boundary condition $+$ in the same region.

\begin{corollary}[ordered Gibbs states]\label{star:cor-states}
Let $q\ge4$ be even and suppose that $\mathrm{SC}(w_{K_0},K')$ holds for some $K_0>0$ and some $K'>K_c$. Then for every $K\ge K_0$ the state $\langle\cdot\rangle^0$ obtained from the boundary condition $\theta=0$ satisfies
\[
  \langle\cos\theta_0\rangle^0\ \ge\ m^*(K')\ >\ 0 ,
\]
and there are at least $q$ extremal Gibbs states. For every $K>K_0$, moreover, $\Gf(x,y)\ge m^*(K')^2$ for all $x,y\in\Z^2$. In particular all this holds for $q=6$, $8$, $10$, $12$ and every $T<1/K_0$ with $K_0=1.7371$, $2.9601$, $4.5373$, $6.4666$, respectively, hence at all the temperatures named in Theorem~\ref{thm:order-star}.
\end{corollary}
\steps{}
\begin{proof}
\emph{The region.} Let $H_L$, $L\ge1$, be the graph of the proof of Theorem~\ref{thm:order-star}: $S$ consists of the odd sites of $\Lambda_L$, $V'$ of the even sites of $\Lambda_{L+1}$, and the edges are all edges of $\Z^2$ with an end in $S$. An even site has its four neighbours in $S$ if and only if it lies in $\Lambda_{L-1}$. We pin all the others: $P_L$ is the set of the even sites of
$\Lambda_{L+1}\setminus\Lambda_{L-1}$. The sites that are not pinned form the set
\[
  D_L=\{\text{odd sites of }\Lambda_L\}\cup\{\text{even sites of }\Lambda_{L-1}\},\qquad \Lambda_{L-1}\subseteq D_L\subseteq\Lambda_L .
\]
Every edge of $\Z^2$ with an end in $D_L$ belongs to $H_L$, and its other end lies in $D_L\cup P_L$. So on $D_L$ the clock model on $H_L$ with $P_L$ pinned at $0$ is the measure $\langle\cdot\rangle^0_{D_L}$, and the Ising model on $H_L$ with $+$ on $P_L$ is the Ising model in $D_L$ with boundary condition $+$. A point of $P_L$ without a neighbour in $S$ plays no role.

\emph{The magnetisation at $K_0$.} The origin is an even site of $D_L$. Proposition~\ref{star:prop-lower}(a) at the coupling $K_0$ gives
\[
  \langle\cos\theta_0\rangle^0_{D_L}\ \ge\ \langle s_0\rangle^+_{D_L,\mathrm I;K'}\ \ge\ \langle s_0\rangle^+_{\Lambda_L,\mathrm I;K'}\ \ge\ m^*(K') .
\]
The last two steps are Griffiths' inequality: with boundary condition $+$ the magnetisation decreases when the region grows, and $m^*(K')$ is its limit along the boxes. The left side also decreases when the region grows (fact~(i) in Section~\ref{gib:sec}), so it lies between its values for $\Lambda_L$ and $\Lambda_{L-1}$ and tends to $\langle\cos\theta_0\rangle^0$ as $L\to\infty$. The lower bound
does not depend on $L$ and is kept in the limit.

\emph{The range of couplings and the other states.} By fact~(iii) in Section~\ref{gib:sec}, $\langle\cos\theta_0\rangle^0$ is non-decreasing in $K$, so the bound holds for every $K\ge K_0$. The state $\langle\cdot\rangle^0$ is extremal \cite[Corollary~3.2]{Pfister1982}, and its magnetisation vector is $(\langle\cos\theta_0\rangle^0,0)\ne0$. As in the proof of Theorem~\ref{thm:order-even}(b), its
images under the rotations by $2\pi j/q$, $j=0,\dots,q-1$, are extremal Gibbs states with $q$ different magnetisation vectors.

\emph{The two-point function for $K>K_0$.} The pressure is a convex function of the coupling, so there is a regular coupling $K''$ with $K_0<K''<K$ (fact~(iv) in Section~\ref{gib:sec}). The free state is a translation-invariant Gibbs state, so at $K''$ this fact gives $\Gf(x,y)=\langle\cos(\theta_x-\theta_y)\rangle^0$. In a finite box with boundary condition $0$ we may merge all pinned vertices into one vertex~$z$. By rotation invariance of the free model on the resulting graph, Lemma~\ref{lem:product}(a) reads
$\langle\cos(\theta_x-\theta_y)\rangle^0_\Lambda\ge\langle\cos\theta_x\rangle^0_\Lambda\langle\cos\theta_y\rangle^0_\Lambda$. In the limit $\Lambda\uparrow\Z^2$, and by the bound already shown at the coupling $K''$, we get $\Gf(x,y)\ge m^*(K')^2$ at $K''$. Since $\Gf$ is non-decreasing in the coupling, the same holds at $K$.

\emph{The four cases.} They are those of Theorem~\ref{thm:instances}(ii), and the temperatures in Theorem~\ref{thm:order-star} are smaller than $1/K_0$.
\end{proof}
\steps{}

\begin{remark}[no gain for $q=4$]\label{star:rem-q4}
For $q=4$ summing out a star gives nothing: for every $K>0$ the condition $\mathrm{SC}(B_K,K')$ fails for every $K'>\kappa(B_K)$. This is as it must be, since the four-state clock model is a pair of independent Ising models with coupling $K/2$, and the comparison
edge by edge is already an equality. For the proof let $G$ be the square, $S$ its inner face, and $x,y$ adjacent. By the equality case of Theorem~\ref{thm:boundary}, $G_1(x,y)=(t+t^3)/(1+t^4)$ with $t=\tanh\Kt=\tanh(K/2)$. If $\mathrm{SC}(B_K,K')$
held with $K'>\kappa(B_K)$, Theorem~\ref{thm:star} would bound $G_1(x,y)$ by the same function at $t'=e^{-2K'}<e^{-2\kappa(B_K)}=t$. But this function is strictly increasing on $(0,1)$, its derivative being
$(1-t^2)(1+4t^2+t^4)/(1+t^4)^2$. This is a contradiction. The original weight gives no gain either: on the star with one summed centre and four leaves, two leaves have $G=\tanh^2(K/2)$, while
Proposition~\ref{star:prop-lower}(b) with $K'>\kappa(w_K)=K/2$ would give $G\ge\tanh^2K'$.
\end{remark}
\steps{}
\relax\space%
\subsection{How far the star condition can reach}\label{star:subsec-closed}

The star condition stops being true at the worst orbit $a=(0,0,0,0)$, the configuration in which all four neighbours of the summed vertex lie in the orbit $\{0,1\}$. For this one configuration
the condition can be solved by hand. It turns out to be a single inequality between two sums of fourth order in the weight. This proposition was used in the proof of Theorem~\ref{thm:instances}, and it determines the limit of the method: a coupling $K^*$ for each model, beyond which the star condition cannot be used. Theorem~\ref{star:thm-open} then shows that the conclusions of this section hold at every coupling on the good side of $K^*$. The idea of the proposition is that
$F(s\mid0,0,0,0)$ is symmetric in the four legs, so that it consists of three numbers, and the function $g_a$ may be taken symmetric as well, with five coefficients.

For a weight $W$ put, with $\phi$ running over $\Z_q$ or over $\Z$,
\begin{equation}\label{star:eq-F420}
  F_4=\sum_\phi W(\phi)^4,\qquad F_2=\sum_\phi W(\phi)^3\,W(\phi-1),\qquad F_0=\sum_\phi W(\phi)^2\,W(\phi-1)^2 .
\end{equation}
These are the values of $F(s\mid0,0,0,0)$ for $|s_1+s_2+s_3+s_4|=4,2,0$: a leg with sign $+$ ends at the height $0$, a leg with sign $-$ at the height $1$, and $F(-s\mid a)=F(s\mid a)$. All three are positive.

\begin{proposition}[the star condition at $(0,0,0,0)$]\label{prop:closed}
Let $q\ge4$ be even or $q=\infty$.
\begin{itemize}
\item[(a)] Let $W$ be a weight and $K'>0$. For $a=(0,0,0,0)$ there is a Walsh-positive function $g_a$ with \eqref{star:eq-SC} if and only if
\begin{equation}\label{star:eq-closed}
  F_4\ \ge\ \cosh(4K')\,F_0 .
\end{equation}
If $q<\infty$, the same holds for the mirror image $a=(\frac q2-1,\dots,\frac q2-1)$.
\item[(b)] There is a $K'>K_c$ with this property if and only if $F_4>3F_0$.
\item[(c)] For the dual weight $B_K$ the quotient $F_0/F_4$ is strictly increasing in $K>0$, from $0$ to $1$. For the original weight $w_K$ with $q<\infty$ the quotient $F_4/F_0$ is strictly increasing in $K>0$, from $1$ to $\infty$. So the equation $F_4=3F_0$ has exactly one solution
$K=K^*_{\mathrm{dec}}(q)$ for the dual weight and exactly one solution $K=K^*_{\mathrm{ord}}(q)$ for the original weight. The hypothesis of Theorem~\ref{thm:star-decay}, that $\mathrm{SC}(B_K,K')$ holds for some $K'>K_c$, can be true only if $K<K^*_{\mathrm{dec}}(q)$. The hypothesis of
Theorem~\ref{thm:order-star}, that $\mathrm{SC}(w_{K_0},K')$ holds for some $K'>K_c$, can be true only if $K_0>K^*_{\mathrm{ord}}(q)$.
\end{itemize}
\end{proposition}
\steps{}

By (a), the largest coupling $K'$ available at $(0,0,0,0)$ is the solution of $\cosh(4K')=F_4/F_0$. For the dual weight it has a direct meaning. By duality, $F_0/F_4$ is the correlation $G_1(x,y)$ of two opposite corners of a single square; with $t=e^{-2K'}$,
\[
  \frac1{\cosh(4K')}=\frac{2t^2}{1+t^4}
\]
is the same correlation in the Ising model with $\tanh J=t$. So \eqref{star:eq-closed} asks that opposite corners of a square be at most as correlated in the clock model as in that Ising model. By Theorem~\ref{thm:star}, applied to the square, this is
necessary; the proposition says that for the configuration $(0,0,0,0)$ it is also sufficient. At the critical Ising coupling the correlation is $\frac13$.

\begin{proof}
\emph{Reduction to five coefficients.} Let $a=(0,0,0,0)$ and suppose that a Walsh-positive $g_a$ satisfies \eqref{star:eq-SC}. Since $F(s\mid a)$ is symmetric in the legs, \eqref{star:eq-SC} remains true if $g_a$ is averaged over the permutations of $s_1,\dots,s_4$. Since $F(-s\mid a)=F(s\mid a)$, it also remains true if $g_a(\sigma,s)$ is replaced by
$\frac12[g_a(\sigma,s)+g_a(-\sigma,-s)]$, where $\sigma$ and $s$ are reversed together. Both operations preserve Walsh-positivity. So we may assume
\[
  g_a(\sigma,s)=A+B\,\sigma e_1(s)+C\,e_2(s)+D\,\sigma e_3(s)+E\,e_4(s),\qquad A,B,C,D,E\ge0,
\]
where $e_j$ is the $j$-th elementary symmetric function of $s_1,\dots,s_4$. For $s_1+\dots+s_4=4,2,0$ the values of $(e_1,e_2,e_3,e_4)$ are $(4,6,4,1)$, $(2,0,-2,-1)$ and $(0,-2,0,1)$. Write $c=\cosh2K'$, $\tau=\sinh2K'$; then $\cosh4K'=2c^2-1$ and
$\sinh4K'=2\tau c$. Summing over $\sigma=\pm1$, we see that \eqref{star:eq-SC} is equivalent to the three equations
\begin{equation}\label{star:eq-three}
\begin{aligned}
  \tfrac12F_4&=(2c^2-1)(A+6C+E)+8\tau c\,(B+D),\\
  \tfrac12F_2&=c\,(A-E)+2\tau\,(B-D),\\
  \tfrac12F_0&=A-2C+E .
\end{aligned}
\end{equation}

\emph{Necessity.} Subtract $(2c^2-1)$ times the third equation from the first. This gives
\[
  \tfrac12\bigl[F_4-\cosh(4K')F_0\bigr]=8(2c^2-1)\,C+8\tau c\,(B+D)\ \ge\ 0 .
\]

\emph{An inequality between the three sums.} We claim that for every weight
\begin{equation}\label{star:eq-CS}
  2F_2^2\le F_0\,(F_4+F_0).
\end{equation}
Write $W=W(\phi)$ and $W'=W(\phi-1)$. The substitution $\phi\mapsto1-\phi$ exchanges $W$ and $W'$, so
\[
  2F_2=\sum_\phi WW'\,(W^2+W'^2),\qquad F_0=\sum_\phi(WW')^2,\qquad 2(F_4+F_0)=\sum_\phi(W^2+W'^2)^2 .
\]
The Cauchy--Schwarz inequality for the vectors $(WW')_\phi$ and $(W^2+W'^2)_\phi$ reads $4F_2^2\le F_0\cdot2(F_4+F_0)$, which is \eqref{star:eq-CS}. It implies, for every real $c$,
\begin{equation}\label{star:eq-second}
  F_4+(1+2c^2)F_0-4cF_2=2F_0\Bigl(c-\frac{F_2}{F_0}\Bigr)^2+\Bigl(F_4+F_0-\frac{2F_2^2}{F_0}\Bigr)\ \ge\ 0 .
\end{equation}

\emph{Sufficiency.} Suppose that \eqref{star:eq-closed} holds and put $\Delta=F_4-(2c^2-1)F_0\ge0$. We solve \eqref{star:eq-three} with $C=0$. If $F_2\le cF_0$, take
\[
  A=\tfrac14\Bigl(F_0+\frac{F_2}c\Bigr),\qquad E=\tfrac14\Bigl(F_0-\frac{F_2}c\Bigr),\qquad B=D=\frac{\Delta}{32\,\tau c} .
\]
If $F_2>cF_0$, take $A=\frac12F_0$, $E=0$ and
\[
  B=\frac{\Delta+4c\,(F_2-cF_0)}{32\,\tau c},\qquad D=\frac{\Delta-4c\,(F_2-cF_0)}{32\,\tau c} .
\]
Inserting these values verifies \eqref{star:eq-three}. All coefficients are non-negative. This is evident except for $D$ in the second case, and there $\Delta-4c(F_2-cF_0)=F_4+(1+2c^2)F_0-4cF_2$ is non-negative by \eqref{star:eq-second}. This proves (a) for $a=(0,0,0,0)$.

\emph{The mirror image.} Let $q<\infty$ and $a'=\frac q2-1$. By the definition of $x(a,s)$, $x(a',-)=\frac q2$ and $x(a',+)=1-\frac q2\equiv1+\frac q2$ modulo $q$. So the shift $\phi\mapsto\phi+\frac q2$ maps the height $x(0,s)$ to $x(a',-s)$. Hence
$F(s\mid a',a',a',a')=F(-s\mid0,0,0,0)=F(s\mid0,0,0,0)$, and the two systems are identical.

\emph{The critical coupling.} From $e^{2K_c}=1+\sqrt2$ we get $e^{4K_c}=3+2\sqrt2$ and $e^{-4K_c}=3-2\sqrt2$, so $\cosh(4K_c)=3$. Since $\cosh$ is continuous and strictly increasing on $[0,\infty)$, a $K'>K_c$ with \eqref{star:eq-closed} exists if and only if $F_4>3F_0$. This is (b).

\emph{Monotonicity for the dual weight.} Let $x,y$ be opposite corners of the $4$-cycle with coupling $K$ on its edges. As in \eqref{bdy:eq-square}, but now with two edges between the inner face and each of the two sectors, Proposition~\ref{prop:duality} (for $q=\infty$ Proposition~\ref{bdy:prop-duality-rotator}) gives
\[
  G_1(x,y)=\frac{\sum_jB_K(j)^2B_K(j-1)^2}{\sum_jB_K(j)^4}=\frac{F_0}{F_4} .
\]
By Ginibre's inequality~\cite{Ginibre1970} the left side is non-decreasing in $K$. It is a real-analytic function of $K$, it tends to $0$ as $K\to0$, and to $1$ as $K\to\infty$, where all four spins align. A non-decreasing analytic function that is not constant is strictly increasing.

\emph{Monotonicity for the original weight.} Let $\gamma=\cos(\pi/q)\in(0,1)$ and, for real $z$,
\[
  \mathcal A(z)=\sum_{m\ \mathrm{even}}e^{z\cos(\pi m/q)},\qquad\mathcal B(z)=\sum_{m\ \mathrm{odd}}e^{z\cos(\pi m/q)},\qquad m\in\Z_{2q} .
\]
Since $\cos\frac{2\pi\phi}q+\cos\frac{2\pi(\phi-1)}q=2\gamma\cos\frac{(2\phi-1)\pi}q$, we have $F_4=e^{-4K}\mathcal A(4K)$ and $F_0=e^{-4K}\mathcal B(4\gamma K)$. Let $m_{\mathcal A}=\mathcal A'/\mathcal A$ and $m_{\mathcal B}=\mathcal B'/\mathcal B$. These are the means of $\cos\theta$, $\theta=\pi m/q$, for one spin with density proportional to $e^{z\cos\theta}$ on the
even and on the odd points. The function $m_{\mathcal A}$ is strictly increasing, its derivative being a variance, and $m_{\mathcal A}(0)=0$. Moreover $m_{\mathcal B}(z)\le m_{\mathcal A}(z)$ for $z\ge0$. To see this, consider the same density on all of $\Z_{2q}$, where $\cos q\theta$ equals $1$ at the even points and $-1$ at the odd ones. If $\alpha$ is the probability of the even points,
\[
  \langle\cos\theta\cos q\theta\rangle-\langle\cos\theta\rangle\langle\cos q\theta\rangle=2\alpha(1-\alpha)\,\bigl[m_{\mathcal A}(z)-m_{\mathcal B}(z)\bigr],
\]
and the left side is non-negative by Ginibre's inequality. Therefore, for $K>0$,
\[
  \frac{d}{dK}\ln\frac{F_4}{F_0}=4\bigl[m_{\mathcal A}(4K)-\gamma\,m_{\mathcal B}(4\gamma K)\bigr]\ \ge\ 4(1-\gamma)\,m_{\mathcal A}(4K)>0,
\]
because $m_{\mathcal B}(4\gamma K)\le m_{\mathcal A}(4\gamma K)\le m_{\mathcal A}(4K)$. At $K=0$ the quotient is $1$. As $K\to\infty$ we have $w_K(0)=1$ and $w_K(d)\to0$ for $d\ne0$, so $F_4\to1$ and $F_0\to0$.

\emph{The two hypotheses.} The star condition requires a solution for every $a$, in particular for $a=(0,0,0,0)$. So by (b) each of the two hypotheses in (c) implies $F_4>3F_0$ for the weight in question, and by the monotonicity just shown this means $K<K^*_{\mathrm{dec}}(q)$, respectively $K_0>K^*_{\mathrm{ord}}(q)$.
\end{proof}
\steps{}

Table~\ref{star:tab-closed} lists the solutions of $F_4=3F_0$. They were enclosed in interval (ball) arithmetic by bisection, with a certified sign of $F_4-3F_0$ at both ends of an interval of length less than $10^{-40}$; that there is no other solution is part~(c).
The certified couplings $K_0$ of Theorem~\ref{thm:instances} differ from the solutions $K^*$ by less than $7\cdot10^{-5}$ in relative size.

Between $K_0$ and $K^*$ nothing goes wrong at the other configurations: by Proposition~\ref{star:prop-direct} their sixteen numbers $H_D(a)$ are non-negative for all $K$ between $K_0$ and $K^*$, and even at $K^*$, as long as $K_c\le K'\le0.44069$. So the only condition left is the one at the worst orbit, and it can be met with some $K'>K_c$ at every coupling at which $F_4>3F_0$.

\begin{theorem}[the ranges up to the limit of the method]\label{star:thm-open}
Let $K^*_{\mathrm{dec}}(q)$ and $K^*_{\mathrm{ord}}(q)$ be the couplings of Proposition~\ref{prop:closed}(c), whose first digits are in Table~\ref{star:tab-closed}.
\begin{itemize}
\item[(a)] Let $q\in\{6,8,10,12\}$ or $q=\infty$, and let $0<K<K^*_{\mathrm{dec}}(q)$. Then there is an $m'>0$, depending on $q$ and $K$, with
\[
  \Gf_k(0,x)\le e^{-k\,m'\,|x|_\infty}\qquad\text{for all }x\in\Z^2
\]
and for $k\in\{1,2,q/2\}$ if $q<\infty$, for every $k\ge1$ if $q=\infty$. If $K$ is at least the coupling $K_0$ of Theorem~\ref{thm:instances}(i), one can take
\begin{equation}\label{star:eq-rate-open}
  m'=2K'+\ln\tanh K',\qquad K'=\min\Bigl\{0.44069,\ \tfrac14\operatorname{arcosh}\frac{F_4}{F_0}\Bigr\}>K_c,
\end{equation}
where $F_4$ and $F_0$ are the sums \eqref{star:eq-F420} for the weight $B_K$.
\item[(b)] Let $q\in\{6,8,10,12\}$ and $K>K^*_{\mathrm{ord}}(q)$. Then $\mathrm{SC}(w_{K_1},K')$ holds for some $K_1<K$ and some $K'>K_c$. Consequently $\langle\cos\theta_0\rangle^0\ge m^*(K')>0$, there are at least $q$ extremal Gibbs states, and $\Gf(x,y)\ge m^*(K')^2$ for all $x,y\in\Z^2$.
\item[(c)] For the models in {\rm(a)}, $K^*_{\mathrm{dec}}(q)$ is the supremum of the couplings $K$ for which $\mathrm{SC}(B_K,K')$ holds with some $K'>K_c$. For those in {\rm(b)}, $K^*_{\mathrm{ord}}(q)$ is the infimum of the couplings $K$ for which $\mathrm{SC}(w_K,K')$ holds with some $K'>K_c$. Neither bound is attained.
\end{itemize}
\end{theorem}
\steps{}
\begin{proof}
Let $K_0$ be the certified coupling of the model in Theorem~\ref{thm:instances}, and let $W_K$ stand for $B_K$ in case (a) and for $w_K$ in case (b).

\emph{The star condition between $K_0$ and $K^*$.} Let $K=K_0$, or let $K$ lie strictly between $K_0$ and $K^*$. Then $K$ is on the side of $K^*$ where $F_4>3F_0$, by Proposition~\ref{prop:closed}(c); for $K_0$ itself this follows from Theorem~\ref{thm:instances}. Define $K'$ by the second formula in \eqref{star:eq-rate-open}, with the sums $F_4,F_0$ of $W_K$. Since $\cosh(4K_c)=3<F_4/F_0$, we have
$K_c<K'\le0.44069$ and $\cosh(4K')\le F_4/F_0$. By Proposition~\ref{prop:closed}(a) the star condition holds for $a=(0,0,0,0)$ and, if $q<\infty$, for its mirror image. For every other $a$ Proposition~\ref{star:prop-direct} gives $H_D(a)\ge0$ for all $D$, and Lemma~\ref{star:lem-basic}(c) applies. So $\mathrm{SC}(W_K,K')$ holds.

\emph{Part} (a). If $K_0\le K<K^*_{\mathrm{dec}}(q)$, Theorem~\ref{thm:star-decay} at the coupling $K$ gives the bound, with the rate \eqref{star:eq-rate-open}. If $K<K_0$, the same theorem started at $K_0$ covers $K$, since its conclusion holds at every smaller coupling.

\emph{Part} (b). Choose $K_1<K$ with $K^*_{\mathrm{ord}}(q)<K_1\le K_0$. The star condition holds at $K_1$ with some $K'>K_c$. Corollary~\ref{star:cor-states} with $K_1$ in the place of $K_0$ gives the three conclusions at the coupling $K>K_1$.

\emph{Part} (c). The first step shows that the couplings in question come arbitrarily close to $K^*$, and Proposition~\ref{prop:closed}(c) that they lie strictly on one side of it.
\end{proof}
\steps{}

In terms of temperatures, there is exponential decay for every $T>1/K^*_{\mathrm{dec}}(q)$ and order for every $T<1/K^*_{\mathrm{ord}}(q)$. The fourth column of Table~\ref{star:tab-closed} gives these ranges in decimals, rounded so that the printed values belong to them; they extend those of Corollary~\ref{cor:thresholds} and Theorem~\ref{thm:order-star}, by less than $7\cdot10^{-5}$ in relative size.
What is lost is uniformity. As $K\uparrow K^*_{\mathrm{dec}}(q)$, the quotient $F_4/F_0$ tends to $3$, so $K'$ in \eqref{star:eq-rate-open} tends to $K_c$ and the rate $m'$ to $0$; in the same way $m^*(K')$ tends to $0$ on the order side. Corollary~\ref{cor:thresholds}, by contrast, has one explicit rate for its whole range.
At $K=K^*$ itself we claim nothing: there $F_4=3F_0$, and no $K'>K_c$ satisfies the star condition. That is a statement about the method, and it says nothing about the clock model at this coupling.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
statement & model & solution $K^*$ of $F_4=3F_0$ & shown (Theorem~\ref{star:thm-open}) & out of reach\\
\midrule
decay & $q=6$ & $0.923463013814\ldots$ & $T\ge1.0828805$ & $T\le1.0828804$\\
 & $q=8$ & $0.924027714587\ldots$ & $T\ge1.0822187$ & $T\le1.0822186$\\
 & $q=10$ & $0.924030994855\ldots$ & $T\ge1.0822148$ & $T\le1.0822147$\\
 & $q=12$ & $0.924031005930\ldots$ & $T\ge1.0822148$ & $T\le1.0822147$\\
 & rotator & $0.924031005954\ldots$ & $K\le0.9240310$ & $K\ge0.9240311$\\
\midrule
order & $q=6$ & $1.737036851885\ldots$ & $T\le0.5756930$ & $T\ge0.5756931$\\
 & $q=8$ & $2.960000397330\ldots$ & $T\le0.3378377$ & $T\ge0.3378378$\\
 & $q=10$ & $4.537153175802\ldots$ & $T\le0.2204025$ & $T\ge0.2204026$\\
 & $q=12$ & $6.466373019427\ldots$ & $T\le0.1546461$ & $T\ge0.1546462$\\
\bottomrule
\end{tabular}
\caption{The limit of the star condition. The third column gives the first digits of $K^*_{\mathrm{dec}}(q)$ (upper part) and $K^*_{\mathrm{ord}}(q)$ (lower part), not rounded. The ranges shown are $T>1/K^*_{\mathrm{dec}}(q)$ and $T<1/K^*_{\mathrm{ord}}(q)$ (for the rotator, $K<K^*_{\mathrm{dec}}(\infty)$); the fourth column prints them rounded to the safe side. At the temperatures (for the rotator, couplings) in the last column the star condition fails for every $K'>K_c$, so Theorems~\ref{thm:star-decay} and~\ref{thm:order-star} cannot be started
there. This is a statement about the method and not about the model.}\label{star:tab-closed}
\end{table}

For $q=4$ the equation can be solved by hand: both solutions are $K=2K_c$, the critical coupling of the four-state model, in agreement with Remark~\ref{star:rem-q4}.

\begin{remark}[what remains computer-assisted]\label{star:rem-closed}
Proposition~\ref{prop:closed} concerns one configuration and its mirror image. For the other configurations we have, for $q=6$, $8$, $10$, $12$, only the finite verification of Appendix~\ref{star:app-cert}, on the interval between $K_0$ and $K^*$; for the plane rotator they are covered by Lemma~\ref{star:lem-rotator}, whose hypotheses are verified on such an interval, with rigorous error bounds. Theorem~\ref{star:thm-open} is therefore stated for these models only. For even $q\ge14$ the inequality $F_4>3F_0$ is necessary for the hypotheses of Theorems~\ref{thm:star-decay} and~\ref{thm:order-star}; we do not know whether it is sufficient.
Nor do we claim that the star condition with some $K'>K_c$ holds at every coupling $K<K_0$ on the decay side or $K>K_0$ on the order side; there the conclusions follow from monotonicity in the coupling.

Finally, $(0,0,0,0)$ is not the least favourable configuration in general; the name ``worst orbit'' refers to the instances computed here. Take $q=6$ and the weight $W(0)=3$, $W(d)=1$ for $d\ne0$. Then $F_4=86$ and $F_0=22$, so $F_4>3F_0$ and the condition can be satisfied at $(0,0,0,0)$ with some
$K'>K_c$. For $a=(0,0,0,1)$ it fails for every $K'>0$. Indeed, the fourth leg ends at $-1$ or $2$ and the others at $0$ or $1$; since $W$ only distinguishes equal from different heights, $F(s\mid a)$ does not depend on $s_4$, and $\sum_ss_1s_4F(s\mid a)=0$. On the right side of \eqref{star:eq-SC},
$\exp(K'\sigma\sum_is_i)=\cosh^4(K')\prod_i(1+\sigma s_i\tanh K')$, and $\sum_{\sigma,s}s_1s_4\,\chi_D\prod_i(1+\sigma s_i\tanh K')$ is positive for every $D$ of even size: writing $D'$ for the part of $D$ in $\{1,2,3,4\}$, the sum over $s$ is $16\,(\sigma\tanh K')^{n}$ with $n=\#(D'\,\triangle\,\{1,4\})$, and the sum over $\sigma$ of this, times $\sigma$ if $\sigma\in D$, is $32\tanh^{n}K'$, because $n$, plus $1$ if $\sigma\in D$, has the parity of $\#D$, which is even.
 The average of $g_a(\sigma,s)$ and $g_a(-\sigma,-s)$ contains only such $D$, so the right side can vanish only for $g_a=0$, which is impossible because $F>0$.
\end{remark}
\steps{}
\relax\space%
\section{Every \texorpdfstring{$q \ge 5$}{q >= 5}: a dual random-cluster comparison}\label{allq:sec}

This section shows exponential decay for every $q \ge 5$, odd $q$ included, at every temperature $T \ge 1.334687$. The comparison with
the Ising model used for even $q$ rests on a reflection of $\Z_q$ without fixed points. For odd $q$ every reflection
$d \mapsto a - d$ has a fixed point, and that argument is not available. We keep its first step, the passage to the dual model on the
faces of the graph, and replace the second. The idea is to compare the dual model with a random-cluster model whose cluster weight $Q$
is a real number, not an integer, and to choose $Q$ so that the comparison is as good as possible. The critical point of the
random-cluster model on $\Z^2$ is known for every real $Q \ge 1$, and this is what turns the comparison into a decay statement. The
difficulty lies in the comparison itself. It needs a combinatorial fact about the dual spins, namely that no value is more likely than
the pinned one, and this has to hold for weights that are not of cosine form.

The result is the following. As before, $\Gf(x, y) = \Gf(x, y; K)$ is the free two-point function on $\Z^2$ at coupling $K = 1/T$, and
$m^0(T)$ is the magnetisation of the $0$-boundary state.

\begin{theorem}[decay for every $q \ge 5$]\label{thm:allq}
Let $q \ge 5$ and $T_0 = 1.334687$.
\begin{itemize}
\item[(a)] There is $c = c(q) > 0$ such that $\Gf(0, y; K) \le e^{-c|y|}$ for every $y \in \Z^2$ and every $0 < K \le 1/T_0$, that is, for
  every $T \ge T_0$.
\item[(b)] For every $T \ge T_0$ we have $m^0(T) = 0$, and $\langle e^{i\theta_x} \rangle = 0$ for every $x \in \Z^2$ in every Gibbs state.
\item[(c)] For $q = 6, 7, 8, 9$, statements (a) and (b) hold with $T_0$ replaced by $1.332691$, $1.332537$, $1.332527$ and $1.332526$,
  respectively.
\end{itemize}
\end{theorem}
\steps{}

The rate $c(q)$ comes from the decay theorem for the random-cluster model and is not explicit. For even $q \ge 6$,
Theorem~\ref{thm:decay-even} gives decay down to lower temperatures; the present theorem is of interest for odd $q$. It does not say
that the Gibbs state is unique;
Theorem~\ref{thm:gibbs} draws further conclusions for all charges and all Gibbs states.

A comparison of a spin model with a random-cluster model of real cluster weight is made by Alexander and Chayes
\cite[Prop.~1 and Thm.~3]{AlexanderChayes1997}, who bound the spin model itself, not its dual, and obtain uniqueness of the Gibbs
state when the comparison model is subcritical. With the critical point of \cite{BeffaraDuminilCopin2012a} inserted, their criterion, in our evaluation,
applies to the clock model with $q = 5$ only for temperatures above about $1.91$. Here the comparison is made on the dual side.

The proof has the following stages.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
stage & purpose \\
\midrule
duality on a face & writes the correlation of two vertices on the outer face as a ratio of two probabilities in a $\Z_q$ model on the faces \\
monotone dual weights (Lemma~\ref{allq:lem:mono}) & the dual bond weights decrease with the circular distance, for every $q$ \\
the injection lemma (Lemma~\ref{allq:lem:inj}) & given the bond variables, no spin value is more likely than the pinned value $0$ \\
the comparison (Lemmas~\ref{allq:lem:edge}, \ref{allq:lem:dom}) & two faces are at least as well connected as in a random-cluster model with parameters $(p, Q)$ \\
return to the original graph (Lemma~\ref{allq:lem:dual}) & ``the two faces are not connected'' becomes ``$x$ and $y$ are connected'' at the dual parameter $p^*$ \\
the dual criterion & one inequality between two explicit functions of $K$ says exactly that $p^*$ is subcritical \\
boundary decay (Theorem~\ref{thm:allq-boundary}) & exponential decay between vertices on the outer face, uniformly in the graph \\
from the boundary to the bulk (Lemma~\ref{lem:bulk}) & exponential decay of $\Gf$ \\
the certificate (Proposition~\ref{allq:prop:cert}) & the dual criterion holds at $K = 1/1.334687$ for every $q \ge 5$ \\
\bottomrule
\end{longtable}

\subsection{The dual weights and the dual criterion}

Since $e^{K\cos\varphi} = \sum_{n \in \Z} I_n(K) e^{in\varphi}$ with the modified Bessel functions $I_n = I_{-n}$, the dual weight~\eqref{bdy:eq-B} of a bond satisfies
\begin{equation}\label{allq:eq:bessel}
  B_K(d) = q \sum_{j \in \Z} I_{d + qj}(K) > 0, \qquad \sum_{d \in \Z_q} B_K(d) = q\, e^{K}.
\end{equation}
We normalise and put
\[
  W(d) = W_K(d) := \frac{B_K(d)}{B_K(0)}, \qquad d \in \Z_q .
\]
Then $W(0) = 1$, $W > 0$, $W(-d) = W(d)$, and $W(1) = t_q(K)$ is the one-bond correlation. Recall that $|d|_q$ is the circular
distance of $d$ from $0$, that is, $\min(d, q - d)$ for the representative $0 \le d < q$. We say that the dual weights are \emph{monotone} at $K$ if
\[
  W(d) \text{ is a non-increasing function of } |d|_q , \quad\text{and}\quad W(1) < 1 .
\]
Monotonicity is all that the comparison uses about the weights. Its first part holds in the range of couplings we need, for every $q$, and the proof is by hand.

\begin{lemma}[monotone dual weights]\label{allq:lem:mono}
Let $q \ge 2$ and $0 < K \le 1$. Then $W_K(d)$ is a non-increasing function of $|d|_q$; in particular $0 < W_K(d) \le 1$.
\end{lemma}
\steps{}

The idea is that $n \mapsto I_n(K)$ is decreasing and convex on $n \ge 0$ when $K \le 1$, and that summing a symmetric function with this
property over a residue class preserves the order.

\begin{proof}
In the series $I_n(K) = \sum_{i \ge 0} (K/2)^{2i + n}/(i!\,(i + n)!)$, the $i$-th term of $I_{n+1}$ is the $i$-th term of $I_n$ times
$(K/2)/(i + n + 1) \le K/(2(n + 1))$. Hence $I_{n+1}(K) \le \frac{K}{2(n+1)} I_n(K)$ for $n \ge 0$. For $K \le 1$ this gives $I_{n+1} \le \frac12 I_n$ and
\[
  I_n - 2 I_{n+1} + I_{n+2} \ge I_n - 2I_{n+1} \ge \Bigl(1 - \frac{K}{n+1}\Bigr) I_n \ge 0 .
\]
So the decrements $D(n) := I_n(K) - I_{n+1}(K)$, $n \ge 0$, are non-negative and non-increasing in $n$.

Let $0 \le d$ and $d + 1 \le q/2$. By \eqref{allq:eq:bessel},
\[
  \frac{B_K(d) - B_K(d+1)}{q} = \sum_{m \in \Z} \bigl( I_{|d + qm|}(K) - I_{|d + 1 + qm|}(K) \bigr) .
\]
For $m = j \ge 0$ the term is $D(d + qj)$. For $m = -(j+1)$ with $j \ge 0$ we have $|d + qm| = (j+1)q - d$ and $|d + 1 + qm| = (j+1)q - d - 1$, so the
term is $-D((j+1)q - d - 1)$. The series converges absolutely, so we may pair these two terms for each $j$. Each pair contributes
$D(d + qj) - D((j+1)q - d - 1)$, which is $\ge 0$ because $d + qj \le (j+1)q - d - 1$, i.e.\ $2d + 1 \le q$. Hence $B_K(d) \ge B_K(d+1)$ for
$0 \le d < d + 1 \le q/2$, and with $B_K(-d) = B_K(d)$ the claim follows.
\end{proof}
\steps{}

Define
\begin{equation}\label{allq:eq:params}
  p := 1 - W(1), \qquad \gamma = \gamma_q(K) := \frac{1 - W(1)}{\sum_{d \in \Z_q} W(d)}, \qquad
  Q_{\min} := \frac{p(1 - \gamma)}{\gamma(1 - p)}, \qquad Q_{\max} := \Bigl( \frac{p}{1 - p} \Bigr)^2 .
\end{equation}
The number $p$ will be the probability that a dual bond is open when its ends are already connected, and $\gamma$ a lower bound for that
probability in all other cases. The \emph{dual criterion} at $(q, K)$ is the inequality
\begin{equation}\label{allq:eq:crit}
  \gamma_q(K) > W_K(1) .
\end{equation}
Since $\sum_d W(d) \ge W(0) = 1$, we have $\gamma \le p$. Three consequences will be used. First, $Q_{\min} \ge 1$, because this is the inequality
$p(1 - \gamma) \ge \gamma(1 - p)$, i.e.\ $p \ge \gamma$. Second, the dual criterion implies $W(1) < \gamma \le 1 - W(1)$, so $W(1) < 1/2$, and the
strict inequality in the definition of monotone weights comes for free. Third,
\begin{equation}\label{allq:eq:window}
  Q_{\min} < Q_{\max} \iff \frac{1 - \gamma}{\gamma} < \frac{p}{1 - p} \iff \gamma > 1 - p = W(1) ,
\end{equation}
so the dual criterion says that the window $[Q_{\min}, Q_{\max})$ is not empty. The lower end of the window is what the comparison
needs; the upper end is what subcriticality needs.

\subsection{Bond variables for monotone weights}

Let $X$ be a finite multigraph, loops allowed, with a distinguished vertex $A$. We consider the $\Z_q$ model on $X$ pinned at $A$: the
configurations are $\sigma \in \Z_q^{V(X)}$ with $\sigma_A = 0$, and the probability $\mu(\sigma)$ is proportional to $\prod_{e = uv} W(\sigma_u - \sigma_v)$. Assume that
the weights are monotone. Following Edwards and Sokal~\cite{EdwardsSokal1988}, in the form used by Armend\'ariz, Ferrari and Soprano-Loto
\cite[Thm.~2.1]{ArmendarizFerrariSopranoLoto2015}, we add bond variables. Let $t_0 < t_1 < \dots < t_k = 1$ be the distinct values of $W$, and put
$r_0 = t_0$, $r_i = t_i - t_{i-1}$. Because the weights are monotone and $W(1) < 1$, we have $t_{k-1} = W(1)$ and $r_k = 1 - W(1) = p$. A bond
configuration is $\omega \in \{t_0, \dots, t_k\}^{E(X)}$; we call $\omega_e$ the \emph{level} of $e$. It is \emph{compatible} with $\sigma$, written
$\omega \sim \sigma$, if $\omega_e \le W(\sigma_u - \sigma_v)$ for every edge $e = uv$. Define the joint law
\begin{equation}\label{allq:eq:joint}
  \PP(\omega, \sigma) \;\propto\; \mathbf 1[\omega \sim \sigma]\, \mathbf 1[\sigma_A = 0] \prod_{e} r_{(e)}, \qquad r_{(e)} := r_i \text{ if } \omega_e = t_i ,
\end{equation}
and let $\phi$ be the law of $\omega$. Since $\sum_{i\,:\,t_i \le W(d)} r_i = W(d)$, summing over $\omega$ shows that $\sigma$ has law $\mu$. Given $\omega$, the
spins are uniformly distributed on
\[
  L_\omega := \{ \sigma : \sigma \sim \omega,\ \sigma_A = 0 \} .
\]
The constant configuration $\sigma = 0$ lies in every $L_\omega$, so $\phi(\omega) > 0$ for every $\omega$. An edge at level $1$ forces its two spins to be
equal, because $W(d) \le W(1) < 1$ for $d \ne 0$. We say that two vertices are \emph{$1$-joined} if a path of edges at level $1$ connects them.

The next lemma is the combinatorial heart of the section. For the cosine weight it is Lemma~2.4 of
\cite{ArmendarizFerrariSopranoLoto2015}, where it is remarked that it extends to weights with suitable reflection symmetries. Lemma~1.3.29 of the thesis of
Soprano Loto \cite{SopranoLoto2015} is a general version, which covers weights on $\Z_q$ that decrease strictly with the circular distance. We include the proof for monotone weights, which follows theirs. The companion paper~\cite{Order} applies the same scheme (levels on the bonds, this lemma, Lemma~\ref{allq:lem:edge} and Lemma~\ref{allq:lem:dom}) to the original weights in place of the dual ones, and obtains order at low temperature; the proofs of the corresponding lemmas there are close to those given here.

\begin{lemma}[injection lemma]\label{allq:lem:inj}
Let $q \ge 2$, let the weights $W$ be monotone, and let $X$, $A$, $\omega$ and $L_\omega$ be as above. For every vertex $x \ne A$, every $a \in \Z_q$ and every $\omega$,
\[
  |L_\omega(a)| \le |L_\omega(0)|, \qquad\text{where } L_\omega(a) := \{ \sigma \in L_\omega : \sigma_x = a \} .
\]
\end{lemma}
\steps{}

The proof is in Appendix~\ref{allq:app:inj}. It reflects a set of spins containing $\sigma_x$ in the axis that exchanges $a$ and $0$,
where the set is grown from $x$ and is just large enough for compatibility to survive. Monotone weights guarantee that all spins in this
set lie on the same side of the axis as $a$, so that the set never reaches the pinned vertex.

\begin{lemma}[one bond given the others]\label{allq:lem:edge}
Let $q \ge 2$ and let the weights $W$ be monotone. For an edge $e = uv$ of $X$ and a configuration $\omega'$ of levels on the other edges, let
$\alpha := \phi(\omega_e = 1 \mid \omega')$. Then
\begin{itemize}
\item[(a)] $\alpha = p$ if $u = v$, or if $u$ and $v$ are $1$-joined in $\omega'$;
\item[(b)] $\alpha \ge \gamma$ in all cases.
\end{itemize}
\end{lemma}
\steps{}

\begin{proof}
Let $M(d)$ be the number of configurations $\sigma$ with $\sigma_A = 0$ and $\sigma_v - \sigma_u = d$ that are compatible with $\omega'$ off $e$. By
\eqref{allq:eq:joint}, $\phi(\omega_e = t_i \mid \omega')$ is proportional to $r_i \sum_{d\,:\,W(d) \ge t_i} M(d)$. Summing over $i$, and using that only $d = 0$ has $W(d) = 1$,
\[
  \alpha = \frac{r_k M(0)}{\sum_{d} W(d) M(d)} , \qquad r_k = 1 - W(1) = p .
\]
Here $M(0) \ge 1$, by the constant configuration. In case (a) only $d = 0$ contributes to the denominator, and $\alpha = p$.

For (b) we may assume $u \ne v$, since $p \ge \gamma$. We claim $M(d) \le M(0)$. The constraints depend on differences of spins only.
Adding a constant to all spins therefore shows that $M(d)$ is also the number of configurations with $\sigma_u = 0$ and $\sigma_v = d$ that are compatible with
$\omega'$ off $e$, where now $u$ is pinned and $A$ is free. Lemma~\ref{allq:lem:inj}, applied to the graph $X$ without $e$, pinned at $u$, and to the
vertex $v$, gives the claim. Hence $\alpha \ge p/\sum_d W(d) = \gamma$.
\end{proof}
\steps{}

For $p \in (0, 1)$ and $Q > 0$ let $\mathrm{RC}_X(p, Q)$ be the free random-cluster measure on $X$: the probability measure on
$\xi \in \{0, 1\}^{E(X)}$ with weights proportional to $p^{|\xi|}(1 - p)^{|E(X)| - |\xi|} Q^{k_X(\xi)}$, where $|\xi|$ is the number of open edges and $k_X(\xi)$ the number of
connected components, isolated vertices included. Under this measure an edge is open, given the others, with probability $p$ if its ends are already
connected and with probability $p/(p + Q(1 - p))$ otherwise. The value $Q = Q_{\min}$ is the one for which the second number equals $\gamma$. This explains
the definition of $Q_{\min}$ and the next lemma.

\begin{lemma}[comparison with a random-cluster model]\label{allq:lem:dom}
Let $q \ge 2$, let the weights $W$ be monotone, and let $\gamma > W(1)$ and $Q_{\min} \le Q < Q_{\max}$. Then $\mathrm{RC}_X(p, Q)$ is stochastically dominated by the law of
$(\mathbf 1[\omega_e = 1])_{e \in E(X)}$ under $\phi$. In particular $\phi(N) \le \mathrm{RC}_X(p, Q)(N)$ for every decreasing event $N$ of the set of edges at level $1$.
\end{lemma}
\steps{}

The proof, in Appendix~\ref{allq:app:dom}, runs two Markov chains with the same random numbers and checks, with
Lemma~\ref{allq:lem:edge}, that their order is preserved.
This is the standard argument behind Holley's inequality~\cite{Holley1974}, \cite[Theorem~2.1]{Grimmett2006}, which is used in the same place in~\cite[proof of Theorem~2.3]{ArmendarizFerrariSopranoLoto2015}.

\subsection{Return to the original graph}

Let $H$ be a finite connected plane graph and let $x \ne y$ be two vertices on its outer face. Draw an additional edge $e_0$ from $x$ to $y$ inside the outer
face. Since $H$ is connected, $e_0$ splits the outer face into two faces, which we call $A$ and $b$. Let $H'$ be $H$ with $e_0$ added, and let $X$ be the
planar dual of $H'$ with the dual edge of $e_0$ removed. The vertices of $X$ are $A$, $b$ and the inner faces of $H$, and $X$ has one edge $e^*$ for each edge
$e$ of $H$. It may have loops and multiple edges. This is the dual graph of Proposition~\ref{prop:duality} for two marked vertices, with $A$ and $b$ as the two sectors.
Let $H/xy$ be the graph obtained from $H$ by identifying $x$ and $y$; its edges are those of $H$.
\begin{figure}[htbp]
\centering
\includegraphics[width=0.8\textwidth]{fig_allq-dual.pdf}
\caption{Planar duality with two marked vertices. The added edge $e_0$ from $x$ to $y$ splits the outer face of $H$ into two faces $A$ and $b$; the vertices of $X$ (circles) are $A$, $b$ and the inner faces of $H$. The thick edges form a chain of open edges of $H$ from $x$ to $y$, and the dashed segments are the dual edges that cross it, which are closed. Together with $e_0$ the chain separates $b$ from $A$.}\label{fig:allq-dual}
\end{figure}
\relax\space%
See Figure~\ref{fig:allq-dual}.

The next lemma is the planar duality of the random-cluster model \cite[Section~6.1]{Grimmett2006}, in a form with two marked vertices; we include the proof.
\begin{lemma}[planar duality]\label{allq:lem:dual}
Let $H$, $x$, $y$, $X$, $A$, $b$ be as above, let $p \in (0, 1)$ and $Q > 0$, and define $p^* \in (0, 1)$ by
\begin{equation}\label{allq:eq:pstar}
  \frac{p^*}{1 - p^*} = \frac{Q(1 - p)}{p} .
\end{equation}
\begin{itemize}
\item[(a)] $\mathrm{RC}_X(p, Q)(A \text{ is not connected to } b) = \mathrm{RC}_{H/xy}(p^*, Q)(x \text{ and } y \text{ are connected in } H)$.
\item[(b)] Let $Q \ge 1$ and $P := \mathrm{RC}_H(p^*, Q)(x \leftrightarrow y)$. The probability in \textup{(a)} equals $P/(P + (1 - P)/Q)$, and this is at most $Q P$.
\end{itemize}
\end{lemma}
\steps{}

The proof, by Euler's formula, is in Appendix~\ref{allq:app:dual}.

\subsection{Decay on the boundary}

The random-cluster model on $\Z^2$ with real cluster weight $Q \ge 1$ has critical point
\begin{equation}\label{allq:eq:pc}
  p_c(Q) = \frac{\sqrt Q}{1 + \sqrt Q} ,
\end{equation}
and for every $p' < p_c(Q)$ there are finite positive constants $C(p', Q)$, $c(p', Q)$ with
\begin{equation}\label{allq:eq:bdc}
  \phi_{p', Q}(x \leftrightarrow y) \le C(p', Q)\, e^{-c(p', Q)|x - y|} \qquad (x, y \in \Z^2) .
\end{equation}
These are Theorems~1 and~2 of Beffara and Duminil-Copin \cite{BeffaraDuminilCopin2012a}. Here $\phi_{p', Q}$ is the infinite-volume measure, which is unique for
$p' \ne p_c(Q)$ (see the end of Section~2.9 of \cite{BeffaraDuminilCopin2012a}, which refers to Theorem~(6.17) of \cite{Grimmett2006}); in particular it is the limit of the free measures on boxes. The definition of $Q_{\max}$ matches \eqref{allq:eq:pc}: with $p^*$
from \eqref{allq:eq:pstar},
\begin{equation}\label{allq:eq:sub}
  Q < Q_{\max} \iff \sqrt Q < \frac{p}{1 - p} \iff \frac{p^*}{1 - p^*} = \frac{Q(1 - p)}{p} < \sqrt Q \iff p^* < p_c(Q) .
\end{equation}

\begin{theorem}[decay between boundary vertices]\label{thm:allq-boundary}
Let $q \ge 3$ and $K > 0$. Assume that the dual weights are monotone at $K$ and that $\gamma_q(K) > W_K(1)$. Fix $Q \in [Q_{\min}, Q_{\max})$, let $p^*$ be given
by \eqref{allq:eq:pstar}, and let $C = C(p^*, Q)$ and $c = c(p^*, Q)$ be the constants in \eqref{allq:eq:bdc}. Then for every finite connected subgraph $H$ of
$\Z^2$ and all $x \ne y$ on the outer face of $H$,
\[
  G_H(x, y; K) \le \frac13\, \frac{\psi}{1 - \psi}, \qquad \psi := Q C e^{-c|x - y|}, \qquad\text{whenever } \psi < 1 .
\]
Moreover $G_H(x, y; K') \le C'' e^{-c|x - y|}$ for all such $H$, $x$, $y$ and all $0 < K' \le K$, with $C'' = 2QC$.
\end{theorem}
\steps{}

The mechanism is this. In the dual model the correlation is the ratio of the probabilities that the spin at the face $b$ is $1$ and $0$, when the face $A$ is
pinned at $0$. If $b$ is $1$-joined to $A$, the spin at $b$ is $0$. So a large ratio requires that $A$ and $b$ are not joined, and the comparison and planar duality bound
the probability of this by a connection probability in a subcritical model.

\begin{proof}
\emph{Duality.} Proposition~\ref{prop:duality} for the two marked vertices $x$, $y$ gives
\[
  G_H(x, y; K) = \frac{\mu(\sigma_b = 1)}{\mu(\sigma_b = 0)} ,
\]
where $\mu$ is the $\Z_q$ model on $X$ with weights $W$, pinned at $A$. (Dividing all weights by $B_K(0)$ does not change the ratio.)

\emph{The two probabilities.} Let $N$ be the event that $b$ and $A$ are not $1$-joined. Off $N$ we have $\sigma_b = \sigma_A = 0$, so $\mu(\sigma_b = 0) \ge 1 - \phi(N)$ and
$\mu(\sigma_b = 1) = \PP(\sigma_b = 1, N)$. Fix $\omega$. The map $\sigma \mapsto -\sigma$ is a bijection from $L_\omega(1)$ to $L_\omega(q - 1)$, where $L_\omega(a)$ now refers to
the vertex $b$. By Lemma~\ref{allq:lem:inj}, $|L_\omega(1)| = |L_\omega(q - 1)| \le |L_\omega(0)|$. The values $0$, $1$, $q - 1$ are distinct because $q \ge 3$, so the
conditional probability of $\sigma_b = 1$ given $\omega$ is at most $1/3$. Hence $\mu(\sigma_b = 1) \le \phi(N)/3$, and if $\phi(N) < 1$,
\[
  G_H(x, y; K) \le \frac13\, \frac{\phi(N)}{1 - \phi(N)} .
\]

\emph{Comparison.} The event $N$ is decreasing. Lemmas~\ref{allq:lem:dom} and \ref{allq:lem:dual} give
\[
  \phi(N) \le \mathrm{RC}_X(p, Q)(A \text{ is not connected to } b) \le Q P, \qquad P = \mathrm{RC}_H(p^*, Q)(x \leftrightarrow y) .
\]

\emph{Infinite volume.} Let $\Lambda$ be a box containing $H$. The free random-cluster measure on $H$ is the free measure on $\Lambda$ conditioned on the event that every edge of
$\Lambda$ outside $H$ is closed; the numbers of clusters differ only by the constant number of vertices of $\Lambda$ outside $H$. This event is decreasing and
$\{x \leftrightarrow y\}$ is increasing. For $Q \ge 1$ the free measure on $\Lambda$ is positively associated, so the conditioning can only lower the probability of the
connection. Finally, the free measures on boxes increase stochastically to the infinite-volume measure \cite[Ch.~4]{Grimmett2006}. Hence $P \le \phi_{p^*, Q}(x \leftrightarrow y)$.

\emph{Subcriticality.} We have $Q \ge Q_{\min} \ge 1$, and $p^* < p_c(Q)$ by \eqref{allq:eq:sub}. So \eqref{allq:eq:bdc} applies and $\phi(N) \le Q C e^{-c|x - y|} = \psi$.
Since $s \mapsto s/(1 - s)$ is increasing on $[0, 1)$, the first bound follows. If $\psi \le \frac12$, it gives $G_H \le \frac23 \psi$; if $\psi > \frac12$, then
$G_H \le 1 < 2\psi$. In both cases $G_H(x, y; K) \le 2QC e^{-c|x - y|}$. By Ginibre's inequality \cite{Ginibre1970}, $G_H(x, y; K')$ is non-decreasing in $K'$, and the last bound holds for all
$0 < K' \le K$ with the same constants.
\end{proof}
\steps{}

\subsection{The dual criterion at \texorpdfstring{$T = 1.334687$}{T = 1.334687}}

It remains to find couplings at which $\gamma_q(K) > W_K(1)$. By \eqref{allq:eq:bessel} the criterion can be written with the sum of the weights in closed form:
\begin{equation}\label{allq:eq:gammaB}
  \gamma_q(K) = \Bigl( 1 - \frac{B_K(1)}{B_K(0)} \Bigr) \frac{B_K(0)}{q\, e^K} = \frac{B_K(0) - B_K(1)}{q\, e^K} .
\end{equation}
For fixed $q$ this is an inequality between explicit numbers. As $q \to \infty$ the quantities $B_K(d)/q$ converge to $I_d(K)$ faster than exponentially, so many
values of $q$ can be covered by one inequality with a small error term; at the coupling used here this works for every $q\ge6$.

\begin{proposition}[the dual criterion holds for every $q \ge 5$]\label{allq:prop:cert}
Let $T_0 = 1.334687$ and $K_0 = 1/T_0$. Then $\gamma_q(K_0) > W_{K_0}(1)$ for every $q \ge 5$. For $q = 6, 7, 8, 9$ the inequality also holds at $K = 1/T$ with
$T = 1.332691$, $1.332537$, $1.332527$, $1.332526$, respectively.
\end{proposition}
\steps{}

The proof is in Appendix~\ref{allq:app:cert}. It is computer-assisted: for $q=5$ the inequality is certified in interval (ball) arithmetic, and for all $q\ge6$ at once it
follows from one further certified inequality between the values $I_0(K_0)$, $I_1(K_0)$, $e^{K_0}$ and a tail of the series $\sum_n I_n(K_0)$. The monotonicity of the
weights is not part of the computation, since Lemma~\ref{allq:lem:mono} covers every $q$.

The number $1.334687$ belongs to $q = 5$. For $q = 5$ the two sides of the criterion are equal at $T = 1.3346854\ldots$, and $1.334687$ is a
certified point just above this temperature. For $q \ge 6$ the margin at $T_0$ is much larger, and part (c) of the theorem gives slightly lower temperatures for $q \le 9$. For $q = 5$ and $T = T_0$ the quantities are
\[
  W(1) = 0.3512773\ldots, \quad \gamma = 0.3512781\ldots, \quad Q_{\min} = 3.4104858\ldots, \quad Q_{\max} = 3.4104973\ldots,
\]
and with $Q = Q_{\min}$ the dual parameter is $p^* = 0.6487218\ldots$, just below the critical value $p_c(Q) = 0.6487222\ldots$ of the random-cluster model with that cluster weight.

\subsection{Proof of Theorem \texorpdfstring{\ref{thm:allq}}{(decay for every q)}}

\begin{proof}[Proof of Theorem~\ref{thm:allq}]
We give the argument for $T_0 = 1.334687$; for part (c) replace $T_0$ by the value listed for $q$. Put $K_0 = 1/T_0 < 1$.

\emph{A slightly larger coupling.} For fixed $q$ the functions $K \mapsto W_K(1)$ and $K \mapsto \gamma_q(K)$ are continuous, and the inequality of
Proposition~\ref{allq:prop:cert} is strict. So there is $K_1 = K_1(q) \in (K_0, 1]$ with $\gamma_q(K_1) > W_{K_1}(1)$. By Lemma~\ref{allq:lem:mono} and the remark after
\eqref{allq:eq:crit}, the dual weights are monotone at $K_1$. We need the extra room only for part (b).

\emph{Part \textup{(a)}.} Theorem~\ref{thm:allq-boundary} at $K_1$ with $Q = Q_{\min}$ gives constants $c > 0$ and $C'' < \infty$, depending on $q$ only, with
$G_H(x, y; K) \le C'' e^{-c|x - y|}$ for every finite connected subgraph $H$ of $\Z^2$, all $x \ne y$ on its outer face and all $0 < K \le K_1$. Let $y \in \Z^2 \setminus \{0\}$. After a
lattice symmetry, which preserves $\Gf$ and the bound just stated, $y$ lies in the sector of Lemma~\ref{lem:bulk}. The staircase regions of that lemma in direction $y$ are finite connected
subgraphs of $\Z^2$ that have $0$ and $ny$ on their outer face whenever they contain them, so its hypothesis holds with $\mu = c$ and the constant $C''$. The lemma gives
$\Gf(0, ny; K) \le e^{-cn|y|}$ for every $n \ge 1$; take $n = 1$. For $y = 0$ there is nothing to prove. Thus the bound of (a) holds for every $0 < K \le K_1$, in particular for $K \le K_0$.

\emph{Part \textup{(b)}.} Let $0 < K \le K_0 < K_1$. We have just shown that $\Gf(0, x) \to 0$ as $|x| \to \infty$ at every coupling in $(0, K_1]$. So Lemma~\ref{gib:lem:order} with $k = 1$ and
$\beta_D = K_1$ applies at $\beta = K$. It gives $m^0(T) = 0$, and $\langle \cos(\theta_x - \alpha) \rangle = 0$ for every $x$, every angle $\alpha$ and every Gibbs state, i.e.\ $\langle e^{i\theta_x} \rangle = 0$.
The proof of that lemma uses nothing from the present section.
\end{proof}
\steps{}

\begin{remark}[how sharp is the criterion?]\label{allq:rem:calibration}
The computation above makes sense for every $q \ge 2$, and small $q$ show what it can and cannot do. For $q = 2$ the criterion $\gamma > W(1)$ reads $e^{-2K} > \tanh K$, and
equality is the self-duality relation of Kramers and Wannier \cite{KramersWannier1941}, that is, $T = \TI$. For $q = 3$ put $v = e^{3K/2}$; then $W(1) = (v - 1)/(v + 2)$ and $\gamma = 1/v$, and equality holds at
$v = 1 + \sqrt 3$, the critical point $T = 3/(2\ln(1 + \sqrt 3))$ of the three-state Potts model. In both cases the criterion is sharp. For $q = 4$ it is not: equality occurs near $T = 1.3546$, while
the critical temperature of the four-state clock model is $\TI/2$, that is $1.1345927$ rounded up. As $q \to \infty$ the temperature of equality tends to $1.3325\ldots$, which is far above
the temperatures reached for even $q$ and for the plane rotator in Theorem~\ref{thm:decay-even}.
\end{remark}
\steps{}
\relax\space%
\section{Gibbs states: no magnetisation and no partial order}\label{gib:sec}

Decay of the two-point function in the free state says that one particular state is disordered. In this section we draw the consequences for all Gibbs states: in the decay regime every Gibbs state is invariant under
the common rotations of all spins, and there is exactly one periodic Gibbs state at every coupling at which the pressure is differentiable. The point that needs an argument
is \emph{partial order}. For $q = 6$, for instance, one can imagine a phase in which $\cos\theta_x$ has mean zero but $\cos2\theta_x$ or $\cos3\theta_x$ has not, so that the symmetry group
$\Z_6$ is broken only down to a subgroup. The group structure alone does not exclude such a phase, and it does occur for other interactions (Remark~\ref{gib:rem:AT}). For the cosine interaction it does not occur. The idea is once more a reflection:
the one of Section~\ref{bel:sec} shows that the law of a single spin decreases with the distance from the boundary value, and for such a law no harmonic has a larger mean than the first one (Proposition~\ref{gib:prop:harmonics}). So all order parameters
vanish as soon as the magnetisation does, and this holds for odd and for even $q$. The passage from the order parameters to all Gibbs states is the
structure theory of Pfister~\cite{Pfister1982}, which we recall after the comparison.

\subsection{The first harmonic dominates the others}

\begin{proposition}[comparison of the harmonics]\label{gib:prop:harmonics}
Let $q\ge3$ be an integer, let $G$ be a finite graph with couplings $K_e\ge0$, fields $h_x\ge0$ and a set $P$ of vertices pinned at $\theta=0$, and let $\langle\,\cdot\,\rangle$ be the expectation of the measure~\eqref{bel:eq-gibbs}. For every vertex $x$:
\begin{itemize}
\item[(a)] the probability $p(n)$ of $\theta_x=2\pi n/q$ satisfies $p(-n)=p(n)$ and $p(0)\ge p(1)\ge\dots\ge p(\lfloor q/2\rfloor)$;
\item[(b)] for every integer $k$ that is not a multiple of $q$,
\[
  0\le\langle\cos k\theta_x\rangle\le\langle\cos\theta_x\rangle .
\]
\end{itemize}
Consequently the two-point functions of the free measure satisfy $0\le G_k(x,y)\le G_1(x,y)$ for all vertices $x,y$ and all $k\notin q\Z$. For the plane rotator \textup{(b)} and the last statement hold for every integer $k\ne0$.
\end{proposition}
\steps{}

The constant $1$ in~(b) cannot be improved, because both sides tend to $1$ at large couplings if some vertex is pinned. Part~(a) contains more than the statement that $0$ is the most likely value, which for boundary condition $0$ without a field is due to Armend\'ariz, Ferrari and
Soprano-Loto~\cite[Proposition~2.2]{ArmendarizFerrariSopranoLoto2015}. In the proof the axis of the reflection is that of Theorem~\ref{thm:below}. For odd $q$ one direction lies on this axis. This prevented a uniform lower bound on the couplings of the signs there; here we need only that they are not negative. For
any number $q$ of states, odd or even, and for every bond weight that does not increase with the distance of the angles, this embedding of Ising spins is in the author's preprint~\cite[Lemma~4.2]{Q5}, together with the identity that the mean of $a_x\sigma_x$ (in the notation of the proof below) is $\sin(\pi/q)\langle\cos\theta_x\rangle$. For the cosine interaction \cite[Lemma~8.9]{Q5} bounds one combination of the harmonics, the mean of $a_x^2\sigma_x$, by a multiple of the first harmonic. What is added here is the bound for each harmonic separately, by way of~(a), and the fields.

\begin{proof}
\emph{The conditional signs.} We may assume $x\notin P$. Put $a=\pi/q$, $u_y=a-\theta_y$ and $a_y=|\sin u_y|$. The reflection $\theta\mapsto2a-\theta$ maps $\Theta_q$ to itself and changes the sign of $u$. A direction with $\sin u=0$ is fixed by it; it occurs only for odd $q$, where it is the direction
$\theta=a+\pi$. If $\sin u_y\ne0$, we write $\sin u_y=a_y\sigma_y$ with $\sigma_y\in\{-1,1\}$. As in the proof of Theorem~\ref{thm:below},
\[
  \cos(\theta_y-\theta_z)=\cos u_y\cos u_z+\sin u_y\sin u_z,\qquad \cos\theta_y=\cos a\,\cos u_y+\sin a\,\sin u_y ,
\]
where $\cos u_y$ and $a_y$ depend only on the orbit of $\theta_y$. Condition on the orbits of all unpinned spins. Under this condition the signs $\sigma_y$ of the unpinned vertices with $a_y>0$ are uniform a priori; a vertex with $a_y=0$ has no sign, and all terms with $\sin u_y$ vanish. Pinned vertices have $\sin u=\sin a>0$, that is, the sign $+1$. So the
signs form an Ising model with the couplings $K_ea_ya_z\ge0$ and the fields $h_y\sin a\;a_y+\sum K_e\sin a\;a_y\ge0$, the sum being over the edges from $y$ to $P$. By Griffiths' inequality
\begin{equation}\label{gib:eq:sign}
  \E[\sigma_x\mid\text{orbits}]\ge0\qquad\text{whenever }a_x>0 .
\end{equation}

\emph{Part \textup{(a)}.} The symmetry $p(-n)=p(n)$ holds because the measure is invariant under $\theta\mapsto-\theta$. Let $0\le n<\lfloor q/2\rfloor$. The directions $-2\pi n/q$ and $2\pi(n+1)/q$ form one orbit of the reflection. For the first of them $u=(2n+1)a$, which lies in $(0,\pi)$ because $2n+1<q$, so its sign is $+1$ and that of the other is
$-1$. Averaging~\eqref{gib:eq:sign} over the event that $\theta_x$ is in this orbit gives $p(-n)-p(n+1)\ge0$.

\emph{Part \textup{(b)}.} The lower bound is the first inequality in~\eqref{bel:eq-ginibre}. For the upper bound we write $N_0=\lfloor q/2\rfloor$ and sum by parts. By~(a),
\[
  p(n)=\sum_{m=|n|}^{N_0}\lambda_m\quad(|n|\le N_0),\qquad \lambda_m=p(m)-p(m+1)\ge0\ \ (m<N_0),\qquad \lambda_{N_0}=p(N_0)\ge0 ,
\]
that is, $p=\sum_m\lambda_m\mathbf 1[|n|\le m]$ on $\Z_q$. The set $\{|n|\le N_0\}$ is all of $\Z_q$, on which the sum of $\cos(2\pi kn/q)$ is $0$. For $m<N_0$ the number $N=2m+1$ is less than $q$, and
\[
  \sum_{n=-m}^{m}\cos\frac{2\pi kn}q=\frac{\sin(Nk\pi/q)}{\sin(k\pi/q)} .
\]
It remains to show that the right side is largest for $k=1$. Since $\cos k\theta_x$ depends on $k$ only through $\pm k$ modulo $q$, we may take $1\le k\le q/2$. Let $M=\min(N,q-N)$, so that $1\le M\le q/2$ and $|\sin(Nk\pi/q)|=|\sin(Mk\pi/q)|$, while $\sin(N\pi/q)=\sin(M\pi/q)>0$. Put $f(\varphi)=\sin(M\varphi)/\sin\varphi$. On
$(0,\frac\pi{2M}]$ this function is positive and non-increasing, because $s\mapsto s\cot s$ is decreasing on $(0,\pi)$ and therefore $f'/f=M\cot M\varphi-\cot\varphi\le0$. The point $\varphi_1=\pi/q$ lies in this interval. Let $\varphi=k\pi/q\in[\varphi_1,\frac\pi2]$. If $\varphi\le\frac\pi{2M}$, then $|f(\varphi)|=f(\varphi)\le f(\varphi_1)$. If
$\varphi>\frac\pi{2M}$, then
\[
  |f(\varphi)|\le\frac1{\sin\varphi}\le\frac1{\sin\frac\pi{2M}}=f\Bigl(\frac\pi{2M}\Bigr)\le f(\varphi_1) .
\]
So $\langle\cos k\theta_x\rangle=\sum_{m<N_0}\lambda_m\sum_{|n|\le m}\cos(2\pi kn/q)$ is at most the same expression with $k=1$, which is $\langle\cos\theta_x\rangle$.

\emph{Two-point functions and the rotator.} By rotation invariance $G_k(x,y)$ is the mean of $\cos k\theta_x$ when $y$ is pinned at $0$ and $h=0$; for $x=y$ both sides are $1$. On a finite graph the expectations of the $q$-state model converge to those of the rotator as $q\to\infty$, being quotients of Riemann sums of continuous functions, and for given $k\ne0$ no
$q>|k|$ divides $k$.
\end{proof}
\steps{}

If one multiplies the conditional mean~\eqref{gib:eq:sign} by $\sin ku_x$ and uses $|\sin ku|\le k|\sin u|$, one obtains~(b) for $1\le k\le q/2$ directly, with the additional factor $k\sin(\pi/q)/\sin(k\pi/q)\le\pi/2$ on the right. That weaker form would suffice for everything that follows.

\subsection{What we use about Gibbs states}

We consider the model on $\Z^2$ at uniform coupling $K$ and write $\beta = K = 1/T$ for the inverse temperature. A Gibbs state is an infinite-volume state satisfying the DLR
equations, and it is \emph{periodic} if it is invariant under a subgroup of finite index of the translations. For a finitely supported $m\colon\Z^2 \to \Z_q$ (for the plane rotator, $m\colon\Z^2 \to \Z$)
we write $m\cdot\theta = \sum_xm(x)\theta_x$. The number
\[
  \tau(m) = \sum_xm(x) \in \Z_q \quad (\text{respectively } \Z)
\]
is the \emph{total charge} of $m$. A common rotation of all spins by $\alpha$ multiplies $e^{im\cdot\theta}$ by $e^{i\tau(m)\alpha}$. Recall that $\langle\cdot\rangle^0_\Lambda$ is the measure in a finite set
$\Lambda$ with all spins outside $\Lambda$ fixed at the angle $0$. The following facts are in~\cite{Pfister1982}; for the plane rotator, (i) and (ii) go back to Messager, Miracle-Sol\'e and Pfister~\cite{MessagerMiracleSolePfister1978}.

\begin{itemize}
\item[(i)] \emph{The $0$-boundary state} (equations (3.2) to (3.4), and Corollary~3.2). $\langle\cos m\cdot\theta\rangle^0_\Lambda \ge 0$ is non-increasing in $\Lambda$, and
$\langle\sin m\cdot\theta\rangle^0_\Lambda = 0$. The limit $\langle\cdot\rangle^0$ is a translation-invariant Gibbs state, and it is extremal among all Gibbs states.
\item[(ii)] \emph{Domination} (Lemma~3.1). For every finite $\Lambda$, every boundary condition $\theta$ outside $\Lambda$, every $m$ and every real $\alpha$, the expectation of $\cos(m\cdot\theta-\alpha)$ in
$\Lambda$ with this boundary condition is at most $\langle\cos m\cdot\theta\rangle^0_\Lambda$.
\item[(iii)] \emph{Monotonicity} (Proposition~4.1 and its proof). $\langle\cos m\cdot\theta\rangle^0$ is non-decreasing in $\beta$; this is the inequality used between (4.3) and (4.4) there. In a finite volume it is Ginibre's second inequality
\cite[Proposition~3 and Example~4]{Ginibre1970}, because the derivative in $\beta$ is a sum of covariances of cosines, and it passes to the limit. The set
\[
  I(\beta) = \{m : \langle\cos m\cdot\theta\rangle^0 > 0\}
\]
is a subgroup of the group of all $m$, and it contains the subgroup $I_0$ generated by the $m$ that occur in the energy.
\item[(iv)] \emph{Regular temperatures} (Corollary~4.3). The \emph{pressure} is $\lim_\Lambda|\Lambda|^{-1}\ln Z_\Lambda$, with $Z_\Lambda$ the partition function of the free measure in the box $\Lambda$ at the coupling $\beta$. Call $\beta$ \emph{regular} if the pressure is differentiable at $\beta$. At a regular $\beta$, and only there,
$\langle\cos m\cdot\theta\rangle = \langle\cos m\cdot\theta\rangle^0$ for all $m \in I_0$ and all translation-invariant Gibbs states; at a regular $\beta$ this holds even for all periodic Gibbs states.
\item[(v)] \emph{Decomposition} (Proposition~4.4). Let $S_0$ and $S(\beta) \subseteq S_0$ be the groups of the angle configurations $\vartheta$ with $e^{im\cdot\vartheta} = 1$ for all $m \in I_0$, respectively for all
$m \in I(\beta)$. Every Gibbs state with $\langle\cos m\cdot\theta\rangle = \langle\cos m\cdot\theta\rangle^0$ for all $m$ that occur in the energy is a unique mixture, over $\vartheta \in S_0/S(\beta)$, of the states
obtained from $\langle\cdot\rangle^0$ by the rotations $\theta \mapsto \theta+\vartheta$.
\end{itemize}

The pressure is a convex function of $\beta$, being a limit of convex functions; so all but countably many $\beta$ are regular. (Pfister defines regularity with the free energy, which is $-1/\beta$ times the pressure; for $\beta>0$ this is the same.) In our model the $m$ that occur in the energy are the differences $\delta_u-\delta_v$ of nearest neighbours. Since $\Z^2$ is connected, they
generate all $m$ of total charge zero:
\begin{equation}\label{gib:eq:I0}
  I_0 = \ker\tau .
\end{equation}
In particular $k(\delta_0-\delta_x) \in I_0$ for every $k$ and $x$. We write $m^0_k(\beta) := \langle\cos k\theta_0\rangle^0$ for the order parameter of charge $k$; for $k = 1$ it is the magnetisation $m^0$.

\subsection{Order parameters vanish}

\begin{lemma}[order parameters from decay]\label{gib:lem:order}
Let $q \ge 2$ or $q = \infty$, let $k \ge 1$, and let $\beta_D > 0$ be such that $\Gf_k(0,x) \to 0$ as $|x| \to \infty$ at every $\beta \le \beta_D$. Then, at every $\beta < \beta_D$, and also at $\beta = \beta_D$ if
$\beta_D$ is regular, $m^0_k(\beta) = 0$ and $\langle\cos(k\theta_x-\alpha)\rangle = 0$ for every $x$, every real $\alpha$ and every Gibbs state.
\end{lemma}
\steps{}

The free state and the $0$-boundary state are different objects, and the hypothesis concerns the first, the conclusion the second. The link is fact~(iv): at a regular temperature all
translation-invariant Gibbs states have the same two-point functions. The remaining temperatures are then reached by monotonicity.

\begin{proof}
Let first $\beta \le \beta_D$ be regular. The free state is a translation-invariant Gibbs state: the expectation of $\cos m\cdot\theta$ in the free measure on a finite graph is monotone in the graph by Ginibre's inequality
and that of $\sin m\cdot\theta$ vanishes by the symmetry $\theta \mapsto -\theta$, so all $\langle e^{im\cdot\theta}\rangle$ converge to limits that do not depend on the sequence of volumes, and the DLR equations pass to the
limit. Fact~(iv) with $m = k(\delta_0-\delta_x) \in I_0$ gives
\[
  \Gf_k(0,x) = \langle\cos k(\theta_0-\theta_x)\rangle^0 = \langle\cos k\theta_0\cos k\theta_x\rangle^0+\langle\sin k\theta_0\sin k\theta_x\rangle^0 .
\]
An extremal Gibbs state is trivial on the tail $\sigma$-field and hence clustering. For the clock models, whose spins take finitely many values, this is \cite[Theorem~6.58]{FriedliVelenik2017}, which is stated there for spins $\pm1$ with proofs that apply to every finite spin space; for the rotator it is
\cite[Theorem~6.85]{FriedliVelenik2017}, for compact spin spaces. The standard reference is Georgii~\cite{Georgii2011}, and Pfister uses the property for $\langle\cdot\rangle^0$ in the proof of his Corollary~3.6.
Since $\langle\cdot\rangle^0$ is translation invariant and $\langle\sin k\theta_0\rangle^0 = 0$, the right side tends to $m^0_k(\beta)^2$ as $|x| \to \infty$. The left side tends to $0$ by hypothesis. So
$m^0_k(\beta) = 0$.

If $\beta < \beta_D$ is arbitrary, there is a regular $\beta'$ with $\beta < \beta' < \beta_D$, and $0 \le m^0_k(\beta) \le m^0_k(\beta') = 0$ by fact~(iii).

Finally let $\langle\cdot\rangle$ be any Gibbs state at such a $\beta$. By the DLR equations and fact~(ii), $\langle\cos(k\theta_x-\alpha)\rangle \le \langle\cos k\theta_x\rangle^0_\Lambda$ for every finite
$\Lambda \ni x$, and the right side decreases to $m^0_k(\beta) = 0$ as $\Lambda$ grows. Applying this to $\alpha$ and to $\alpha+\pi$ we get $\langle\cos(k\theta_x-\alpha)\rangle = 0$.
\end{proof}
\steps{}

\begin{remark}[the endpoint]\label{gib:rem:endpoint}
At $\beta = \beta_D$ itself the lemma asks for regularity, because the monotonicity argument needs decay at some larger $\beta$. When decay is derived from strict inequalities between continuous functions of
$\beta$, these inequalities persist slightly beyond the last value at which they were checked, and the endpoint is covered without any assumption on regularity. This is so in
Theorem~\ref{thm:decay-even}, and also for the magnetisation in Theorem~\ref{thm:allq} at the smallest temperatures named there, for each fixed $q$. The thresholds of Corollary~\ref{cor:thresholds} are covered too, because they lie strictly inside the open ranges of Theorem~\ref{star:thm-open}(a).
\end{remark}
\steps{}

\subsection{Every Gibbs state is rotation invariant}

We can now combine the comparison of the harmonics with the decay theorems. A \emph{common rotation} adds the same allowed angle $2\pi j/q$ to all spins.

\begin{theorem}[no partial order; the periodic Gibbs state]\label{thm:gibbs}
Let $q\ge3$ be an integer, and consider the clock model on $\Z^2$ at uniform coupling $\beta=1/T>0$.
\begin{itemize}
\item[(a)] For every $k\notin q\Z$ and all $x\in\Z^2$ we have $0\le\Gf_k(0,x)\le\Gf(0,x)$ and $0\le m^0_k(\beta)\le m^0(\beta)$. So if $\Gf$ decays exponentially, then every $\Gf_k$ with $k\notin q\Z$ does, with at least the same rate.
\item[(b)] Suppose that $m^0(\beta)=0$. Then $I(\beta)=\ker\tau$, and $\langle e^{im\cdot\theta}\rangle=0$ in every Gibbs state for every $m$ of total charge $\tau(m)\ne0$. Every Gibbs state is invariant under the common rotations; in particular each $\theta_x$ is uniformly distributed on $\Theta_q$.
\item[(c)] Suppose that $m^0(\beta)=0$ and that $\beta$ is regular. Then $\langle\,\cdot\,\rangle^0$ is the only periodic Gibbs state. In particular it is the only translation-invariant one, and it coincides with the free state.
\item[(d)] We have $m^0(\beta)=0$ in each of the following cases: $q\ge4$ is even and $T>T_{\mathrm{dec}}(q)$; $q\in\{6,8,10,12\}$ and $1/T<K^*_{\mathrm{dec}}(q)$ (Proposition~\ref{prop:closed}(c)), in particular $T\ge1.0828805$ for $q=6$, $T\ge1.0822187$ for $q=8$ and $T\ge1.0822148$ for $q=10$, $12$; $q\ge5$ is arbitrary and $T\ge1.334687$; $q=7$ and $T\ge1.332537$; $q=9$ and $T\ge1.332526$.
\end{itemize}
\end{theorem}
\steps{}

The hypothesis in (b) and~(c) concerns the charge $1$ only. Given the comparison of the harmonics, both parts are applications of the results of Pfister~\cite{Pfister1982} (Lemma~3.1, Proposition~4.1, Corollary~4.3 and Proposition~4.4).
The theorem does not say that the Gibbs state is unique. In (c) non-periodic states are not excluded, although by~(b) they too are invariant under the common rotations; and at the exceptional couplings at which the pressure is not differentiable, at most countably many, we make no statement on the number of periodic states.

\begin{proof}
(a) Proposition~\ref{gib:prop:harmonics} gives $0\le G_{k,\Lambda_L}(0,x)\le G_{1,\Lambda_L}(0,x)$. Applied to $\Lambda\cup\partial\Lambda$ with $P=\partial\Lambda$ and $h=0$ it gives $0\le\langle\cos k\theta_0\rangle^0_\Lambda\le\langle\cos\theta_0\rangle^0_\Lambda$. Let $L\to\infty$ and $\Lambda\uparrow\Z^2$.

(b) By~(a), $m^0_k(\beta)=0$ for every $k\notin q\Z$. By fact~(iii) and~\eqref{gib:eq:I0}, $I(\beta)$ is a group that contains $\ker\tau$. Suppose that it contained some $m$ with $\tau(m)=k\ne0$. Since $m-k\delta_0\in\ker\tau\subseteq I(\beta)$, it would contain the difference $k\delta_0$, that is, $m^0_k(\beta)>0$, a contradiction. So $I(\beta)=\ker\tau$.

Let $\tau(m)\ne0$. Then $\langle\cos m\cdot\theta\rangle^0=0$. For any Gibbs state $\langle\,\cdot\,\rangle$ and every real $\alpha$, the DLR equations and fact~(ii) give $\langle\cos(m\cdot\theta-\alpha)\rangle\le\langle\cos m\cdot\theta\rangle^0_\Lambda$ for every finite $\Lambda$, and the right side tends to $0$. With $\alpha$ and $\alpha+\pi$ we get
$\langle\cos(m\cdot\theta-\alpha)\rangle=0$ for all $\alpha$, that is, $\langle e^{im\cdot\theta}\rangle=0$.

A common rotation by $\alpha$ multiplies $\langle e^{im\cdot\theta}\rangle$ by $e^{i\tau(m)\alpha}$. This factor is $1$ if $\tau(m)=0$, and otherwise the expectation is $0$. So the rotation changes none of these numbers. The functions $e^{im\cdot\theta}$ with $m$ supported in a finite set $\Lambda$ span all functions of $(\theta_x)_{x\in\Lambda}$, hence the state is invariant. For
one site this means that the law of $\theta_x$ is uniform.

(c) By~(b), $I(\beta)=I_0$, so $S(\beta)=S_0$ and the group $S_0/S(\beta)$ is trivial. At a regular $\beta$ every periodic Gibbs state satisfies the hypothesis of fact~(v), by fact~(iv), and fact~(v) then says that it equals $\langle\,\cdot\,\rangle^0$. The free state is a translation-invariant Gibbs state, as shown in the proof of
Lemma~\ref{gib:lem:order}, so it is this state.

(d) The first case is Theorem~\ref{thm:decay-even}(c), and the last three are Theorem~\ref{thm:allq}(b) and~(c). In the second case let $\beta<K^*_{\mathrm{dec}}(q)$ and choose $\beta_D$ with $\beta<\beta_D<K^*_{\mathrm{dec}}(q)$. By Theorem~\ref{star:thm-open}(a), $\Gf$ decays exponentially at every coupling up to $\beta_D$, so Lemma~\ref{gib:lem:order} with $k=1$ applies. The temperatures named are larger than $1/K^*_{\mathrm{dec}}(q)$ (Table~\ref{star:tab-closed}).
\end{proof}
\steps{}

The comparison of the harmonics gives an alternative that is valid at every temperature.

\begin{corollary}[symmetric or fully ordered]\label{gib:cor:dichotomy}
Let $q\ge3$ and $\beta>0$. Either every Gibbs state is invariant under the common rotations, or $m^0(\beta)>0$ and the $q$ common rotations of $\langle\,\cdot\,\rangle^0$ are $q$ different extremal Gibbs states. At a regular $\beta$ the periodic Gibbs states are, in the first case, the state $\langle\,\cdot\,\rangle^0$ alone and, in the second
case, exactly the mixtures of these $q$ states.
\end{corollary}
\steps{}

\begin{proof}
If $m^0(\beta)=0$, this is Theorem~\ref{thm:gibbs}(b) and~(c). Let $m^0(\beta)>0$. The state $\langle\,\cdot\,\rangle^0$ is extremal by fact~(i), and so are its rotations. They are different, since $\langle\cos\theta_0\rangle^0>0$ and $\langle\sin\theta_0\rangle^0=0$. Moreover $\delta_0\in I(\beta)$. As $I(\beta)$ is a group that contains $\ker\tau$, it
contains every $m$, so that $S(\beta)$ is trivial, while $S_0$ consists of the $q$ constant configurations. At a regular $\beta$ facts~(iv) and~(v) say that every periodic Gibbs state is a mixture of the $q$ states, and every such mixture is a translation-invariant Gibbs state.
\end{proof}
\steps{}

\begin{remark}[the interaction matters]\label{gib:rem:AT}
The proof of Proposition~\ref{gib:prop:harmonics} uses the form of the interaction, and for other ferromagnetic interactions partial order does occur. For the four-state model with the bond energy $-\lambda_1\cos(\theta_x-\theta_y)-\cos2(\theta_x-\theta_y)$, a symmetric Ashkin--Teller model, Pfister~\cite[Section~5.3]{Pfister1982} shows that for $0<\lambda_1<1$ there is an interval of temperatures with
$\langle\cos2\theta_0\rangle^0>0$ and $\langle\cos\theta_0\rangle^0=0$. The proof breaks down there because the second harmonic gives some of the signs negative couplings.
\end{remark}

\subsection{Faster decay of higher charges}

Theorem~\ref{thm:gibbs}(a) gives every charge the rate of the charge $1$. For the charges for which the product inequality is available, the boundary comparison gives more: the rate is multiplied by $k$.

\begin{proposition}[rates for higher charges]\label{gib:prop:rates}
Let $q\ge4$ be even and $k\in\{1,2,q/2\}$, or let $q=\infty$ and $k\ge1$. If $T>T_{\mathrm{dec}}(q)$, that is, $\Kt<K_c$, then for all $x\in\Z^2$
\[
  \Gf_k(0,x) \le \exp\bigl(-k\,m_{\mathrm I}(\Kt;e_1)\,|x|_\infty\bigr), \qquad m_{\mathrm I}(\Kt;e_1) = -\ln\tanh\Kt-2\Kt > 0 .
\]
\end{proposition}
\steps{}

For the plane rotator the condition holds in particular if $\beta\le0.9116588$. The proof repeats that of Theorem~\ref{thm:decay-even} for the charge $k$, and then compares all directions with the axis. Such a comparison, $\Gf_k(0,x)\le\Gf_k(0,|x|_\infty e_1)$, is known. For the clock model with every $q\ge2$ and for the rotator, at every coupling, in the free and in the $0$-boundary state and for every charge $k$, it is Lemma~4.1(ii) of~\cite{Rot}, whose hypotheses are verified there in Theorem~1.7. For $k=1$ and the rotator it follows already from Corollary~2 of Messager and Miracle-Sol\'e~\cite{MessagerMiracleSole1977}, and the resulting decay in $|x|_\infty$ is also in~\cite[(6.3)]{OpenAI2026XY}; for the five-state model see also Proposition~3.5(b) of~\cite{Q5}, where further references are given. With this result only the decay along the axis would remain to be shown; we keep the short argument from the product inequality.

\begin{proof}
The product inequality holds for $k\in\{1,2,q/2\}$ by Lemma~\ref{lem:product}(a), (b), (c), and for every $k$ for the rotator by Lemma~\ref{lem:product}(d). Consider the direction $x = e_1 = (1,0)$, for which the staircase regions
are rectangles with $0$ and $ne_1$ on the lower side, hence on the outer face. For such a rectangle $R$, Theorem~\ref{thm:boundary-k} and \eqref{blk:eq:isingrate} give
\[
  G_{k,R}(0,ne_1) \le \bigl(\langle s_0s_{ne_1}\rangle_{R,\mathrm I;\Kt}\bigr)^k \le e^{-kn\,m_{\mathrm I}(\Kt;e_1)} .
\]
By Lemma~\ref{lem:bulk} with $C = 1$ and $M = k\,m_{\mathrm I}(\Kt;e_1)$ we get $\Gf_k(0,ne_1) \le e^{-nM}$ for every $n \ge 1$. For a general $x \ne 0$ we may assume $x = (a,b)$ with $a \ge |b|$, so that
$|x|_\infty = a$. The product inequality, first in boxes and then in the limit, translation invariance and the reflection $(u,w) \mapsto (u,-w)$ give
\[
  \Gf_k(0,2ae_1) \ge \Gf_k(0,(a,b))\,\Gf_k((a,b),(2a,0)) = \Gf_k(0,(a,b))\,\Gf_k(0,(a,-b)) = \Gf_k(0,x)^2 .
\]
Hence $\Gf_k(0,x)^2 \le e^{-2aM}$. The rate is positive by Theorem~\ref{thm:decay-even}(b), and its explicit value is \eqref{blk:eq:onsager}.
\end{proof}
\steps{}

\subsection{What was known}

\emph{The plane rotator.} For the rotator in two dimensions no decay is needed to exclude order: every Gibbs state is
rotation invariant at every temperature. This strong form of the theorem of Mermin and Wagner~\cite{MerminWagner1966} is due to Dobrushin and Shlosman~\cite{DobrushinShlosman1975}; see also Pfister~\cite{Pfister1981}. So all order parameters vanish. Moreover
Bricmont, Fontaine and Landau~\cite[Theorem~2.1 and Corollary~2.3]{BricmontFontaineLandau1977} show that the two-dimensional rotator has only one translation-invariant equilibrium state at every temperature, and McBryan and Spencer~\cite{McBryanSpencer1977} bound its two-point function by a power of the distance at low temperature. For the clock models the symmetry group is finite, and this argument is not available. The analogue for the rotator of the results of Pfister used here is due to Fr\"ohlich and Pfister~\cite{FrohlichPfister1983} (Propositions~3.4 and~3.5). That for the rotator all order parameters vanish with the magnetisation, and that the translation-invariant state is then unique, in any dimension, is also Theorem~3(2) of Messager, Miracle-Sol\'e and Pfister~\cite{MessagerMiracleSolePfister1978} and Theorem~2.1 of~\cite{BricmontFontaineLandau1977}; for the decay of all truncated correlations at least at the rate of the two-point function see Bricmont~\cite[Section~4]{Bricmont1977} and Dunlop~\cite[Theorem~3 and the remark after it]{Dunlop1979}.

\emph{Clock models.} If $k$ is prime to $q$, no comparison of harmonics is needed: $I(\beta)$ is a group, so $k\delta_0\in I(\beta)$ would imply $\delta_0\in I(\beta)$. The comparison is needed for the charges that have a common factor with $q$. Messager, Miracle-Sol\'e and Pfister remark at the end of~\cite{MessagerMiracleSolePfister1978} (p.~28) that their results hold also for discrete plane vector systems. The second of the two correlation inequalities on which their argument rests is stated there for single-spin distributions that are symmetric with respect to both coordinate axes, which for the clock model means even $q$. The proof given here is the same for even and odd $q$. We have not found the inequality of Proposition~\ref{gib:prop:harmonics}(b) stated in the works cited here.

For the clock models with many states the vanishing of the one-site order parameters is known on a larger range. For every $q \ge 11$, every coupling $0 < K \le K_{\mathrm{hi}}(q)$ with $K_{\mathrm{hi}}(q) > 2.058$, and every charge $l \notin q\Z$, Theorem~1.1(i) of~\cite{Q11} shows by a different method that $\langle e^{il\theta_x}\rangle = 0$ in every Gibbs state. For $q\ge17$ see also \cite[Theorem~1.2(i$'$)]{Q17}. The range of~\cite{Q11} contains all temperatures in
Theorem~\ref{thm:gibbs}(d). With $m^0=0$ from there, parts (b) and~(c) of Theorem~\ref{thm:gibbs} hold for $q\ge11$ at every $K\le K_{\mathrm{hi}}(q)$, respectively at every regular one; these two statements are not formulated in~\cite{Q11}. The companion paper~\cite{Order} shows $m^0=0$ on a longer range for $q\ge20$, for $q\ge63$ at every $K\le q^2/65$, and the same remark applies there. For the temperatures of Theorem~\ref{thm:gibbs}(d) the theorem is therefore of interest mainly for $5\le q\le10$.
\relax\space%
\section{Related work}\label{sec:literature}

Several ingredients of this paper are known, and some of its statements are known in special cases. Table~\ref{lit:tab} lists the closest works and says how they are related to ours; the text after it gives details that do not fit into a table.

{\small
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\caption{Closest earlier statements.}\label{lit:tab}\\
\toprule
statement & where printed & relation to this paper\\
\midrule
\endfirsthead
\toprule
statement & where printed & relation to this paper\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Order}}\\
For even $q$, order for $T<\TI\sin^2(\pi/q)$, from a conditional Ising model and Griffiths' inequality & \cite{PatrascioiuRichardSeiler1990}, eqs.~(10)--(12) & Same threshold and same idea as in Theorem~\ref{thm:order-even}. Their comparison is for the two-point function and has the factor $2\sin^2(\pi/q)$; ours is for the magnetisation in a field, or with pinned spins, and has the factor $1$. Improved by the star condition for $q=6,8,10,12$ (Theorem~\ref{thm:order-star})\\
At least $q$ Gibbs states at low temperature for every $q\ge2$, with an explicit criterion & \cite{ArmendarizFerrariSopranoLoto2015}, Theorem~1.1 & Stronger than our range for $q=5$ and $q=7$, weaker for the even $q$ in Table~\ref{int:tab}\\
For every $q\ge5$, a magnetised state with boundary condition $0$ for $T\le16.5/q^2$ & companion paper \cite{Order}, in preparation & By comparison with a random-cluster model; stronger than our range for odd $q$, weaker for even $q\ge6$\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Decay}}\\
Rotator at coupling $K$ bounded by the Ising model at coupling $K/2$, hence $\beta_c\ge\ln(1+\sqrt2)$ & \cite{AizenmanSimon1980}, eqs.~(1), (2) & All pairs of vertices of any graph; our coupling $\Kt$ is at most $K/2$\\
Earlier lower bounds for the rotator: $\beta_c\ge\frac12$; decay if $I_1(\beta)/I_0(\beta)<\frac14$, that is $\beta\le0.5164$; $\beta_c\ge4/7$; $\beta_c\ge0.6838$; $\beta_c\ge0.7368$ (from walks of length $16$; the authors remark that for walks of large length they have no rigorous proof of one step); $\beta_c\ge0.7996$ & \cite{Simon1980}, Theorem~4.2 and (4.2), from \cite{AizenmanSimon1980b}; \cite{Lieb1980}, Theorem~4; \cite{BrydgesFrohlichSpencer1982}, Theorem~3.1; \cite{ItoKugoTamura1996a}, Table~I; \cite{ItoKugoTamura1996b}, Table~1; \cite{ItoKugoTamura1997}, Corollary~1 and Table~I & Other methods\\
Rotator bounded by the Ising model with $\tanh\Kt=I_1/I_0$, all pairs of vertices of a plane graph; decay for $\beta<0.911658\ldots$ & \cite{McBee2026}, Theorems~1.1, 1.2 & Contains the two-point case of Theorem~\ref{thm:boundary} for $q=\infty$; no clock models, multipoint functions or higher charges\\
Spin models bounded by a random-cluster model with real cluster weight & \cite{AlexanderChayes1997}, Proposition~1, Theorem~3 & Applied to the spin model itself; we apply such a comparison to the dual model (Section~\ref{allq:sec})\\
Critical point and exponential decay of the random-cluster model on $\Z^2$ & \cite{BeffaraDuminilCopin2012a} & Used in Theorem~\ref{thm:allq}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Tools}}\\
Monotonicity of correlations for rotators and clock models & \cite{Ginibre1970} & Used throughout\\
Model with $kr$ states bounded by the one with $r$ states; structure of the periodic Gibbs states & \cite{Pfister1982}, Lemma~5.1, Section~4 & Used in Section~\ref{gib:sec}; the first gives the entries $d$ of Table~\ref{int:tab}\\
For the rotator: the free energy (equivalently the pressure) is differentiable at $\beta_0$ if and only if the pure phases at $\beta_0$ are the rotations of one state; where it is continuously differentiable, every periodic equilibrium state is translation invariant & \cite{FrohlichPfister1983}, Propositions~3.4, 3.5 & No decay is assumed; rotator analogue of the results of Pfister behind parts (b) and (c) of Theorem~\ref{thm:gibbs}\\
Product inequality at charge $1$ & rotator: \cite{VanEngelenburgLis2021}, Lemma~19 of version~2 of the preprint; even $q$: consequence of \cite{KunzPfisterVuillermot1976}; $q=5$: \cite{Q5}, Proposition~3.5 & Case (a) of Lemma~\ref{lem:product}\\
Duality for two vertices on a face, $q=5$ & \cite{Q5}, Proposition~5.2 & Special case of Proposition~\ref{prop:duality}\\
Comparison of all directions with the axis, for the clock model with every $q$, the rotator and every charge; for $q=5$ & \cite{Rot}, Theorem~1.7 with Lemma~4.1(ii); \cite{Q5}, Proposition~3.5(b) & Compare Proposition~\ref{gib:prop:rates} and Lemma~\ref{star:lem-axis}\\
Sign with respect to a reflection as an Ising variable in $\Z_N$ models & \cite{Q5}, Section~4.2, with earlier references & Used in Sections~\ref{bel:sec}, \ref{bdy:sec} and~\ref{gib:sec}\\
\end{longtable}}

\paragraph{Order at low temperature.} That the symmetry is broken at low temperature is noted without a constant by Fr\"ohlich and Spencer~\cite[Section~7.1]{FrohlichSpencer1981}, who refer to a standard Peierls argument. Ortiz, Cobanera and Nussinov~\cite[Appendix~E]{OrtizCobaneraNussinov2012} give a Peierls argument for the clock model, with the estimate $(1-\cos(2\pi/q))/\ln6$ for the temperature it reaches; this is below $\TI\sin^2(\pi/q)$, since $1-\cos(2\pi/q)=2\sin^2(\pi/q)$ and $2/\ln6=1.116\ldots$ Einhorn, Savit and Rabinovici~\cite[eq.~(2.9)]{EinhornSavitRabinovici1980} estimate the transition heuristically by the entropy of domain walls.
Contour estimates derived from correlation inequalities, for one- and two-component spins, are in Bricmont and Fontaine~\cite{BricmontFontaine1981}.

\paragraph{Comparisons for related models.} For a generalised rotator with an additional second harmonic, Plaga~\cite[Theorem~3]{Plaga2026} bounds the two-point functions of the charges $1$ and $2$ by correlations of an Ashkin--Teller model, for all pairs of vertices. Lis~\cite[Proposition~18]{Lis2022b} shows an inequality of Simon's type for Ashkin--Teller models on arbitrary finite graphs with $J_e\ge0$, $U_e\le0$ and $\cosh 2J_e\ge e^{-2U_e}$. Durand and Lammers~\cite{DurandLammers2026} combine the duality of Kadanoff and Ceva with Ginibre's inequality for the rotator and
show that its mass is the right derivative, at slope zero, of the free energy of the dual heights. None of these compares a clock model or the rotator with the Ising model at equal single-bond correlation.

\paragraph{Other routes to decay for the rotator.} The inequality of Simon~\cite{Simon1980} in the form of Lieb~\cite{Lieb1980}, extended to plane rotators by Rivasseau~\cite{Rivasseau1980}, reduces decay to a condition on a finite box, which can in principle be checked for larger and larger boxes. A computer-assisted renormalisation of tensor networks by Ebel, Kennedy and Rychkov~\cite[Section~3.3]{EbelKennedyRychkov2027} places the rotator in the high-temperature phase for $\beta\le0.18995$. In the other direction, the two-point function of the rotator does not decay exponentially for $K\ge2.0582154$ \cite[Corollary~14.16]{Convex}.

\paragraph{The product inequality.} Table~\ref{lit:tab} names the sources of the inequality at charge $1$. For the rotator, the published article of van Engelenburg and Lis does not contain the lemma of the preprint. For even $q$, the derivation from the result of Kunz, Pfister and Vuillermot is explained in \cite[Section~3.4]{Q5}. The
short proof by conditioning on the cosines, which we give in Section~\ref{blk:sec}, is also in \cite[proof of Lemma~6.1]{OpenAI2026XY} for the rotator and in \cite[Appendix~B]{Q5} for the five-state model.

\paragraph{The intermediate phase.} Theorems about the massless regime, named in Section~\ref{int:sec-before}, are complementary to ours; the companion paper~\cite{Order} extends the interval of~\cite{Q11} for $q\ge20$, and for $q\ge63$ it reaches the coupling $q^2/65$. For $q=12$, for example, the results can be combined.
The model is ordered for $T\le0.1546461$ (Theorem~\ref{star:thm-open}(b)); it has neither magnetisation nor exponential decay for $0.3869\le T\le0.4858$ \cite[Theorem~1.1]{Q11}; and its free two-point function decays exponentially for $T\ge1.0822148$ (Theorem~\ref{star:thm-open}(a)).

\paragraph{Two recent sources on the rotator.}\phantomsection\label{lit:sec-recent}
Two recent sources that have not appeared in a journal bear on the threshold of the plane rotator. McBee \cite{McBee2026} (26 December 2026) shows that on every finite connected plane multigraph with free boundary conditions the two-point function of the rotator with couplings $\beta_e$ is bounded, for every pair of vertices, by that of the Ising model with couplings $K_e$,
$\tanh K_e=I_1(\beta_e)/I_0(\beta_e)$. On $\Z^2$ this gives exponential decay for $\beta<0.911658856602\ldots$ His proof uses a discrete Pr\'ekopa--Leindler inequality for the dual heights and differs from ours. Our comparison was obtained independently, as the case $q=\infty$ of the argument for even $q$; his text appeared while this paper was being written, and for the two-point function of the rotator his is the stronger statement, since ours needs both points on one face (see also Table~\ref{lit:tab}).
Theorem~\ref{star:thm-open}(a) extends the range to $\beta\le0.9240310$. The second source is the public repository \cite{OpenMathAgents2026}, which contains open, unreviewed submissions that claim larger values. The largest we found is decay for all $\beta<137/125=1.096$ (pull request 352652 of 24 December 2026, revised on 26 December, read at revision 82d05362; pull request 352762 of 24 December 2026, read at revision 8093ae8c, claims $2737/2500=1.0948$). It
compares the variance of the gradient of the dual height in a strip of 405 edges with a lower bound $2/\pi$ at the critical point, and it relies on a computer calculation, which we have not reproduced.
The same repository contains submissions that, like Section~\ref{star:sec}, sum out or pin the spins of one sublattice of the rotator and compare the result with the Ising model; the values they claim are decay for $\beta<0.887$ (pull request 283494, opened on 13 December 2026), $0.89108$ (294258, 14 December), $0.89344$ (295107, 14 December) and $0.899427$ (389282, 27 December). We read them on 29 December 2026. They concern the rotator only.
All four pin the spins of one sublattice to four angles, integrate out the others, and replace the resulting star weights one after the other by those of a subcritical comparison model. Submission 389282 compares with the star weight of a four-state clock model; its condition is that a kernel built from the two weights, in the variables of two copies of the model, is positive semidefinite. Submission 283494 obtains two coupled layers of Ising signs, removes one of them by covariance inequalities, and then asks for inequalities between the two coefficients of the star averaged over the angle and those of an Ising star. Submission 294258 ends with inequalities of the same kind, but uses a stronger correlation bound, computed on a finite patch, when the layer is removed; submission 295107 does the same with a patch that contains both layers.
The star condition of Definition~\ref{def:star} differs from all of these. On the decay side it is imposed on the weights of the dual heights and not on those of the spins, and for each choice of the orbits it asks that a function of five signs has non-negative Walsh coefficients, so that Griffiths' second inequality applies. It covers clock models as well, but on the decay side it needs both points on one face of the region, whereas the comparisons in the submissions hold for all pairs of sites of the pinned sublattice. We have read the parts of the four texts that concern this comparison; we have not checked their proofs in full, and we have not run their programs.
\relax\space%
\section{Summary and open problems}\label{sec:conclusion}

This section sums up the results and the limit of the method, and lists open problems.

\paragraph{What is shown.} The paper gives explicit ranges of order and of exponential decay on $\Z^2$ (Theorems~\ref{int:thm-decay} and~\ref{int:thm-order}, Table~\ref{int:tab}). The decay ranges for even $q$ and for the plane rotator come from a comparison with the Ising model on finite plane graphs (Theorem~\ref{int:thm-boundary}), and the one for every $q\ge5$ from a comparison with a random-cluster model. On the ordered side the threshold of Patrascioiu, Richard and Seiler is raised by between $1.4$ and $1.8$ per cent for $q=6$, $8$, $10$, $12$.
In the decay ranges, for finite $q$, every Gibbs state is invariant under the common rotations of the spins (Theorem~\ref{int:thm-gibbs}); uniqueness of the Gibbs state is not shown.

\paragraph{The limit of the method.} Section~\ref{int:sec-not} says which temperatures and models are left open. The star condition cannot bring the thresholds noticeably closer to the transitions: Proposition~\ref{prop:closed} determines its limit exactly, and Theorem~\ref{star:thm-open} covers every coupling up to it, the limit itself excluded. To approach the transitions one would have to sum over larger groups of heights, or use a comparison model other than the Ising model.

\paragraph{Open problems.}
\begin{enumerate}
\item \emph{Odd $q$.} Does the boundary comparison with $\tanh\Kt=t_q(K)$ hold for odd $q\ge5$? It fails for $q=3$ (Proposition~\ref{prop:q3}), so a proof would have to use the size of $q$ and not only a reflection. A positive answer would lower the decay threshold for $q=5$ and $q=7$ from about $1.33$ to about $1.10$.
\item \emph{All pairs of vertices.} Does the comparison hold for even $q$ without the condition that $x$ and $y$ lie on a common face? For the rotator it does, by \cite[Theorem~1.1]{McBee2026}.
More is true for the rotator: the argument of~\cite{McBee2026} uses planarity only in its Lemma~3.1, and \cite[Lemma~3.3]{LeakeMohammadiYekta2026} gives the statement of that lemma on every finite graph. Together they give, on every finite graph with couplings $\beta_e\ge0$ and for every $b\in\Z^V$ with $\sum_vb_v=0$, the bound $\langle\cos(\sum_vb_v\theta_v)\rangle\le\langle\prod_{v:\,b_v\text{ odd}}s_v\rangle$ with the Ising couplings $\tanh\Kt_e=I_1(\beta_e)/I_0(\beta_e)$, which are at most the couplings $\beta_e/2$ of~\cite{AizenmanSimon1980}. We have not found this combination stated, and we do not use it. For even $q$ and two vertices $x,y$ the same route needs that, for all integers $k_e\ge0$, the number of $\Z_q$-valued flows $n$ with $|n_e|_q\le k_e$ and divergence $\delta_y-\delta_x$ is at most the number with divergence $0$. For $q=4$ this holds: write each angle as a pair of signs $(\sigma_v,\tau_v)$, so that the factor $\sum_{|n|_4\le k}e^{in(\theta_v-\theta_u)}$ of an edge $uv$ is $1$, $1+\sigma_u\sigma_v+\tau_u\tau_v$ or $(1+\sigma_u\sigma_v)(1+\tau_u\tau_v)$ for $k=0$, $k=1$ and $k\ge2$; the two numbers are, up to the same factor, the averages over the signs of the product of these factors, multiplied by $\sigma_x\sigma_y$ (by the symmetry between $\sigma$ and $\tau$), respectively by $1$; on expanding the product, they count the terms in which the set $A$ of edges that carry $\sigma_u\sigma_v$ has boundary $\{x,y\}$, respectively is even, and the set $B$ of edges that carry $\tau_u\tau_v$ is even, and for a given $B$ there are either no sets $A$ of the first kind or as many as of the second.
On general graphs we do not know whether it holds for $q\ge6$.
If the comparison held for all pairs of vertices, the passage from the boundary to the bulk would not be needed for the decay of $\Gf$.
\item \emph{The star condition for every even $q$.} For the hypotheses of Theorems~\ref{thm:star-decay} and~\ref{thm:order-star} the inequality $F_4>3F_0$ of Proposition~\ref{prop:closed} is necessary. Is it sufficient, for couplings close to $K^*$, for every even $q\ge6$? We verified this for $q=6$, $8$, $10$, $12$ and, on the decay side, for the rotator.
\item \emph{Product inequality for all charges.} Does $G_k(x,y)\ge G_k(x,z)\,G_k(z,y)$ hold in the clock model for every charge $k$? Lemma~\ref{lem:product} contains the charges $1$, $2$ and $q/2$ for the clock model and all charges for the rotator.
The question concerns rates, not partial order, which Proposition~\ref{gib:prop:harmonics} excludes at every temperature. For the charges in Lemma~\ref{lem:product} the rate obtained is $k$ times as large (Proposition~\ref{gib:prop:rates}); the product inequality for the charge $k$ would give the same for every $k\le q/2$ when $q$ is even.
\end{enumerate}
\relax\space%
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\paragraph{Use of AI systems.} The proofs presented in this paper, their verification and the text were produced by AI systems (Anthropic Claude models:
Claude Fable 5.2 as the directing agent, with Claude Fable, Opus and Sonnet sub-agents) under the direction of the author, who set the goal, the strategy and the scope of the work and takes
responsibility for it. The refereeing was done by AI systems, not by human referees; a part of it was done by a model of another family (OpenAI's \texttt{gpt-6.2-sol}). The author has not independently verified every step of the proofs. Appendix~\ref{sec:howchecked} describes how the work was produced and checked and names the main things that were not done; the complete list is in the production record in the supplement.

\paragraph{A referee report by an AI system.} The following were proposed in a referee report by another AI system (OpenAI's \texttt{gpt-6.3-astra}): the comparison of the higher harmonics with the first one, with a constant that is at most $\pi/2$, and the resulting theorem on the Gibbs states for every $q$ (Proposition~\ref{gib:prop:harmonics} and Theorem~\ref{thm:gibbs}); the comparison from below with pinned spins and the construction that gives the magnetisation at the endpoint (Proposition~\ref{star:prop-lower} and Corollary~\ref{star:cor-states}); and the direct sign tests and the open ranges up to the roots of $F_4=3F_0$ (Proposition~\ref{star:prop-direct} and Theorem~\ref{star:thm-open}). In checking them we improved the constant of the first to $1$, and we certified the sign tests on whole rectangles of couplings $(K,K')$.

\paragraph{Support.} The author was supported by the U.S. Department of Energy, Office of Science, under the Funding Opportunity Announcement
Scientific Discovery through Advanced Computing: High Energy Physics, LAB 22-2580, and by the National Science Foundation under
Grant No.~2139536 (Characteristic Science Applications for the Leadership Class Computing Facility).
Any opinions, findings and conclusions or recommendations expressed in this material are those of the author(s) and do not
necessarily reflect the views of the National Science Foundation.
The computations for this work, including the certified computations of Appendix~\ref{star:app-cert}, were carried out on the Big
Red~200 supercomputer at Indiana University. This research was supported in part by Lilly Endowment, Inc., through its support
for the Indiana University Pervasive Technology Institute.
Access to the OpenAI Codex tool, used for the reading by a model of another family described in Appendix~\ref{sec:howchecked}, was provided by
Indiana University through its ChatGPT Edu licence.
The usage credits for the Anthropic Claude models that served as the main agents of this work were supplied by the author.
\relax\space%
\phantomsection
\relax\space%
\appendix
\section{How this work was produced and checked}\label{sec:howchecked}

\paragraph{Use of AI systems.} The work was initiated and directed by the author, who set its goal and decided its strategy and scope. The proofs and their verification were produced by AI
systems (Anthropic Claude models: Claude Fable 5.2 as the directing agent, with Claude Fable, Opus and Sonnet sub-agents) under that direction. The paper was drafted by them and revised at the author's direction. The author has not
independently verified every step of the proofs. The author takes responsibility for this work and for its presentation.

The kinds of checks were sentence-by-sentence readings by fresh AI agents that saw only the paper, on copies with planted errors,
readings of parts by a model of another family (OpenAI's \texttt{gpt-6.2-sol}), a program for every computer-assisted statement, with a second, independently written one for the star
certificates, the closed-form roots and the criterion of Section~\ref{allq:sec}, exact numerical tests, comparison of citations with the sources, and literature searches. A referee report by a further AI system (OpenAI's \texttt{gpt-6.3-astra}) was received; its proposals were checked line by line and by exact tests before they entered.
``Refereed'', ``reader'' and ``verifier'' always mean AI systems, not peer review by a journal.

Not every part had a second referee. Quoted results are used as stated.
The literature searches have limits;
for some works the journal pages were not compared. We could not obtain \cite{Georgii2011,Higuchi1981}; they are cited through the works named beside them.

The complete list of what was not done, and details with counts and dates, are in the production record in the supplement, doi:10.5281/zenodo.25769598.
\relax\space%
\section{Proofs for the boundary comparison}\label{bdy:app}

This appendix contains the proofs that were postponed in Section~\ref{bdy:sec}: the duality on a face, its limit for the plane rotator, and the inequality for the dual weights. The first is bookkeeping with currents and heights, and the second is dominated convergence. The third is a reflection argument for a pair of random walks, and it is the place where the evenness of $q$ enters a second time.

\subsection{Duality on a face}\label{bdy:app-duality}

We expand the Boltzmann weights into Fourier series, carry the sources away along the arcs to the new vertex $o$, and use that a circulation on a connected plane graph is the gradient of a height function on its faces. The points that need care are the orientation of the arcs and the count of heights.

\begin{proof}[Proof of Proposition~\ref{prop:duality}]
Let $w=e^{2\pi i/q}$. Put $c_x=(-1)^jk$ for $x=x_j$ and $c_x=0$ for the other vertices, and
\[
Z[c]=\sum_{n\in\Z_q^V}w^{\sum_xc_xn_x}\prod_{e=xy}e^{K_e\cos(\theta_x-\theta_y)},\qquad \theta_x=\frac{2\pi n_x}q .
\]
Then $Z[c]/Z[0]$ is the expectation of $w^{\sum_xc_xn_x}=\exp\bigl(ik\sum_j(-1)^j\theta_{x_j}\bigr)$.

\emph{Currents.} Choose an orientation of every edge. Fourier inversion on $\Z_q$ gives $e^{K\cos(2\pi d/q)}=q^{-1}\sum_{\eta\in\Z_q}B_K(\eta)w^{\eta d}$, where $B_K$ is real and even. Insert this for every edge $e$, oriented from $x$ to $y$, with $d=n_x-n_y$, and sum over $n$. The sum over $n_x$ gives $q$ if $(\operatorname{div}\eta)_x+c_x=0$ in $\Z_q$ and $0$ otherwise, where $(\operatorname{div}\eta)_x$ is the sum of $\eta$ over the edges that leave $x$ minus the sum over the edges that enter $x$. Hence
\begin{equation}\label{bdy:eq-currents}
Z[c]=q^{|V|-|E|}\sum_{\eta\,:\,\operatorname{div}\eta=-c}\ \prod_eB_{K_e}(\eta_e).
\end{equation}

\emph{The sources are carried to $o$.} Orient every arc from $x_j$ to $o$ and give it the current $c_{x_j}$. The extended current has divergence $0$ at every vertex of $G$, and also at $o$, because $\sum_jc_{x_j}=0$. So the currents in~\eqref{bdy:eq-currents} correspond one to one to the $\Z_q$-valued circulations on the connected plane graph $G+o$ whose value on the arc from $x_j$ is $c_{x_j}$ for every $j$.

\emph{Circulations are gradients of heights.} Let $G'=(V',E')$ be a finite connected plane graph with face set $F'$. For $\phi\colon F'\to\Z_q$ let its gradient be the current
\[
\eta_e=\phi(\text{face to the right of }e)-\phi(\text{face to the left of }e).
\]
It is a circulation, since the sum around a vertex telescopes. Two height functions have the same gradient if and only if they differ by a constant, because any two faces are joined by a path that crosses edges. So there are $q^{|F'|-1}$ gradients. The divergence maps $\Z_q^{E'}$ onto the functions on $V'$ with sum $0$, because $G'$ is connected, so there are $q^{|E'|-|V'|+1}$ circulations. By Euler's formula the two numbers are equal, and every circulation is a gradient.

\emph{The heights of the sectors.} Apply this to $G'=G+o$. Its faces are the faces of $G$ other than $F$ and the sectors $S_1,\dots,S_{2n}$; here we use that $F$ is a disc (on the sphere, if $F$ is the unbounded face), which holds because $G$ is connected. The sectors $S_{j-1}$ and $S_j$ (with $S_0=S_{2n}$) lie on the two sides of the arc from $x_j$. All arcs are oriented towards $o$, so there is one sign $\varepsilon\in\{-1,1\}$ with
\[
\phi(S_j)-\phi(S_{j-1})=\varepsilon c_{x_j}=\varepsilon(-1)^jk\qquad(1\le j\le2n).
\]
Hence all even sectors have one common height, and all odd sectors have this height minus $\varepsilon k$. We fix the additive constant by $\phi=0$ on the even sectors. Then $\phi=-\varepsilon k$ on the odd sectors. Since the weights are even, we may replace $\phi$ by $-\phi$ if $\varepsilon=1$, and we obtain $\phi=k$ on the odd sectors. For $c=0$ all sectors have the height $0$. The edges of $G+o$ other than the arcs are the edges of $G$, and $e^*$ joins the two sides of $e$. So~\eqref{bdy:eq-currents} becomes
\[
Z[c]=q^{|V|-|E|}\,Z^\dagger[\phi=0\text{ on the even sectors},\ \phi=k\text{ on the odd sectors}],
\]
and $Z[0]=q^{|V|-|E|}Z^\dagger[\phi=0\text{ on all sectors}]$. Both are positive because $B_{K_e}>0$ for $K_e>0$. Their ratio is real, so it is the expectation of the real part $\cos\bigl(k\sum_j(-1)^j\theta_{x_j}\bigr)$.
\steps{}
\end{proof}

Connectedness of $G$ is used for the count of circulations and for the shape of $F$. 

\subsection{Duality on a face for the plane rotator}\label{bdy:app-duality-rotator}

We let $q\to\infty$ in Proposition~\ref{prop:duality}, with the graph, the couplings, the points $x_j$ and the charge $k$ fixed. The left side converges because sums over $\Theta_q$ become integrals. On the right side the number of height configurations grows with $q$. We describe a configuration by its increments along a spanning tree of $G^\dagger$; the weights of the tree edges then provide a summable bound that does not depend on $q$.

\begin{proof}[Proof of Proposition~\ref{bdy:prop-duality-rotator}]
\emph{The left side.} The correlation for finite $q$ is the quotient of the averages over $\Theta_q^V$ of two fixed continuous functions of the angles. As $q\to\infty$ these averages converge to the averages over the torus $(\R/2\pi\Z)^V$, and the limit of the denominator is positive. So the left side of~\eqref{bdy:eq-duality} converges to its value for the plane rotator.

\emph{A spanning tree of $G^\dagger$.} The graph $G^\dagger$ is connected. Indeed, its vertices are the faces of $G+o$. The arcs form a star with centre $o$ and distinct end points, that is, a tree, and the complement of an embedded tree in the sphere is connected. So any two faces of $G+o$ can be joined by a curve that avoids the arcs and the vertices and crosses only edges of $G$. Let $\mathcal T$ be a spanning tree of $G^\dagger$ with root $S_{2n}$, a sector on which the height is $0$ in both partition functions, and orient its edges away from the root. For $d=(d_t)_{t\in\mathcal T}\in\Z^{\mathcal T}$ let $\phi^d$ be the integer-valued height function with $\phi^d(S_{2n})=0$ and increment $d_t$ along each $t\in\mathcal T$. Every integer-valued height function that vanishes at $S_{2n}$ is $\phi^d$ for exactly one $d\in\Z^{\mathcal T}$. Every $\Z_q$-valued one is the reduction modulo $q$ of $\phi^d$ for exactly one $d$ with
\begin{equation}\label{bdy:eq-range}
-q/2<d_t\le q/2\qquad\text{for all }t\in\mathcal T .
\end{equation}

\emph{The right side as a sum over $\Z^{\mathcal T}$.} Let $b_{q,e}(m)=B_{K_e}(m)/q=\sum_{j\in\Z}I_{m+qj}(K_e)$, by~\eqref{bdy:eq-B}. If all weights $B_{K_e}$ are replaced by $b_{q,e}$, the quotient in~\eqref{bdy:eq-duality} does not change. After this replacement the numerator is $\sum_{d\in\Z^{\mathcal T}}f_q(d)$, where
\[
f_q(d)=\prod_{e^*=uv}b_{q,e}\bigl(\phi^d(u)-\phi^d(v)\bigr)
\]
if $d$ satisfies~\eqref{bdy:eq-range} and $\phi^d$ is congruent modulo $q$ to $0$ on the even and to $k$ on the odd sectors, and $f_q(d)=0$ otherwise. Let $f_\infty(d)$ be the product of the weights $I_{\phi^d(u)-\phi^d(v)}(K_e)$ if $\phi^d$ is equal to $0$ on the even and to $k$ on the odd sectors, and $0$ otherwise. The denominator is the case $k=0$.

\emph{Convergence for fixed $d$.} When $q$ is large, depending on $d$ and $k$, condition~\eqref{bdy:eq-range} holds, and the congruences on the sectors are equalities. Moreover, for fixed $m$ and $q>|m|$, the integers $m+qj$ with $j\ne0$ have modulus at least $q-|m|$, and every modulus occurs at most twice among them, so that
\[
0\le b_{q,e}(m)-I_m(K_e)\le2\sum_{l\ge q-|m|}I_l(K_e)\longrightarrow0\qquad(q\to\infty).
\]
Hence $f_q(d)\to f_\infty(d)$.

\emph{A summable bound.} Put $g_e(m)=2\sum_{l\ge m}I_l(K_e)$ for $m\ge0$; this is non-increasing in $m$. All integers congruent to $m$ modulo $q$ have modulus at least $|m|_q$, and every modulus occurs at most twice, so $b_{q,e}(m)\le g_e(|m|_q)\le g_e(0)$. For an edge $t$ of the tree and $d_t$ as in~\eqref{bdy:eq-range} we have $|d_t|_q=|d_t|$. We use the first bound on the edges of the tree and the second on the others. For all $q$ and all $d\in\Z^{\mathcal T}$ this gives
\[
\begin{gathered}
0\le f_q(d)\le\prod_{e^*\notin\mathcal T}g_e(0)\ \prod_{t\in\mathcal T}g_t(|d_t|),\\
\sum_{m\in\Z}g_t(|m|)\le4\sum_{l\ge0}(l+1)\,I_l(K_t)<\infty \qquad\bigl(\text{by } I_l(K)\le (K/2)^l e^{K^2/4}/l!\bigr),
\end{gathered}
\]
where $g_t$ and $K_t$ belong to the edge of $G$ that $t$ crosses. The right side of the first inequality does not depend on $q$ and is summable over $\Z^{\mathcal T}$.

\emph{Conclusion.} By dominated convergence the numerator and the denominator converge to $\sum_df_\infty(d)$ for the charges $k$ and $0$. These are the two partition functions with integer heights. They are finite, and they are positive because all $I_m(K_e)$ are positive and there are height functions with the prescribed values on the sectors. So the right side of~\eqref{bdy:eq-duality} converges to the quotient named in the proposition.
\end{proof}
\steps{}

\subsection{The dual weights}\label{bdy:app-weights}

We now show that $B_K(1)B_K(m)\ge B_K(0)B_K(m+1)$ for even $q\ge4$ and $1\le m\le q/2-1$. Log-concavity of $B_K$ on $\{0,\dots,q/2\}$ would give this, but it does not hold in general: for $q=8$ and $K=1$ one has $B_K(3)^2<B_K(2)B_K(4)$. We therefore compare the two products directly. They are the probabilities of two events for a pair of random walks, and we match the paths of one event with paths of the other by three reflections.

\begin{proof}[Proof of Lemma~\ref{bdy:lem-weights}]
\emph{Two random walks.} From $\sum_{n\in\Z}e^{-K}I_n(K)z^n=\exp\bigl(\frac K2(z+z^{-1})-K\bigr)$ we see that $e^{-K}I_n(K)$ is the probability that a continuous-time walk $X$ on $\Z$, started at $0$, with jumps $+1$ and $-1$ at rate $\frac12$ each, is at $n$ at time $K$. By~\eqref{bdy:eq-B}, $e^{-K}B_K(d)/q$ is the probability that $X\equiv d$ modulo $q$ at time $K$. Let $Y$ be an independent copy of $X$. Then
\[
\frac{e^{-2K}}{q^2}\bigl[B_K(1)B_K(m)-B_K(0)B_K(m+1)\bigr]=\PP(E_2)-\PP(E_1),
\]
where, at time $K$,
\[
E_2=\{X\equiv m,\ Y\equiv1\ (\mathrm{mod}\ q)\},\qquad E_1=\{X\equiv m+1,\ Y\equiv0\ (\mathrm{mod}\ q)\}.
\]

\emph{Sum and difference.} Let $S=X+Y$ and $D=X-Y$. Every jump of $X$ or $Y$ changes $(S,D)$ by one of the four vectors $(\pm1,\pm1)$, each with probability $\frac14$. So, given the total number $N$ of jumps, $S$ and $D$ are independent simple random walks of $N$ steps started at $0$. Solving for $X$ and $Y$,
\begin{align*}
E_1&=\{S\equiv m+1\ (\mathrm{mod}\ q),\ D\equiv S\ (\mathrm{mod}\ 2q)\},\\
E_2&=\{S\equiv m+1\ (\mathrm{mod}\ q),\ D\equiv S-2\ (\mathrm{mod}\ 2q)\}.
\end{align*}
From now on $N$ is fixed. We write $\PP_N$ for the conditional probability, and $S_N$, $D_N$ for the positions after $N$ steps. There are two cases for the class of $S_N$ modulo $2q$:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
$S_N$ modulo $2q$ & $D_N$ modulo $2q$ on $E_1$ & $D_N$ modulo $2q$ on $E_2$\\
\midrule
$m+1$ & $m+1$ & $m-1$\\
$m+1+q$ & $m+1+q$ & $m-1+q$\\
\bottomrule
\end{tabular}
\end{center}

\emph{First reflection: paths of $D$ that visit $m+q\Z$.} Let $m+qj$ be the first point of $m+q\Z$ that the path of $D$ visits, and reflect the path in this point after the visit. This sends the final position $D_N$ to $2m+2qj-D_N$, so it exchanges the classes $m+1$ and $m-1$ modulo $2q$, and it exchanges the classes $m+1+q$ and $m-1+q$. For each value of $S_N$ it is a bijection between the paths of $E_1$ and the paths of $E_2$ that visit $m+q\Z$. These paths cancel in $\PP_N(E_2)-\PP_N(E_1)$.

\emph{Paths of $D$ that avoid $m+q\Z$.} Since $0<m<q$, these stay strictly between $m-q$ and $m$. In this interval the class $m-1$ modulo $2q$ has the single point $m-1$, the class $m+1+q$ has the single point $m+1-q$, and the classes $m+1$ and $m-1+q$ have no point. Let $\widetilde D$ be the walk $D$ killed at $m-q$ and at $m$. By the independence of $S$ and $D$,
\begin{align}\label{bdy:eq-leftover}
\PP_N(E_2)-\PP_N(E_1)={}&\PP(S_N\equiv m+1\ (\mathrm{mod}\ 2q))\ \PP(\widetilde D_N=m-1)\notag\\
&{}-\PP(S_N\equiv m+1+q\ (\mathrm{mod}\ 2q))\ \PP(\widetilde D_N=m+1-q).
\end{align}
We show that each factor of the second product is at most the corresponding factor of the first.

\emph{Second reflection: the walk $S$.} Consider $S$ on the cycle $\Z_{2q}$, and the reflection $z\mapsto2m+2+q-z$. It exchanges $m+1$ and $m+1+q$. Because $q$ is even it has the two fixed points $m+1\pm q/2$ on the cycle, and these separate $m+1$ from $m+1+q$. The start $0$ is on the side of $m+1$ if $m+1<q/2$, and it is a fixed point if $m+1=q/2$. So every path from $0$ to $m+1+q$ visits a fixed point. Reflecting it after the first visit gives an injective map into the paths from $0$ to $m+1$. Therefore
\[
\PP(S_N\equiv m+1+q\ (\mathrm{mod}\ 2q))\le\PP(S_N\equiv m+1\ (\mathrm{mod}\ 2q)).
\]

\emph{Third reflection: the killed walk.} The reflection $z\mapsto2m-q-z$ exchanges the two killing points $m-q$ and $m$, and it exchanges $m-1$ and $m+1-q$. Its centre $m-q/2$ is an integer because $q$ is even. The centre is negative because $m<q/2$, and it lies strictly between $m+1-q$ and $m-1$ because $q>2$. So every path of $\widetilde D$ from $0$ to $m+1-q$ visits the centre. Reflecting it after the first visit gives a path to $m-1$ that is not killed either, and the map is injective. Therefore $\PP(\widetilde D_N=m+1-q)\le\PP(\widetilde D_N=m-1)$.

\emph{Conclusion.} The right side of~\eqref{bdy:eq-leftover} is non-negative for every $N$. Averaging over $N$ gives~\eqref{bdy:eq-weights}.

For the consequences, $B_K(0)-B_K(1)=\sum_{n\in\Z_q}e^{K\cos(2\pi n/q)}(1-\cos(2\pi n/q))>0$, and $B_K>0$ by~\eqref{bdy:eq-B}. By~\eqref{bdy:eq-weights}, $B_K(m)/B_K(m+1)\ge B_K(0)/B_K(1)>1$ for $1\le m\le q/2-1$, and for $m=0$ the first two expressions are equal. So $B_K$ is strictly decreasing on $\{0,\dots,q/2\}$, and the minimum is attained at $m=0$.
\steps{}
\end{proof}
\relax\space%
\section{The product inequality for all charges of the rotator}\label{blk:app}

In this appendix we show case~(d) of Lemma~\ref{lem:product}: for the plane rotator on a finite graph with couplings $K_e \ge 0$, and for every $k \ge 1$,
\begin{equation}\label{blk:eq:allk}
  G_k(x,y) \ge G_k(x,z)\,G_k(z,y) .
\end{equation}
For $k \ge 3$ the signs of $\sin k\theta$ are no longer controlled by reflections, and we argue differently. Ginibre's method of duplicate variables turns the difference of the two sides into a sum with non-negative weights
over multisets of edges, in which each term compares two numbers of orientations with prescribed flow. The comparison of these numbers is a statement of pure combinatorics, and it follows from the
theory of real stable polynomials. If two of the vertices $x, y, z$ coincide, \eqref{blk:eq:allk} is trivial because $0 \le G_k \le 1 = G_k(x,x)$; so let them be distinct. Loops of the graph do not
matter, and parallel edges may be merged.

\subsection*{Reduction to a count of orientations}

A \emph{bond multiset} $M$ is a finite multiset of edges $\{u,v\}$, $u \ne v$, of the graph; $n_e(M)$ is the multiplicity of $e$ and $|M|$ the total number of bonds. For an integer vector $D$ indexed by the vertices let $N_M(D)$ be the number of
orientations of the $|M|$ bonds (copies being distinguished) whose net outflow, out-degree minus in-degree, equals $D_v$ at every vertex $v$. Reversing all bonds shows that $N_M(D) = N_M(-D)$. Let
$e_v$ denote the unit vector at $v$.

\begin{lemma}[expansion in duplicate variables]\label{blk:lem:dup}
Let $\gamma = k(e_x-e_y)$ and $\gamma' = k(e_x+e_y-2e_z)$, and let $Z$ be the partition function with respect to the normalised Haar measure. Then
\[
  Z^2\bigl[G_k(x,y)-G_k(x,z)G_k(z,y)\bigr] = \sum_M c_M\,4^{-|M|}\,N_M(\gamma)\bigl(N_M(\gamma)-N_M(\gamma')\bigr),
\]
where the sum runs over all bond multisets $M$ and $c_M = \prod_e(2K_e)^{n_e(M)}/n_e(M)! \ge 0$.
\end{lemma}
\steps{}

\begin{proof}
The method is that of Ginibre~\cite{Ginibre1970}. Let $\theta, \theta'$ be two independent copies of the configuration and $\E$ the product expectation. Put $\alpha = k(e_x-e_z)$, $\alpha' = k(e_z-e_y)$, so that $\alpha+\alpha' = \gamma$ and $\alpha-\alpha' = \gamma'$. Since
$\langle\sin\alpha\cdot\theta\rangle = 0$ and $\cos(\gamma\cdot\theta) = \cos(\alpha\cdot\theta)\cos(\alpha'\cdot\theta)-\sin(\alpha\cdot\theta)\sin(\alpha'\cdot\theta)$, the bracket on the left side equals
\begin{multline*}
  \tfrac12\E\bigl[(\cos\alpha\cdot\theta-\cos\alpha\cdot\theta')(\cos\alpha'\cdot\theta-\cos\alpha'\cdot\theta')\bigr]\\
  -\tfrac12\E\bigl[(\sin\alpha\cdot\theta-\sin\alpha\cdot\theta')(\sin\alpha'\cdot\theta-\sin\alpha'\cdot\theta')\bigr] .
\end{multline*}
In the variables $\Theta = (\theta+\theta')/2$ and $\Delta = (\theta-\theta')/2$ the differences factorise, and the expression becomes
\begin{multline*}
  2\,\E\bigl[\sin(\alpha\cdot\Delta)\sin(\alpha'\cdot\Delta)\{\sin(\alpha\cdot\Theta)\sin(\alpha'\cdot\Theta)-\cos(\alpha\cdot\Theta)\cos(\alpha'\cdot\Theta)\}\bigr]\\
  = \E[\cos(\gamma\cdot\Theta)\cos(\gamma\cdot\Delta)]-\E[\cos(\gamma\cdot\Theta)\cos(\gamma'\cdot\Delta)] .
\end{multline*}
The weight of the pair $(\theta,\theta')$ is, with $m_e = e_u-e_v$ for the edge $e = uv$,
\[
  \prod_e\exp\bigl(2K_e\cos(m_e\cdot\Theta)\cos(m_e\cdot\Delta)\bigr) = \sum_Mc_M\prod_{j\in M}\cos(m_j\cdot\Theta)\cos(m_j\cdot\Delta) ,
\]
where the series converges absolutely. We now integrate term by term. Written out in exponentials, every term is a combination of monomials $e^{i(P\cdot\Theta+Q\cdot\Delta)}$ with integer vectors $P \equiv Q \pmod 2$: every bond contributes $\pm m_j$ to both $P$ and $Q$, and
$\gamma\pm\gamma'$ is even. Such a monomial equals $e^{i\frac{P+Q}2\cdot\theta+i\frac{P-Q}2\cdot\theta'}$, a character of the torus, and its integral is $1$ if $P = Q = 0$ and $0$ otherwise. So we may integrate as if $\Theta$ and $\Delta$ were independent and
uniform, and each term is a product of a $\Theta$-integral and a $\Delta$-integral. For $D \ne 0$ and $n = |M|$,
\begin{align*}
  \int\cos(D\cdot\Theta)\prod_{j\in M}\cos(m_j\cdot\Theta)\,d\Theta &= 2^{-n}\sum_{\varepsilon\in\{\pm1\}^n}\int\cos(D\cdot\Theta)\cos\Bigl(\sum_j\varepsilon_jm_j\cdot\Theta\Bigr)d\Theta\\
  &= 2^{-n}\,\tfrac12\bigl(N_M(D)+N_M(-D)\bigr) = 2^{-n}N_M(D),
\end{align*}
because $\sum_j\varepsilon_jm_j$ is the net outflow of the orientation coded by $\varepsilon$. Here $\gamma$ and $\gamma'$ are not zero, since $x, y, z$ are distinct. Collecting the terms gives the claim.
\end{proof}
\steps{}

By Lemma~\ref{blk:lem:dup}, the inequality \eqref{blk:eq:allk} follows if $N_M(\gamma) \ge N_M(\gamma')$ for every $M$: it is easier to send $k$ units of flow from $x$ to $y$ than to send $k$ units from each of $x$ and $y$ to $z$.

\subsection*{Real stable polynomials}

A polynomial $f$ with real coefficients in the variables $w_1, \ldots, w_n$ is \emph{real stable} if $f(w) \ne 0$ whenever all $w_i$ have positive imaginary part. We use the following facts.

\begin{lemma}[facts on real stable polynomials]\label{blk:lem:stable}
\begin{itemize}
\item[(a)] A linear form $a_0+\sum_ia_iw_i$ with real coefficients, $a_i \ge 0$ for $i \ge 1$ and not all of $a_1, \ldots, a_n$ zero, is real stable, and products of real stable polynomials are real stable.
\item[(b)] If $f$ is real stable and $s \in \R$, then the polynomial obtained by setting $w_1 = s$ is real stable or identically zero.
\item[(c)] If $f$ is real stable, then $\partial_1f$ is real stable or identically zero.
\item[(d)] If $g(s,t)$ is a real stable polynomial in two variables with $g(0,0) \ne 0$, then
$\partial_sg(0,0)\,\partial_tg(0,0) \ge g(0,0)\,\partial_s\partial_tg(0,0)$.
\end{itemize}
\end{lemma}
\steps{}

\begin{proof}
(a) If all $w_i$ have positive imaginary part, so has the linear form; the statement on products is obvious. Parts (b) and~(c) are Theorem~2.1(b) and~(c) of Csikv\'ari and Schweitzer~\cite{CsikvariSchweitzer2022}.
Part~(d) follows from two printed results. For polynomials of degree at most one in each variable the inequality, at every real point, is a theorem of Br\"and\'en~\cite{Branden2007} (Theorem~5.6). In
general let $\mu, \nu \ge 1$ be integers not smaller than the degrees of $g$ in $s$ and $t$, and replace $s^i$ by $\binom{\mu}{i}^{-1}$ times the $i$-th elementary symmetric polynomial in new variables $s_1, \ldots, s_\mu$, and
$t^j$ similarly with $t_1, \ldots, t_\nu$. By Proposition~5.1 of Wagner~\cite{Wagner2011} the new polynomial is again real stable, and it has degree at most one in each variable. Br\"and\'en's inequality for the variables $s_1, t_1$ at the origin reads
$\frac{1}{\mu}\partial_sg\cdot\frac1\nu\partial_tg \ge g\cdot\frac1{\mu\nu}\partial_s\partial_tg$ at $(0,0)$, which is~(d).
\end{proof}
\steps{}

\begin{lemma}[coefficients of real stable polynomials]\label{blk:lem:coeff}
Let $f = \sum_\kappa c(\kappa)w^\kappa$ be real stable with all $c(\kappa) \ge 0$, and let $w_x, w_y$ be two different variables. Fix the exponents of all other variables, and let $h(i,j)$ be the coefficient with exponent $i$ of $w_x$ and $j$ of $w_y$ (zero if
$i < 0$ or $j < 0$). Then
\begin{itemize}
\item[(a)] $h(i+1,j)\,h(i,j+1) \ge h(i,j)\,h(i+1,j+1)$ for all $i, j$;
\item[(b)] $h(i,j')\,h(i',j) \ge h(i,j)\,h(i',j')$ for all $i < i'$ and $j < j'$.
\end{itemize}
\end{lemma}
\steps{}

\begin{proof}
(a) This follows from the two results just quoted (Proposition~5.1 of Wagner~\cite{Wagner2011} with Theorem~5.6 of Br\"and\'en~\cite{Branden2007}); here is the derivation from Lemma~\ref{blk:lem:stable}. If $h(i,j) = 0$ there is nothing to show. Otherwise
let $\kappa$ be the multi-index in question, with exponents $i$ and $j$ at $x$ and $y$. The derivative $\partial^\kappa f$ is real stable by Lemma~\ref{blk:lem:stable}(c), since its constant term $\kappa!\,c(\kappa)$ is not zero. Set all variables other than
$w_x = s$ and $w_y = t$ equal to zero; the result $g(s,t)$ is real stable by Lemma~\ref{blk:lem:stable}(b). Its value and derivatives at the origin are $\kappa!\,c(\kappa)$, $(\kappa+e_x)!\,c(\kappa+e_x)$,
$(\kappa+e_y)!\,c(\kappa+e_y)$ and $(\kappa+e_x+e_y)!\,c(\kappa+e_x+e_y)$. As $(\kappa+e_x)!\,(\kappa+e_y)! = \kappa!\,(\kappa+e_x+e_y)!$, the factorials cancel in Lemma~\ref{blk:lem:stable}(d), and (a) results.

(b) If all $h$ on the rectangle $[i,i']\times[j,j']$ were positive, we could multiply instances of~(a). To make them positive, let $h(i,j) > 0$ (otherwise the claim is trivial), take
$\ell \ge \max(i'-i,j'-j)$ and $\varepsilon > 0$, and replace $f$ by $f\cdot(1+\varepsilon w_x)^\ell(1+\varepsilon w_y)^\ell$. This polynomial is real stable with non-negative coefficients, and its
coefficients $h_\varepsilon$ satisfy, for $i \le i_1 \le i'$ and $j \le j_1 \le j'$,
\[
  h_\varepsilon(i_1,j_1) \ge h(i,j)\binom{\ell}{i_1-i}\binom{\ell}{j_1-j}\varepsilon^{(i_1-i)+(j_1-j)} > 0 .
\]
By (a) the ratio $h_\varepsilon(i_1,j_1+1)/h_\varepsilon(i_1,j_1)$ is non-increasing in $i_1$. Multiplying over $j_1 = j, \ldots, j'-1$ we get
$h_\varepsilon(i,j')/h_\varepsilon(i,j) \ge h_\varepsilon(i',j')/h_\varepsilon(i',j)$. Clear denominators and let $\varepsilon \to 0$.
\end{proof}
\steps{}

\subsection*{The comparison of orientations}

\begin{lemma}[counting orientations]\label{blk:lem:orient}
For every bond multiset $M$, all distinct vertices $x, y, z$ and every $k \ge 1$,
\[
  N_M(ke_x-ke_y) \ge N_M(ke_x+ke_y-2ke_z) .
\]
\end{lemma}
\steps{}

\begin{proof}
Consider the polynomial
\[
  f(w) = \prod_{\{a,b\}\in M,\ z\notin\{a,b\}}(w_a+w_b)\cdot\prod_{\{a,z\}\in M}(w_a+1)
\]
in the variables $w_v$, $v \ne z$. It is real stable by Lemma~\ref{blk:lem:stable}(a); that polynomials of this kind count orientations is also used in~\cite{CsikvariSchweitzer2022}. Choosing one term from each factor means choosing the head of each bond. So the coefficient of $\prod_vw_v^{\kappa_v}$ is the number of orientations with
in-degree $\kappa_v$ at every $v \ne z$; the in-degree at $z$ is then determined. A vertex of degree $\deg_v$ in $M$ has net outflow $D_v$ exactly if its in-degree is $(\deg_v-D_v)/2$. Fix the in-degree $\deg_v/2$ at all $v \ne x, y, z$, let $h(i,j)$ be the number of orientations with
in-degrees $i$ at $x$ and $j$ at $y$, and put $i_\pm = (\deg_x\pm k)/2$, $j_\pm = (\deg_y\pm k)/2$. Then
\[
  N_M(ke_x-ke_y) = h(i_-,j_+), \qquad N_M(ke_x+ke_y-2ke_z) = h(i_-,j_-) .
\]
(If one of the in-degrees named is not an integer, both sides are zero. The coefficient $h(i,j)$ is also zero if $i$ or $j$ is negative or larger than the degree of the vertex.) If $h(i_-,j_-)=0$, there is nothing to prove, since $h(i_-,j_+)\ge0$. So let $h(i_-,j_-)>0$; then $i_-,j_-\ge0$. Reversing all bonds replaces each in-degree $\kappa_v$ by $\deg_v-\kappa_v$, so $h(i_+,j_-) = h(i_-,j_+)$ and
$h(i_+,j_+) = h(i_-,j_-)$, which is positive as well, so all four in-degrees are in range. Since $i_-<i_+$ and $j_-<j_+$, Lemma~\ref{blk:lem:coeff}(b) gives
\[
  h(i_-,j_+)^2 = h(i_-,j_+)\,h(i_+,j_-) \ge h(i_-,j_-)\,h(i_+,j_+) = h(i_-,j_-)^2 ,
\]
and both numbers are non-negative.
\end{proof}
\steps{}

\begin{proof}[Proof of Lemma~\ref{lem:product}, case~(d)]
By Lemma~\ref{blk:lem:orient} every factor $N_M(\gamma)-N_M(\gamma')$ in Lemma~\ref{blk:lem:dup} is non-negative, and so are the other factors.
\end{proof}
\steps{}
\relax\space%
\section{Checkerboard regions and the plane rotator off the worst orbit}\label{star:app}

This appendix contains the three auxiliary results used in Section~\ref{star:sec}. The first two carry a bound for pairs on the boundary of checkerboard regions over to the whole lattice. The third settles the star condition for the plane rotator for all but one of its
infinitely many orbit configurations.

\subsection{Checkerboard regions and the passage to the bulk along an axis}\label{star:app-regions}

Recall that $Q(u_1,u_2,h)$ consists of the corners and sides of the unit squares $[i,i+1]\times[j,j+1]\subseteq[u_1,u_2]\times[0,h]$ with $i+j$ even, which we call the \emph{even squares}. The next lemma lists what we need to know:
the even squares satisfy the hypotheses of the improved comparison, the bottom row is on the outer face, and only edges at the rim of the rectangle are missing.

\begin{lemma}[checkerboard regions]\label{star:lem-checker}
Let $u_2-u_1\ge2$, $h\ge2$ and $Q=Q(u_1,u_2,h)$.
\begin{itemize}
\item[(i)] $Q$ is connected. Each even square is a face of $Q$ bounded by four distinct edges, every edge of $Q$ lies on exactly one even square, and the outer face is not an even square.
\item[(ii)] For $u_1<n<u_2$ the point $(n,0)$ is a vertex of $Q$ on the outer face.
\item[(iii)] $Q$ contains every edge of $\Z^2$ with both ends in $[u_1+1,u_2-1]\times[0,h-1]$, except possibly horizontal edges in the row $\{y=0\}$.
\end{itemize}
\end{lemma}
\steps{}
\begin{proof}
(i) Label a square by its lower left corner $(i,j)$. Even squares $(i,j)$ and $(i\pm1,j\pm1)$ share a corner. From an even square one can move by such diagonal steps to any column, because $h\ge2$ leaves room to go up or down at each step; and one
can move from $(i,j)$ to $(i,j\pm2)$ through a neighbouring column, which exists because $u_2-u_1\ge2$. So $Q$ is connected. An edge of $\Z^2$ lies on two unit squares of different parity, hence on at most one even square, and every edge of $Q$ lies on one by definition.
Different even squares meet at most in corners, so the interior of an even square contains no part of $Q$, and the square is a bounded face with four distinct edges.

(ii) The point $(n,0)$ is a corner of the squares $(n-1,0)$ and $(n,0)$, which both lie in the rectangle; one of them is even. No part of $Q$ lies below the line $y=0$.

(iii) A vertical edge from $(i,j)$ to $(i,j+1)$ with $u_1<i<u_2$ and $0\le j\le h-2$ is a side of the squares $(i-1,j)$ and $(i,j)$. A horizontal edge from $(i,j)$ to $(i+1,j)$ with $u_1\le i<u_2$ and $1\le j\le h-1$ is a side of the squares $(i,j-1)$ and $(i,j)$. In both cases
both squares lie in the rectangle and one of them is even.
\end{proof}
\steps{}

The next lemma is the version of Lemma~\ref{lem:bulk} that we need. The argument is the same. If the bulk correlation decayed too slowly along the axis, one could connect two boundary points at distance $nr_0$ by a detour: a vertical segment into the interior, a chain of $n$ steps of length $r_0$, each inside its own
translate of a fixed box, and a vertical segment back. The product inequality would then give a lower bound that contradicts the assumed boundary decay as $n\to\infty$, since the cost of the two vertical segments does not depend on $n$. We have to
check that all the pieces fit into a checkerboard region.

\begin{lemma}[from the boundary to the bulk along an axis]\label{star:lem-axis}
Let $q\ge2$ or $q=\infty$, let the coupling on $\Z^2$ be $K>0$, and let $k\ge1$ be such that $G_k(x,y)\ge G_k(x,z)\,G_k(z,y)$ for all vertices $x,y,z$ of every finite graph with non-negative couplings. Then the limit $\Gf_k(x,y)$ of the free two-point functions of charge $k$ in the boxes $\Lambda_L=[-L,L]^2$ exists and is invariant under the translations and
symmetries of $\Z^2$, and
\[
  m_k(e_1):=\lim_{n\to\infty}-\frac1n\ln \Gf_k(0,ne_1)
\]
exists and equals the infimum of the sequence. Suppose there are $\mu>0$ and $C<\infty$ such that $G_{k,Q}(0,ne_1)\le C\,e^{-\mu n}$ for every checkerboard region $Q=Q(u_1,u_2,h)$ and every $n$ with $u_1<0<n<u_2$. Then $m_k(e_1)\ge\mu$, and
$\Gf_k(0,x)\le e^{-\mu|x|_\infty}$ for every $x\in\Z^2$.
\end{lemma}
\steps{}
\begin{proof}
\emph{The limits.} By Ginibre's inequality \cite{Ginibre1970} the function $G_{k,\Lambda}(x,y)$ does not decrease when edges are added to $\Lambda$. So the limit exists, is the supremum over all finite subgraphs of $\Z^2$, and inherits the symmetries of the lattice. On a path with $d$ edges the increments
$\theta_v-\theta_w$ along the edges are independent, so $G_k=r^d$ between the end points, where $r:=B_K(k)/B_K(0)>0$ is the one-edge value. Hence $\Gf_k>0$. The product inequality in boxes and in the limit gives $\Gf_k(0,(n+l)e_1)\ge \Gf_k(0,ne_1)\,\Gf_k(0,le_1)$, so $-\ln \Gf_k(0,ne_1)$ is
subadditive, and Fekete's lemma applies.

\emph{The axis.} Let $\varepsilon>0$. Choose $r_0\ge1$ with $\Gf_k(0,r_0e_1)\ge e^{-(m_k(e_1)+\varepsilon)r_0}$, and then $L\ge r_0$ with $G_{k,\Lambda_L}(0,r_0e_1)\ge e^{-(m_k(e_1)+2\varepsilon)r_0}$. Put $d=2L+2$ and
$z_j=de_2+jr_0e_1$ for $0\le j\le n$, and let
\[
  Q=Q(-L-1,\ nr_0+L+1,\ d+L+1).
\]
The translated boxes $\Lambda_L+z_j$ occupy columns in $[-L,nr_0+L]$ and rows in $[L+2,d+L]$, hence rows $\ge1$. By Lemma~\ref{star:lem-checker}(iii) all their edges belong to $Q$. The vertical segments from $0$ to $z_0$ and from $nr_0e_1$ to $z_n$ run in the columns $0$ and $nr_0$ between the
rows $0$ and $d$, and belong to $Q$ for the same reason. Apply the product inequality in the graph $Q$ along the chain $0,z_0,z_1,\dots,z_n,nr_0e_1$, and bound each factor from below by its value in a subgraph: the segment for the first and the last factor, the box $\Lambda_L+z_j$, which contains $z_{j+1}$ because $L\ge r_0$, for the others. This gives
\[
  C\,e^{-\mu nr_0}\ \ge\ G_{k,Q}(0,nr_0e_1)\ \ge\ r^{2d}\,e^{-(m_k(e_1)+2\varepsilon)nr_0},
\]
where the first inequality is the hypothesis. Here $d$ and $L$ do not depend on $n$. Letting $n\to\infty$ we obtain $m_k(e_1)+2\varepsilon\ge\mu$, and $\varepsilon$ was arbitrary. As $m_k(e_1)$ is an infimum, $\Gf_k(0,ne_1)\le e^{-\mu n}$ for every $n\ge1$.

\emph{All directions.} (Earlier comparisons of this kind, among them Theorem~1.7 with Lemma~4.1(ii) of~\cite{Rot}, are named after
Proposition~\ref{gib:prop:rates}.) For $x=0$ there is nothing to show. Otherwise, by symmetry, let $x=(a,b)$ with $a\ge|b|$, so that $|x|_\infty=a\ge1$. By the product inequality, translation invariance and the reflection $b\mapsto-b$,
\[
  e^{-2\mu a}\ \ge\ \Gf_k(0,2ae_1)\ \ge\ \Gf_k(0,x)\,\Gf_k(x,2ae_1)=\Gf_k(0,(a,b))\,\Gf_k(0,(a,-b))=\Gf_k(0,x)^2 .\qedhere
\]
\end{proof}
\steps{}

\subsection{The plane rotator off the worst orbit}\label{star:app-rotator}

For the plane rotator the orbits are labelled by $a\in\{0,1,2,\dots\}$, and the star condition is a statement about infinitely many configurations $a=(a_1,\dots,a_4)$. The following lemma reduces it to the single configuration $a=(0,0,0,0)$, by showing that the explicit solution of
Lemma~\ref{star:lem-basic}(c) has non-negative coefficients
\[
  H_D(a)=\sum_{j\ge0}\ \prod_{i\in D}P^-_{a_i}(j)\prod_{i\notin D}P^+_{a_i}(j),\qquad P^\pm_a(j)=W(|j-a|)\pm E\,W(j+a+1),
\]
for all the others. The proof has one idea. For the values of $K'$ of interest only $P^-_0(0)$ is negative, so $H_D(a)$ can have only one negative term, the one with $j=0$, and we compare it with the term $j=1$, leg by leg. A leg that ends in the worst orbit loses by a factor
$x_+<1$ if $i\notin D$ and gains a large factor $x_-$ if $i\in D$; a leg that ends elsewhere gains at least a factor $\varrho$.

\begin{lemma}[the rotator off the worst orbit]\label{star:lem-rotator}
Let $K>0$, $W(d)=I_d(K)$ on $\Z$, $r_d=I_d(K)/I_{d+1}(K)$ for $d\ge0$, and $E=e^{2K'}$. Suppose that $r_0<E<r_1$, and that the numbers
\[
  x_-=\frac{W(1)-E\,W(2)}{E\,W(1)-W(0)},\qquad x_+=\frac{W(1)+E\,W(2)}{W(0)+E\,W(1)},\qquad \varrho=\frac{r_0-E/(r_1r_2)}{1+E/r_1}
\]
satisfy $\varrho>0$, $x_+\le\varrho$, $x_+\le x_-$ and $x_-x_+^2\varrho\ge1$. Then $H_D(a)\ge0$ for every $D\subseteq\{1,2,3,4\}$ and every $a\in\{0,1,2,\dots\}^4$ other than $(0,0,0,0)$.
\end{lemma}
\steps{}
\begin{proof}
\emph{Signs of the factors.} The sequence $n\mapsto I_n(K)$ on $\Z$ is log-concave:
$e^{-K}I_n(K)$ is the law of the difference of two independent Poisson variables of mean $K/2$~\cite{Skellam1946}, and convolutions of log-concave sequences are log-concave~\cite[Theorems~2 and~3]{KeilsonGerber1971}. Being even, it is non-increasing in $|n|$. So $r_d$ is
non-decreasing in $d$, and $r_d\ge1$. For $(a,j)\ne(0,0)$,
\[
  \frac{W(|j-a|)}{W(j+a+1)}=\prod_{d=|j-a|}^{j+a}r_d\ \ge\ r_{j+a}\ \ge\ r_1>E,
\]
so $P^-_a(j)>0$, while always $P^+_a(j)>0$. The only negative factor is $P^-_0(0)=W(0)-E\,W(1)$, negative because $E>r_0$. Consequently every term of $H_D(a)$ with $j\ge1$ is positive, and the term with $j=0$ is negative exactly when the number
$n_-$ of indices $i\in D$ with $a_i=0$ is odd. In that case it suffices that the term $j=1$ is at least as large as the modulus of the term $j=0$.

\emph{Ratio of the two terms, leg by leg.} This ratio is the product over $i=1,\dots,4$ of $|P^\pm_{a_i}(1)|/|P^\pm_{a_i}(0)|$, with the sign $-$ for $i\in D$ and $+$ for $i\notin D$. For $a_i=0$ the factor is $x_-$ if $i\in D$ and $x_+$ if $i\notin D$. For $a_i=a\ge1$, dividing numerator and denominator by $W(a)$,
\[
  \frac{P^\pm_a(1)}{P^\pm_a(0)}=\frac{r_{a-1}\pm E/(r_ar_{a+1})}{1\pm E/r_a}\ \ge\ \frac{r_{a-1}-E/(r_ar_{a+1})}{1+E/r_a}\ \ge\ \varrho .
\]
The first inequality holds because $r_{a-1}-E/(r_ar_{a+1})$, being $P^-_a(1)/W(a)$, is positive; the second because, by the monotonicity of $r_d$, the numerator does not decrease and the denominator does not increase with $a$, and for $a=1$ the quotient is $\varrho$.

\emph{The cases.} Let $n_+$ be the number of $i\notin D$ with $a_i=0$, and $n_{\ge1}$ the number of $i$ with $a_i\ge1$; the latter is at least $1$ because $a\ne(0,0,0,0)$. With $n_-$ odd and $n_-+n_++n_{\ge1}=4$, the possibilities for $(n_-,n_+,n_{\ge1})$ and the resulting lower bounds for the ratio are
\[
  (1,0,3):\ x_-\varrho^3,\qquad(1,1,2):\ x_-x_+\varrho^2,\qquad(1,2,1):\ x_-x_+^2\varrho,\qquad(3,0,1):\ x_-^3\varrho .
\]
Since $x_+\le\varrho$ and $x_+\le x_-$, each of them is at least $x_-x_+^2\varrho\ge1$.
\end{proof}
\steps{}

At $K=0.9240$ and $K'=0.44069$ the hypotheses are certified in interval (ball) arithmetic: $r_0<E<r_1$, $\varrho>0$, and
\begin{equation}\label{star:eq-rotconst}
  x_+\le0.32047,\qquad \varrho\ge1.49862,\qquad x_-\ge17.3825,\qquad x_-x_+^2\varrho\ge2.675 .
\end{equation}
The hypotheses, with $x_-x_+^2\varrho>1$, are certified in the same way for all $K$ with $0.9240\le K\le K^*_{\mathrm{dec}}(\infty)$ and all $K'$ with $K_c\le K'\le0.44069$ (Proposition~\ref{star:prop-direct}).
So for the plane rotator $\mathrm{SC}(B_K,K')$ at these values reduces to the one configuration $a=(0,0,0,0)$. There the explicit solution does not serve, because $H_D(0,0,0,0)<0$ for the sets $D$ with one element (at $K=0.9240$ its value is $-0.0868427\ldots$, while it is positive for the sets with $0$, $2$, $3$ or $4$ elements),
 and the freedom in the choice of $g_a$ is needed; this configuration is treated in Proposition~\ref{prop:closed}.
\steps{}
\relax\space%
\section{The certified computations for the star condition}\label{star:app-cert}

This appendix states exactly which finite facts are verified by computer for Theorems~\ref{thm:instances} and~\ref{star:thm-open}, and how. They are signs of explicit finite sums. The other proofs in Section~\ref{star:sec} are done by hand.

Recall from Lemma~\ref{star:lem-basic}(c) that, with $E=e^{2K'}$ and $P^\pm_a(j)=W(|j-a|)\pm E\,W(j+a+1)$,
\[
  H_D(a)=\sum_{j\in O}\ \prod_{i\in D}P^-_{a_i}(j)\prod_{i\notin D}P^+_{a_i}(j),\qquad D\subseteq\{1,2,3,4\},
\]
and that the star condition holds at $a$ if these sixteen numbers are non-negative.

\begin{proposition}[off the worst orbit]\label{star:prop-direct}
Consider one of the nine cases of Theorem~\ref{thm:instances}, that is, a weight $W=B_K$ or $W=w_K$, a value of $q$ and a coupling $K_0$, and let $K^*$ be the solution of $F_4=3F_0$ for this weight and this $q$ (Proposition~\ref{prop:closed}(c)). Let $K$ lie between $K_0$ and $K^*$, both included, and let
$K_c\le K'\le0.44069$. Then $H_D(a)\ge0$ for every $D\subseteq\{1,2,3,4\}$ and every $a\in O^4$ other than $(0,0,0,0)$ and, if $q<\infty$, $(\frac q2-1,\dots,\frac q2-1)$. For $q<\infty$ all these numbers are positive.
\end{proposition}
\steps{}
\begin{proof}
The proof is a computation in interval (ball) arithmetic. An interval enclosing $K^*$, of length less than $10^{-40}$, is obtained by bisection from certified signs of $F_4-3F_0$. Now $K$ is replaced by an interval that contains $K_0$ and this enclosure, and $E$ by one that contains $1+\sqrt2=e^{2K_c}$ and $e^{0.88138}$.

For $q<\infty$ the numbers $W(d)$ are enclosed from the finite formulas \eqref{bdy:eq-B} and \eqref{star:eq-weights}, and then $H_D(a)$ is enclosed for each of the $(q/2)^4-2$ configurations $a$ and each of the sixteen sets $D$. In all cases the enclosure of $H_D(a)$ contains only positive numbers. This gives the claim for all $K$ and $K'$ in the
two intervals at once.

For the plane rotator the hypotheses of Lemma~\ref{star:lem-rotator}, that is, inequalities between $E$ and the numbers $I_0(K),\dots,I_3(K)$, are certified with the same two intervals.
\end{proof}
\steps{}

No subdivision is needed, because the intervals are short and the margins are large: in every case $H_D(a)$ is more than $0.46$ times the sum of the moduli of its $q/2$ terms.

\paragraph{The worst orbit.} By Proposition~\ref{prop:closed}(a) the star condition at $(0,0,0,0)$ and at its mirror image is the inequality $F_4\ge\cosh(4K')F_0$. With $K'=0.44069$, the strict inequality is certified at the nine couplings of Theorem~\ref{thm:instances}. It is also certified, on the order side, at $4.5372$ for $q=10$ and at $6.4665$ for $q=12$; these two couplings lie between $K_0$ and $K^*$, so the star condition holds there as well.
The opposite strict inequality is certified at the nine couplings in the last column of Table~\ref{star:tab-thresholds}. The star condition with $K'=0.44069$ is therefore false there. For even $q$ the numbers $H_D(a)$ of all other configurations are still positive at these couplings, so it fails only at the worst orbit and its mirror image.
This says where the present local comparison stops. It says nothing about the clock model at those couplings.
For the plane rotator $F_4$ and $F_0$ are infinite sums over $\phi$. They are truncated, and the remainder is bounded with
\begin{equation}\label{star:eq-besselbound}
  I_n(K)\le\frac{(K/2)^n}{n!}\,e^{K^2/4};
\end{equation}
the bounds for consecutive orders decrease by a factor smaller than $\frac12$.

\paragraph{Independent checks.} The computations of this appendix were made by two programs, one in ball arithmetic and one in interval arithmetic on integers. The first also checks, for all $a$ and $s$ at $K_0$, that the function $g_a$ built from the $H_D(a)$ satisfies \eqref{star:eq-SC} with $F(s\mid a)$ computed from its definition.
As a test with a known answer, it was applied to $q=4$, where by Remark~\ref{star:rem-q4} the condition cannot hold for any $K'>\kappa(W)$: for $K=0.5$, $0.8$, $0.88$, $1.2$, $2.0$ and both weights, all $H_D(a)$ are positive at $K'=\kappa(W)-10^{-6}$, and for each of the sixteen configurations some $H_D(a)$ is negative at $K'=\kappa(W)+10^{-6}$.

\paragraph{A second certificate.} The file \texttt{SECOND\_CERTIFICATE.md} of the supplement (Appendix~\ref{sec:howchecked}) describes a second, independent certificate of Theorem~\ref{thm:instances}. For a given configuration $a$ the star condition asks for a non-negative solution of a system of linear equations. A linear program proposes a solution for every configuration of the finite cases, and for $a=(0,0,0,0)$ in the case of the rotator, and rigorous arithmetic then certifies that an exact non-negative solution exists. At the couplings in the last column of Table~\ref{star:tab-thresholds}, rational vectors, verified in the same way, show that there is none at the worst orbit and at its mirror image. No proof in the paper uses this certificate.
\relax\space%
\section{Proofs for the dual random-cluster comparison}\label{allq:app}

This appendix contains the proofs postponed from Section~\ref{allq:sec}: the injection lemma, the comparison with the random-cluster model, the planar duality lemma, and
the certificate for the dual criterion. The notation is that of Section~\ref{allq:sec}.

\subsection{The injection lemma}\label{allq:app:inj}

We must show that among the spin configurations compatible with given bond levels and pinned at $A$, those with $\sigma_x = a$ are at most as many as those with $\sigma_x = 0$. We
construct an injective map from the first set to the second by reflecting some of the spins. The proof follows \cite[Section~3]{ArmendarizFerrariSopranoLoto2015}. The one change is in the
step that uses the form of the weight: there we use only that $W$ decreases with the circular distance. We also write out the injectivity.

\begin{proof}[Proof of Lemma~\ref{allq:lem:inj}]
For $a = 0$ there is nothing to prove; let $a \in \{1, \dots, q - 1\}$. Let $R\colon \Z_q \to \Z_q$, $R d = a - d$. Then $R a = 0$, $R 0 = a$, $R^2 = \mathrm{id}$, and since $W$ is even,
\begin{equation}\label{allq:eq:refl}
  W(Rc - Rd) = W(c - d), \qquad W(Rc - d) = W(c - Rd) \qquad (c, d \in \Z_q) .
\end{equation}

\emph{The two sides of the axis.} On the circle, $R$ is the reflection whose axis passes through the angle $\pi a/q$. For $c \in \Z_q$ put $s(c) := \sin(2\pi c/q - \pi a/q)$. The sign of $s(c)$ tells on
which side of the axis $c$ lies; $s(c) = 0$ means that $c$ is on the axis. We have $s(a) = \sin(\pi a/q) > 0$ and $s(0) = -\sin(\pi a/q) < 0$. We claim:
\begin{equation}\label{allq:eq:side}
  \text{if } W(c - Rd) < W(c - d), \text{ then } s(c)\, s(d) > 0 .
\end{equation}
Indeed, since $W$ is non-increasing in the circular distance, the hypothesis implies $|c - Rd|_q > |c - d|_q$, and since $\cos(2\pi e/q)$ is strictly decreasing in $|e|_q$, it implies
$\cos(2\pi(c - Rd)/q) < \cos(2\pi(c - d)/q)$. Put $u = 2\pi c/q - \pi a/q$ and $v = 2\pi d/q - \pi a/q$. The two angles are $u + v$ and $u - v$ modulo $2\pi$, and
$\cos(u + v) - \cos(u - v) = -2\sin u \sin v = -2 s(c) s(d)$.

\emph{The map.} Let $\sigma \in L_\omega(a)$. Put $S_0 = \{x\}$ and
\[
  S_{n+1} = S_n \cup \{ u \notin S_n : \text{some edge } uv \text{ with } v \in S_n \text{ has } W(\sigma_u - R\sigma_v) < \omega_{uv} \} ,
\]
and let $S = S(\sigma)$ be the union of the $S_n$. These are the vertices that must be reflected once $x$ is. Define $(F\sigma)_u = R\sigma_u$ for $u \in S$ and $(F\sigma)_u = \sigma_u$ for $u \notin S$.

\emph{The pinned vertex is not reflected.} We show by induction that $s(\sigma_u) > 0$ for every $u \in S$. This holds for $u = x$, since $\sigma_x = a$. If $u$ enters $S_{n+1}$ through an edge $uv$ with
$v \in S_n$, then compatibility gives $W(\sigma_u - R\sigma_v) < \omega_{uv} \le W(\sigma_u - \sigma_v)$. By \eqref{allq:eq:side}, $s(\sigma_u)$ and $s(\sigma_v)$ have the same sign, and
$s(\sigma_v) > 0$ by induction. Since $\sigma_A = 0$ and $s(0) < 0$, the vertex $A$ is not in $S$.

\emph{$F\sigma$ lies in $L_\omega(0)$.} By the last step $(F\sigma)_A = 0$, and $(F\sigma)_x = Ra = 0$. For compatibility consider an edge $uv$. If both or neither of its ends are in $S$, the weight
$W(\sigma_u - \sigma_v)$ is unchanged, by \eqref{allq:eq:refl}; this includes loops. If $v \in S$ and $u \notin S$, then $W(\sigma_u - R\sigma_v) \ge \omega_{uv}$, since otherwise $u$ would have entered $S$. Parallel
edges are separate constraints, and nothing changes for them.

\emph{$F$ is injective.} Let $\sigma \ne \sigma'$ be in $L_\omega(a)$, with sets $S_n$, $S$ and $S'_n$, $S'$. If $S = S'$, then $F\sigma \ne F\sigma'$ because $R$ is a bijection. Otherwise let $n \ge 1$ be the least index with
$S_n \ne S'_n$. If $\sigma$ and $\sigma'$ differ at some $u \in S_{n-1} = S'_{n-1}$, then $(F\sigma)_u = R\sigma_u \ne R\sigma'_u = (F\sigma')_u$. Suppose they agree on $S_{n-1}$. Exchanging $\sigma$ and
$\sigma'$ if necessary, we may take $u \in S_n \setminus S'_n$. Then $u \notin S_{n-1}$, and there is an edge $uv$ with $v \in S_{n-1}$ and
\begin{equation}\label{allq:eq:witness}
  W(\sigma_u - R\sigma_v) < \omega_{uv} .
\end{equation}
Since $u \notin S'_n$, we have $W(\sigma'_u - R\sigma'_v) \ge \omega_{uv}$, and with $\sigma'_v = \sigma_v$ this shows $\sigma_u \ne \sigma'_u$. If $u \in S'$, both spins at $u$ are reflected, and
$(F\sigma)_u \ne (F\sigma')_u$. If $u \notin S'$, then $(F\sigma')_u = \sigma'_u$, and compatibility of $\sigma'$ gives $W((F\sigma')_u - \sigma_v) = W(\sigma'_u - \sigma'_v) \ge \omega_{uv}$, whereas by
\eqref{allq:eq:refl} and \eqref{allq:eq:witness} $W((F\sigma)_u - \sigma_v) = W(R\sigma_u - \sigma_v) = W(\sigma_u - R\sigma_v) < \omega_{uv}$. So again $(F\sigma)_u \ne (F\sigma')_u$.
\end{proof}
\steps{}

\subsection{The comparison with the random-cluster model}\label{allq:app:dom}

We build both measures as stationary laws of Markov chains that change one edge at a time, and drive the two chains with the same random numbers. Lemma~\ref{allq:lem:edge} is what is needed
for the chains to stay ordered.

\begin{proof}[Proof of Lemma~\ref{allq:lem:dom}]
For $\xi \in \{0, 1\}^{E(X)}$ and an edge $e$, let $\pi(e, \xi)$ be the conditional probability under $\mathrm{RC}_X(p, Q)$ that $e$ is open, given $\xi$ off $e$. Opening $e$ lowers the number of
components by one if its ends are not connected off $e$, and does not change it otherwise. Hence $\pi(e, \xi) = p$ if $e$ is a loop or its ends are connected in $\xi$ off $e$, and
$\pi(e, \xi) = p/(p + Q(1 - p))$ otherwise. Let $\alpha(e, \omega)$ be the conditional probability $\phi(\omega_e = 1 \mid \omega \text{ off } e)$.

At each step choose an edge $e$ uniformly at random and an independent uniform variable $U \in [0, 1]$. The first chain sets $\xi_e = 1$ if $U < \pi(e, \xi)$ and $\xi_e = 0$ otherwise. The second chain sets
$\omega_e = 1$ if $U < \alpha(e, \omega)$; otherwise it draws $\omega_e$ from its conditional law given $\omega$ off $e$ and $\omega_e < 1$, with independent randomness. The stationary laws are $\mathrm{RC}_X(p, Q)$ and $\phi$.

\emph{The order is preserved.} Suppose that $\xi_f \le \mathbf 1[\omega_f = 1]$ for every edge $f$, and let $e$ be the edge chosen. If $e$ is a loop or its ends are connected in $\xi$ off $e$, then in the second case they are
$1$-joined in $\omega$ off $e$, and $\pi(e, \xi) = p = \alpha(e, \omega)$ by Lemma~\ref{allq:lem:edge}(a). Otherwise
\[
  \pi(e, \xi) = \frac{p}{p + Q(1 - p)} \le \gamma \le \alpha(e, \omega) .
\]
The first inequality is equivalent to $p(1 - \gamma) \le \gamma Q(1 - p)$, i.e.\ to $Q \ge Q_{\min}$, and the second is Lemma~\ref{allq:lem:edge}(b). So whenever the first chain opens $e$, the second sets it to level $1$.

\emph{Conclusion.} Both chains live on finite sets and are irreducible and aperiodic, since both measures give positive probability to every configuration. Their laws therefore converge to the stationary laws from any start.
Start from an ordered pair, for example with all $\xi_e = 0$. The joint laws have a convergent subsequence, and its limit is a coupling of $\mathrm{RC}_X(p, Q)$ and $\phi$ under which
$\xi_e \le \mathbf 1[\omega_e = 1]$ for every $e$ with probability one. This is the asserted domination, and the statement on decreasing events follows.
\end{proof}
\steps{}

\subsection{Planar duality with two marked vertices}\label{allq:app:dual}

Closing an edge of a plane graph merges the two faces beside it. This one fact gives both the relation between the numbers of components and the relation between the events. We apply it to the
graph that contains the open edges of $H$ and the added edge $e_0$.

\begin{proof}[Proof of Lemma~\ref{allq:lem:dual}]
(a) For $\xi \in \{0, 1\}^{E(H)}$ let $\omega \in \{0, 1\}^{E(X)}$ be given by $\omega(e^*) = 1 - \xi(e)$. Let $\Gamma_\xi$ be the plane graph with vertex set $V(H)$ whose edges are $e_0$ and the edges $e$ with $\xi(e) = 1$. It arises from $H'$ by
removing the edges with $\xi(e) = 0$, and removing an edge merges the faces on its two sides. So two faces of $H'$ lie in the same face of $\Gamma_\xi$ if and only if they are connected in $X$ by edges with $\omega = 1$. In particular
$\Gamma_\xi$ has $k_X(\omega)$ faces. It has $|V(H)|$ vertices, $|\xi| + 1$ edges and $k_{H/xy}(\xi)$ components, because adding the edge $xy$ joins components exactly as identifying $x$ and $y$ does. Euler's formula gives
\[
  |V(H)| - (|\xi| + 1) + k_X(\omega) = 1 + k_{H/xy}(\xi) , \qquad\text{i.e.}\quad k_X(\omega) = |\xi| + k_{H/xy}(\xi) + 2 - |V(H)| .
\]
Since $|\omega| = |E(H)| - |\xi|$, the weight of $\omega$ under $\mathrm{RC}_X(p, Q)$ is proportional to
\[
  \Bigl( \frac{1 - p}{p} \Bigr)^{|\xi|} Q^{|\xi| + k_{H/xy}(\xi)} = \Bigl( \frac{p^*}{1 - p^*} \Bigr)^{|\xi|} Q^{k_{H/xy}(\xi)} .
\]
So if $\omega$ has law $\mathrm{RC}_X(p, Q)$, then $\xi$ has law $\mathrm{RC}_{H/xy}(p^*, Q)$.

For the events, note that $A$ and $b$ are the faces of $H'$ on the two sides of $e_0$. They are connected in $X$ by edges with $\omega = 1$ if and only if $e_0$ has the same face of $\Gamma_\xi$ on both sides. An edge of a plane graph has this property if and only if it lies
on no cycle. For $e_0$ this means that $x$ and $y$ are not connected by edges of $H$ with $\xi = 1$. This proves (a).

(b) Identifying $x$ and $y$ merges their components if they are distinct, so $k_{H/xy}(\xi) = k_H(\xi) - \mathbf 1[x \text{ and } y \text{ are not connected in } \xi]$. Hence the measure $\mathrm{RC}_{H/xy}(p^*, Q)$ is proportional to $\mathrm{RC}_H(p^*, Q)$ times
the factor $1$ on $\{x \leftrightarrow y\}$ and $1/Q$ on the complement. The probability of $\{x \leftrightarrow y\}$ is therefore $P/(P + (1 - P)/Q)$. For $Q \ge 1$ the denominator is $1/Q + P(1 - 1/Q) \ge 1/Q$, which gives the bound $QP$.
\end{proof}
\steps{}

\subsection{The certificate for the dual criterion}\label{allq:app:cert}

The computation certifies finitely many strict inequalities between explicit numbers. All of them are evaluated in interval (ball) arithmetic, that is, with rigorous enclosures of every rounding and truncation error.
The only point that needs an argument is that a single inequality covers all $q \ge 6$.

\begin{proof}[Proof of Proposition~\ref{allq:prop:cert}]
\emph{The value $q=5$, and part \textup{(c)} of Theorem~\ref{thm:allq}.} By \eqref{allq:eq:gammaB} we have to show
\begin{equation}\label{allq:eq:certq}
  \frac{B_{K}(0) - B_{K}(1)}{q\, e^{K}} - \frac{B_{K}(1)}{B_{K}(0)} > 0 .
\end{equation}
The quantities $B_K(0)$ and $B_K(1)$ are finite sums of exponentials and cosines, or, by \eqref{allq:eq:bessel}, series of Bessel functions with a tail that is easily bounded. At $K = K_0 = 1/1.334687$ the left side of \eqref{allq:eq:certq} is certified to be
positive for $q = 5$, where it exceeds $7.67 \cdot 10^{-7}$. At the couplings of part (c) of Theorem~\ref{thm:allq} the certified lower bounds are as follows.

\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
$q$ & $6$ & $7$ & $8$ & $9$ \\
$T$ & $1.332691$ & $1.332537$ & $1.332527$ & $1.332526$ \\
\midrule
$\gamma_q(1/T) - W_{1/T}(1) \ge$ & $8.50 \cdot 10^{-7}$ & $8.60 \cdot 10^{-7}$ & $7.62 \cdot 10^{-7}$ & $5.35 \cdot 10^{-7}$ \\
\bottomrule
\end{tabular}
\end{center}

\emph{The values $q \ge 6$ at $K_0$.} Write $I_n = I_n(K_0)$ and $\delta := 2\sum_{n \ge 5} I_n$. In \eqref{allq:eq:bessel} with $d = 1$, the term $j = 0$ is $I_1$, and the other terms are $I_n$ with the pairwise different indices $n = |1 + qj| \ge q - 1 \ge 5$. Hence
\[
  I_1 \le \frac{B_{K_0}(1)}{q} \le I_1 + \delta, \qquad \frac{B_{K_0}(0)}{q} \ge I_0 .
\]
It follows that $W(1) \le (I_1 + \delta)/I_0$. Moreover $\gamma_q = (1 - W(1))\, B_{K_0}(0)/(q e^{K_0}) \ge (1 - (I_1 + \delta)/I_0)\, I_0/e^{K_0}$. Therefore
\[
  \gamma_q(K_0) - W_{K_0}(1) \ge \frac{I_0 - I_1 - \delta}{e^{K_0}} - \frac{I_1 + \delta}{I_0} \qquad\text{for every } q \ge 6 .
\]
The right side does not depend on $q$, and it is certified to exceed $8.6\cdot10^{-4}$.
\end{proof}
\steps{}

The margin at $q = 5$ is small because $1.334687$ was chosen close to the temperature at which the two sides are equal. At $T = 1.3346$ the left side of \eqref{allq:eq:certq} is negative for $q = 5$, so the method gives nothing there; for $q \ge 6$ the
margin at $K_0$ is more than a thousand times larger.
\relax\space%
\section{Table of notation}\label{not:sec}

The table collects the notation that recurs. Symbols used within a single proof are explained there.
Some letters have another meaning in the companion paper~\cite{Order}: its $\gamma(q,K)$ is given by the same expression as our $\gamma_q(K)$, but with the original weight $w_K$ in place of the dual weight $W_K$, so it is a different function, and the same holds for the parameters $p$ and $Q$ built from it; its $\kappa$ is the fixed coupling $2.0582154$ and not one of the comparison couplings $\kappa_e$, $\kappa(W)$.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.52\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}@{}}
\toprule
symbol & meaning & where defined\\
\midrule
\endhead
\bottomrule
\endfoot
$q$; $q=\infty$ & number of states; the plane rotator & Section~\ref{bel:sec-notation}\\
$\Theta_q$, $\theta_x=2\pi n_x/q$ & the set of allowed angles, the spin at $x$ & Section~\ref{bel:sec-notation}\\
$K$, $K_e$, $T=1/K$ & coupling (of the edge $e$), temperature & Section~\ref{bel:sec-notation}\\
$\beta=K$ & inverse temperature & Section~\ref{gib:sec}\\
$|x|$, $|x|_\infty$, $e_1$, $e_2$ & Euclidean norm, maximum norm, unit vectors of $\Z^2$ & Section~\ref{bel:sec-notation}\\
$\langle\cdot\rangle_{q;K,h,P}$, $\langle\cdot\rangle_{q;K}$ & clock model with fields $h$ and pinned set $P$; free measure & \eqref{bel:eq-gibbs}\\
$\langle\cdot\rangle_{\mathrm I;K,h,P}$, $s_x$ & Ising model and its spins & Section~\ref{bel:sec-notation}\\
$G_k$, $G=G_1$, $G_{k,R}$ & two-point function of charge $k$ (on the graph $R$) of the free measure & Section~\ref{bel:sec-notation}\\
$\Gf_k$, $\Gf=\Gf_1$ & the same for the free state on $\Z^2$ & \eqref{bel:eq-free}\\
$\Lambda_L$ & the box $[-L,L]^2\cap\Z^2$ & Section~\ref{bel:sec-notation}\\
$\langle\cdot\rangle^0_\Lambda$, $\langle\cdot\rangle^0$ & $0$-boundary measure in $\Lambda$, $0$-boundary state on $\Z^2$ & Section~\ref{bel:sec-notation}\\
$m^0$, $m^0_k$ & magnetisation of the $0$-boundary state; its order parameter of charge $k$, $m^0_1=m^0$ & Sections~\ref{bel:sec-notation} and~\ref{gib:sec}\\
$K_c$, $\TI=1/K_c$ & critical coupling $\frac12\ln(1+\sqrt2)$ and critical temperature of the Ising model on $\Z^2$ & Section~\ref{bel:sec-notation}\\
$m^*(K)$ & spontaneous magnetisation of the Ising model on $\Z^2$ & before Theorem~\ref{thm:order-even}\\
$t_q(K)$, $t_\infty(K)$ & correlation of the two spins of a single bond & \eqref{bel:eq-tq}\\
$\Kt$ & comparison coupling, $\tanh\Kt=t_q(K)$ & Section~\ref{bel:sec-notation}\\
$B_K(d)$ & dual weight of a bond; $I_d(K)$ for $q=\infty$ & \eqref{bdy:eq-B}\\
$G^\dagger$, $Z^\dagger$ & dual graph with the face $F$ split into sectors; partition function of the heights on it & Proposition~\ref{prop:duality}\\
$|d|_q$ & circular distance of $d\in\Z_q$ from $0$ & Section~\ref{bdy:sec-reflection}\\
$\kappa_e$, $\kappa(W)$ & smallest conditional coupling for the weight $W_e$, for the weight $W$; $\kappa_e=\kappa(W_e)$ & \eqref{bdy:eq-kappa}, \eqref{star:eq-pair}\\
$m_k(x)$ & decay rate of $\Gf_k$ per step $x$ & \eqref{blk:eq:rate}\\
$m_{\mathrm I}(J;x)$ & the same for the Ising model at coupling $J$ & \eqref{blk:eq:isingrate}\\
$K_{\mathrm{dec}}(q)$, $T_{\mathrm{dec}}(q)$ & coupling at which $t_q=\sqrt2-1$, and its inverse & \eqref{blk:eq:Kdec}\\
$w_K(d)$ & original weight of a bond, normalised to $w_K(0)=1$ & \eqref{star:eq-weights}\\
$O$, $x(a,\pm)$ & set of reflection orbits; the two heights of the orbit $a$ & Section~\ref{star:subsec-def}\\
$\chi_D$ & product of the signs with index in $D$ & Section~\ref{star:subsec-def}\\
$F(s\mid a)$, $\mathrm{SC}(W,K')$ & weight of a star with summed centre; the star condition & Definition~\ref{def:star}\\
$\Kt'$ & coupling with $\tanh\Kt'=e^{-2K'}$ & after Theorem~\ref{thm:star}\\
$Q(u_1,u_2,h)$ & checkerboard region & Section~\ref{star:subsec-decay}\\
$W_K(d)$ & in Section~\ref{allq:sec}: normalised dual weight $B_K(d)/B_K(0)$ & Section~\ref{allq:sec}\\
$p$, $\gamma_q(K)$, $Q_{\min}$, $Q_{\max}$ & parameters of the random-cluster comparison & \eqref{allq:eq:params}\\
$\mathrm{RC}_X(p,Q)$, $p^*$ & free random-cluster measure on $X$; dual parameter & Section~\ref{allq:sec}, \eqref{allq:eq:pstar}\\
$\tau(m)$, $I_0$, $I(\beta)$ & total charge of $m$; the groups of characters of Pfister's theory & Section~\ref{gib:sec}\\
\end{longtable}}
\relax\space%
\end{document}